\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Signed Frobenius transfer, duality and hypergeometric boundaries},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya},pdfsubject={Research manuscript}}
\allowdisplaybreaks[2]
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\sm}{\sqrt{5-\sqrt5}}
\newcommand{\spu}{\sqrt{5+\sqrt5}}
\newcommand{\OO}{\mathcal O}
\newcommand{\vp}{v_p}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\HR}{\mathcal R}
\newcommand{\BB}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\TT}{\mathcal T}
\newcommand{\Sq}{\operatorname{Sq}}
\newcommand{\gauss}{{}_2F_1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\omega_p}
\newcommand{\VM}{Men{\dj}u\v{s}i\'c}

\begin{document}
\title[Signed Frobenius transfer and hypergeometric boundaries]{Signed Frobenius transfer, duality and\\ hypergeometric boundaries}
\author[V. \VM]{Vedran \VM}
\address{Vedran Men{\dj}u\v{s}i\'c, Croatia}
\email{vedranmendusic@gmail.com}
\urladdr{https://orcid.org/0009-0003-9760-0933}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Medell\'in}
\email{sapinedamoscience@gmail.com}
\urladdr{https://orcid.org/0000-0001-5736-6634}
\date{3 January 2027}
\thanks{Verification programs, data and computational certificates for Papers I--III are available at \url{https://doi.org/10.5281/zenodo.25935984}.}
\begin{abstract}
At $1/243$ two weighted hypergeometric sums are linked by a signed permutation under prime dilation. For every prime $p\ge7$ we determine this permutation from a genus-two correspondence and identify the arithmetic matrix with an inverse symmetric square. We keep the full endpoint coefficient even on the exceptional disk at 11. Every cut through the last block gives an analytic error after removal of exactly the specified rising factors. One block determines its first three Taylor coefficients modulo $p^3$. Exact samples count its geometric zeros. We also characterize the polynomial first-order deformations attainable by a single sequence of rational polynomial weights on all grids. For complementary triples at argument one and every odd prime, digit parity determines which of two rows acquires a factor $p^2$. For primes at least five exceeding the denominator this gives exact valuations at all prime-power heights. In arbitrary rank we pair complementary upper lists and recover the reflected invariant factors of the moment matrices.
Uniformly in the prime, only $O(m^{2/3})$ cuts
in an interval of $m$ cuts can have a zero. Multiple observations
strengthen the estimate. We determine exactly when the short
polynomials used to prove this bound vanish identically.
For the half cut, one rational sum per row detects all exceptional
primes in an interval of fixed relative width. We verify that the
sole exception through $10^8$ occurs at $31$. A second test
expresses the error using a Legendre equation and two quadratic
unit quotients common to both rows.
The central digit gives a rational specialization with a fixed
sign. In the two analytic unit factors a golden-ratio trilogarithm
controls the cubic difference. We find an extra digit in both
centred factors at $73$ and give exact valuation laws on the
closed disk for primes through one million. For every prime at
least seven we recover two sequences of character moments in all
odd weights at least three from rational midpoint products.
The two unit sequences determine every odd component order of
the $p$-class group of $\Q(\sqrt5,\zeta_p)$. A simultaneous
cubic gain outside $73$ requires two specified nonzero components.
A published Wolstenholme prime search and two quadratic tests
give uniqueness of the simultaneous gain below $10^{11}$.
\end{abstract}
\maketitle\enlargethispage{6pt}
\tableofcontents
\section{Introduction and main results}\label{intro}
\subsection{Conventions}
For a prime $p$ we use $\Z,\Q,\mathbb F_p,\Z_p,\Q_p,\C_p$ for the integers, the rationals, the field with $p$ elements, the $p$-adic integers and numbers, and the completion of an algebraic closure of $\Q_p$. Write $v_p(p)=1$, $v_p(0)=+\infty$, $|x|=p^{-v_p(x)}$. Congruences in series rings are coefficientwise. A restricted series has coefficients tending to zero, and $\OO\langle X\rangle$ denotes such series over a complete valuation ring $\OO$, with Gauss norm the largest coefficient norm. Overconvergence means convergence on some larger disk, or polydisk in several variables. A superscript $\mathsf T$ means transpose, $[X^j]$ coefficient extraction, and primes on functions denote derivatives unless a shift is explicitly defined. Products with no factors equal one, sums with no terms equal zero, and $(x)_k=\prod_{i=0}^{k-1}(x+i)$. A sum with index $k<N$ starts at $k=0$. We apply $\Delta f(n)=f(n+1)-f(n)$ to functions or sequences. The symbol $\leg d$ is the Legendre symbol at an odd prime $p$. Parameter lists are multisets. Signed rows in the first three theorems use $p\ge7$. The remaining theorems specify their own prime ranges.

\subsection{The denominator-ten pair}
A prime dilation of a truncated hypergeometric sum naturally acts on a column of moments. Which weighted row does it select, with what sign, and how does its error vary when the last block is incomplete? Consider the ordered pair called Family 10,
\[
 (a_-,A_-)=(1/10,13),\quad (a_+,A_+)=(3/10,21),\quad B=220,\quad z_0=1/243 .
\]
Use $a$ for one of the two parameters and its subscript for a row. Put
\[
 \mathcal A_a=\{1/2,a,1-a\},\quad c_a(k)=\prod_{\alpha\in\mathcal A_a}\frac{(\alpha)_k}{k!},
 \quad t_a(k)=c_a(k) z_0^k .
\]
\[
 W_a(X)=A_a+BX ,
\quad S_a(N)=\sum_{0\le k<N}W_a(k)t_a(k).
\]
For now $p\ge7$ is prime. The Legendre symbol gives a row permutation $\pi_p$ with signs $\eps_a$ by
\begin{equation}\label{signintro}
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 \rho(p)=(-1)^{\lfloor p/30\rfloor}J^{(1-\leg5)/2},\qquad
 (\rho(p)x)_a=\eps_a x_b,\quad b=\pi_p(a).
\end{equation}
Use the filtration of \cite[\S1.1]{bounds},
\[
 \wt(j)=\min_{m\ge j}\{m-v_p(m!)\},\qquad j\ge0 .
\]
Integral overconvergence additionally requires integral coefficients.

\begin{main}[Signed full endpoint]\label{thm:factor}
There is a unique integral overconvergent $f_a\in\Z_p[[X]]$ such that for every $N\ge1$
\begin{align}
 S_a(pN)-p\eps_a S_b(N)&=p^3N^3 t_b(N) f_a(N),\label{eq:factor}\\
 v_p([X^k]f_a)&\ge\wt(k+3)-3\qquad(k\ge0).\label{eq:fbnd}
\end{align}
\end{main}

The proof ends in Section~\ref{finish}. For $N=mp^{j-1}$ the gain is at least $3j+3v_p(m)+v_p(c_b(N))$. The last term need not vanish. In fact each numerator progression contributes a count of multiples of $p^i$ equal to $\lfloor N/p^i\rfloor$ or one more for each $i\ge1$, so subtracting the factorial valuations retains each extra multiple. Each $(\alpha)_N/N!=(-1)^N\binom{-\alpha}{N}$ is integral by continuity on $\Z_p$.

For $\alpha\in\mathcal A_a$ take $0\le d_\alpha<p$ congruent to $-\alpha$ modulo $p$ and let $\alpha'=(\alpha+d_\alpha)/p$. For a cut $1\le L\le p$ set
\[
 I_L=\{\alpha:d_\alpha<L\},\qquad r=|I_L|,\qquad
 D_L^*(X)=\prod_{\alpha\in I_L}(X+\alpha'),\quad
 h_L(n)=p^r t_b(n)D_L^*(n).
\]
Our cut convention takes $L=p$ for the end of a complete block.

\begin{main}[All cuts and one-block recovery]\label{allcuts}
For every $n\ge0$,
\begin{equation}\label{cutformula}
 S_a(pn+L)-p\eps_a S_b(n+1)=h_L(n)F_L(n),
 \qquad v_p([X^k]F_L)\ge\wt(k+r)-r ,
\end{equation}
where $F_L$ is uniquely determined and integral overconvergent. The parameters $p,a$ in $F_L$ are implicit. A single block of rational factors indexed by $0\le j<p$ determines $F_L$ modulo $p^3$ by a quadratic polynomial, for all $L$ simultaneously. A finite, explicit set of rational samples determines the number of zeros on $|X|\le1$ over $\C_p$, with multiplicities.
\end{main}
Section~\ref{cuts} gives the cut formula and Section~\ref{jets} gives the algorithms and proof. The half cut $L=(p+1)/2$ has $D_L^*=(X+1/2)(X+b)$. In the full cut $F_p(X)=z_0 f_a(X+1)$. At $p=7$ the factor $1-b$ for $b=3/10$ is a nonunit, even at $n=0$.

One can ask how much of the first variation of the error is prescribed by arithmetic. Define $D_k(Y)=\prod_{i=1}^k(1-Y/i^3)$ and
\[
 T_{a,M}(Y)=\sum_{k<M} t_a(k)\frac{\Omega_{a,k}(Y)}{D_k(Y)}.
\]
A weight system consists of rational polynomials, one sequence per row, of degree $\le k$, with $\Omega_{a,k}(0)=W_a(k)$ and $\Omega_{a,k}(k^3)>0$ for $k>0$.

\begin{main}[Simultaneous first variation]\label{deform}
Prescribe an arbitrary polynomial $\Lambda_{p,a,L}\in\mathbb F_p[X]$ for each prime, row and cut as above. Write $\eta_{p,a,L}=\Lambda_{p,a,L}(0)$. A single weight system makes
\begin{equation}\label{Qintro}
 \frac{D_n(Y)}{h_L(n)}
 \bigl(T_{a,pn+L}(p^3Y)-p\eps_a T_{b,n+1}(Y)\bigr)
 = F_L(n)+pY\Lambda(n)+p^2Y G_{p,a,L}(n,Y)
\end{equation}
for every $n\ge0$, with $G_{p,a,L}$ integral overconvergent, if and only if
\[
 \eta_{p,a,1}=0,\qquad
 \#\{p\ge\max(7,L):\eta_{p,a,L}\ne0\}<\infty
 \quad\text{for each fixed } a,L .
\]
There is no condition on the positive-degree coefficients. On the right use any integer polynomial lifting $\Lambda_{p,a,L}$ and suppress its indices. The identity is taken after cancellation, or in Taylor series at $Y=0$.
\end{main}

For example, $\Lambda=1$ on the full and half grids and zero elsewhere is possible. So is $\Lambda=X$ on every grid. The uniform choice $\eta=1$ even just for all cuts $L\ge2$ is impossible. Theorem~\ref{deform}, proved in Section~\ref{weights}, concerns freely constructed weights. It separates features forced at $Y=0$ from those that can be prescribed by interpolation.

\subsection{Two further transfers beyond Family 10}
For the next two theorems let $p$ be \emph{any odd prime}. For a rational number $\alpha\in(0,1)\cap\Z_p$ write $d_\alpha$ and $\alpha'$ for the digit and shift already defined. They satisfy $d_{1-\alpha}=p-1-d_\alpha$ and $(1-\alpha)'=1-\alpha'$. First take $a\in(0,1)\cap\Q\cap\Z_p$ and $b=a'$. Use the same triple $\mathcal A_a=(1/2,a,1-a)$ and coefficient $c_a(k)$ as above, with every occurrence counted even when the parameters agree. This time the argument of the series is \emph{one}. Write
\[
 U_a(N)=\sum_{k=0}^{N-1}c_a(k),\quad
 V_a(N)=\sum_{k=0}^{N-1}(k+a(1-a))c_a(k),\qquad
 Z_a(N)=(U_a(N),V_a(N))\tr .
\]
The symbols $U_a,V_a$ with row subscripts will always denote these two sums. Set $h=\wt(3)$, so $h=3$ for $p\ge5$ and $h=2$ for $p=3$.

\begin{main}[The two rows at the branch point]\label{branchmain}
There is a unit $\lambda_{a,p}\in\Z_p^\times$ such that, writing $\lambda=\lambda_{a,p}$ and $e=d_a\bmod 2\in\{0,1\}$,
\[
 B_0(\lambda)=\begin{pmatrix}\lambda&0\\0&p^2/\lambda\end{pmatrix},\qquad
 B_1(\lambda)=\begin{pmatrix}0&-p^2/\lambda\\-\lambda&0\end{pmatrix}
\]
give the identity for every $N\ge1$
\begin{equation}\label{branchlinear}
 Z_a(pN)-B_e(\lambda)Z_b(N)=p^hN^3 c_b(N)\,g(N),
 \qquad v_p([X^k]g)\ge\wt(k+3)-h .
\end{equation}
The column $g$ is integral overconvergent, and every vector bound holds entrywise. Let $D=\min(d_a,p-1-d_a)$ and let $P_D$ denote the Legendre polynomial of degree $D$, normalized by $P_D(1)=1$. The unit reduces to $P_D(0)^2$ for $e=0$ and to $P_D'(0)^2$ for $e=1$.

If $p\ge5$ exceeds the reduced denominator of $a$, start with $a_0=a$ and iterate $a_{j+1}=a_j'$. Let $\epsilon_j\in\{0,1\}$ be the parity of $\sum_{i=0}^{j-1} d_{a_i}$. Then
\begin{equation}\label{branchvaluations}
 v_p(U_a(p^r))=2\sum_{j=1}^r\epsilon_j,\qquad
 v_p(V_a(p^r))=2r-2\sum_{j=1}^r\epsilon_j
 \qquad(r\ge0).
\end{equation}
In this range finite ratios of the sums determine $\lambda$ to arbitrary precision.
\end{main}
The proof in Section~\ref{branch} uses the bilinear theorem below. It avoids a CM assumption. In particular the rule applies when the prime changes the upper parameters and the parities vary with height.

For an integer $d\ge1$ and a list $\boldsymbol\alpha=(\alpha_1,\ldots,\alpha_d)$ in $(0,1)\cap\Q\cap\Z_p$, set $\boldsymbol\alpha^\vee=(1-\alpha_i)_i$ and $\boldsymbol\alpha'=(\alpha_i')_i$. Write
\[
 b_{\boldsymbol\alpha}(n)=\prod_{i=1}^d\frac{(\alpha_i)_n}{n!},\quad
 Y_{\boldsymbol\alpha}(N,x)=
 \left(\sum_{n=0}^{N-1} n^i b_{\boldsymbol\alpha}(n)x^n\right)_{0\le i<d},
 \qquad \prod_{i=1}^d(X+\alpha_i)=\sum_{j=0}^d P_jX^j .
\]
Use column vectors and $0^0=1$. Define a matrix $K_{\boldsymbol\alpha,x}$ by its bilinear pairing on two columns $v,w$ indexed from zero,
\begin{align}
 v\tr K_{\boldsymbol\alpha,x}w
 ={}&\sum_{i=0}^{d-1}(-1)^i v_{d-1-i}w_i\notag\\
 &-x\sum_{j=1}^d P_j\sum_{i=0}^{j-1}(-1)^i v_{j-1-i}
 \sum_{k=0}^i\binom ik w_k .\label{pairing}
\end{align}
Let $\OO$ denote the ring of integers of a finite extension of $\Q_p$, let $x,1-x\in\OO^\times$, $q\in 1+p\OO$, $x'=x^p/q$. The integral moment matrix $F_{\boldsymbol\alpha}$ is the degree-$<d$ remainder of the digit division of Section~\ref{duality}, with the same $x,q$ for both lists. It is characterized by that division, which is recalled below from \cite[Theorem 10.2]{bounds}.

\begin{main}[Dual transfer]\label{dualmain}
For the above data
\begin{equation}\label{dualrelation}
 F_{\boldsymbol\alpha}\tr K_{\boldsymbol\alpha,x} F_{\boldsymbol\alpha^\vee}
 =p^{d-1}K_{\boldsymbol\alpha',x'} .
\end{equation}
If $s_1\le\cdots\le s_d$ are the valuations of the invariant factors of $F_{\boldsymbol\alpha}$, those for the dual list are $d-1-s_d,\ldots,d-1-s_1$. For $d\le p$ they are $0,1,\ldots,d-1$ on both sides. For lengths $N,M\ge1$ put
\[
 J_{\boldsymbol\alpha}(N)=p^{\wt(d)}N^d b_{\boldsymbol\alpha'}(N)(x')^N\OO ,
 \qquad
 \mathcal B_{\boldsymbol\alpha,x}(N,M)=
 Y_{\boldsymbol\alpha}(N,x)\tr K_{\boldsymbol\alpha,x}
 Y_{\boldsymbol\alpha^\vee}(M,x).
\]
Then
\[
 \mathcal B_{\boldsymbol\alpha,x}(pN,pM)-
 p^{d-1}\mathcal B_{\boldsymbol\alpha',x'}(N,M)
 \in J_{\boldsymbol\alpha}(N)+J_{\boldsymbol\alpha^\vee}(M).
\]
The exact expansion, including two independently chosen partial blocks, is given in Section~\ref{duality}.
\end{main}

\subsection{Distribution of the cut errors}
\begin{main}[Uniform concentration bound]\label{intro:gap}
Fix either row of Family 10 and $p\ge7$. In any interval of $m$
consecutive cuts from $1,\ldots,p$, with $1\le m\le p$, choose
an arbitrary target in $\mathbb F_p$ for each possible crossed set
$I_L$. For every $1\le H\le p-1$ the number of cuts for which
$F_L(0)$ reduces to the target for that set is at most
\[
 4+\frac{m-1}{H+1}+\frac{H^2}{2}.
\]
In particular at most $4+\tfrac32 m^{2/3}$ cuts in the interval
can have a zero of $F_L$ on the closed unit disk over $\C_p$.
\end{main}
Take $H=\lfloor m^{1/3}\rfloor$ for the last estimate. The proof
in Section~\ref{sec:gaps} gives a rank-independent argument with a
degree bound and an explicit nonvanishing test.
Theorem~\ref{gap:many} controls several target vectors at once.
Corollary~\ref{gap:collisions} gives at least a constant times
$\sqrt m$ distinct residues on the same interval. Counting all zeros
with multiplicities costs $O(p\log p)$ over the whole block by
Theorem~\ref{gap:zeros}.

\subsection{The exceptional prime at the half cut}
For the half cut, call $p$ exceptional in a given row if
$F_{(p+1)/2}(0)$ is divisible by $p$. Theorem~\ref{window}
changes the order of the two finite indices. For any $M\ge3$,
a single rational sum of $M$ terms in each row detects all the
exceptional primes in $(2M,5M/2+1]$ by one gcd with a factorial
quotient. The resulting sequence of gcds tests first-digit
uniqueness without quantifying over primes. Proposition~\ref{commonsequence}
also gives a common three-coordinate affine recurrence for the two rows.
Proposition~\ref{polebound} excludes a rational antidifference
of uniformly bounded degree even on the contributing indices.
The method extends to cuts that vary affinely in $p$ within each
residue class and allows other parameter lists.
Corollary~\ref{cor:range100} certifies that $(3/10,31)$ is the only
exceptional pair through $10^8$. Uniqueness over all primes
is open. Theorem~\ref{simjets} treats higher digits simultaneously,
at one prescribed cut per prime and row, in
$\widetilde O(h^2 X)$ bit operations up to $X$ at precision $p^h$.

\subsection{A cubic period visible in the unit products}
For $a=a_-,a_+$ let $U_-,U_+$ denote the respective analytic
interpolations of $c_a(pn)/c_{\pi_p(a)}(n)$ on the integral
disk, as constructed in Section~\ref{block}. In the following
statement the product at a half-integer is evaluated in this
interpolation. Let $\eta=\leg5$, take $r^2=5$ and put
$\varphi=(1+r)/2$.
\begin{main}[A period and two exact valuations]\label{intro:unit}
For $p\ge7$ and $D=\log_p(U_-/U_+)$ we have
\[
 D'(0)=-6r(p-\eta)\log_p\varphi .
\]
The cubic coefficient is the Coleman period in
\eqref{eq:ladder}. For each prime $7\le p\le10^6$ and each
$P\in\{U_-,U_+\}$, the following holds for all $X\in\C_p$
with $|X|\le1$.
\begin{align*}
 v_p(P(X)P(1)^{-X}-1)
       &=3+\mathbf1_{p=73}+v_p(X(X^2-1)),\\
 v_p(P(X)/P(X/2)^2-1)
       &=3+\mathbf1_{p=73}+3v_p(X).
\end{align*}
\end{main}
Theorems~\ref{thm:measure} and \ref{thm:goldrecovery} hold for all
$p\ge7$. Only the list of exceptional gains in
Proposition~\ref{prop:unitcensus} uses a finite enumeration.
Theorem~\ref{thm:oddrecovery} gives a rational extraction formula
in every odd weight at least three, with an explicit precision bound.
For the half-cut error itself Corollary~\ref{threeproducts} gives
the complete reduction modulo $p^3$ using indices below the cut,
including primes where a two-node linear system degenerates.

\subsection{Two different exceptional primes}
The prime $31$ occurs in an incomplete block. The prime $73$
occurs in the analytic units of the complete block. Two
different calculations explain the distinction.

\begin{main}[Half cut]\label{intro:leg6}
Let $D$ be the smaller of $d_a,d_{1-a}$, $P_D$ the Legendre
polynomial of degree $D$, normalized by $P_D(1)=1$, and
$T=11\sqrt6/27$. For either row and every prime $p\ge7$,
\[
             P_D(T)=0\bmod p\quad\Longleftrightarrow\quad
                        \leg6\eps_a=-1.
\]
For that row there is an explicit affine linear equation over
$\mathbb F_p$ testing first-digit exceptionality in the two
quadratic unit quotients of $(-1+2\sqrt{-2})/3$ and $5+2\sqrt6$.
The equation applies for either sign.
\end{main}
Theorem~\ref{thm:twoquadratic} gives the equation. The
coefficients are values of rational polynomials constructed by
two triangular recurrences. Corollary~\ref{cor:otherleg} isolates
two finite conditions under which the calculation extends to
other marked points.

For a unit factor $P$ call the divisibility of
$p^{-3}[X^3]\log_p P$ by $p$ a cubic gain. Write
$\omega$ for the Teichm\"uller character and $\psi$ for the
quadratic character of conductor five. The $p$-class group is
the $p$-primary part of the ideal class group.
\begin{main}[Odd characters]\label{intro:minus6}
For $p\ge7$ and $p\ne73$, both $U_-$ and $U_+$ have a cubic
gain if and only if the $\omega^3$ and $\psi\omega^3$
components of the $p$-class group of $\Q(\sqrt5,\zeta_p)$
are both nonzero, where $\zeta_p$ is a primitive $p$th root
of unity. The only simultaneous gain for $7\le p<10^{11}$ is
at $73$. For every $p\ge7$ the orders of all odd components
can be recovered from finitely many values of $U_\pm$ at
nonnegative integers.
\end{main}
Section~\ref{sec:classsix} proves the assertion. The finite
range uses \cite[Theorem 1.1]{BHMT}. The class group
interpretation uses the characterwise class number formula
of Mazur and Wiles \cite{MW,RubinES}.

\subsection{Relation to earlier work}
Our geometric argument starts from two signed
rows and the full and half grids. Sections~\ref{lift}--\ref{vertical}
and Appendix~\ref{app:cert} give the full proof, including the
second-kind calculation. The extensions include the boundary prime 7, the sharper filtration at the exceptional disk, arbitrary cuts, recovery of three digits for every cut, an arbitrary-rank cut principle, and a necessity and sufficiency result for simultaneous variation.

Theorem 10.2 of \cite{bounds} already gives a moment matrix in arbitrary rank with this filtration when $1-x$ is a unit. For $x=z_0$, $q=x^{p-1}$ and the present three parameters, it supplies the generic matrix endpoint away from 11. Here $1-z_0=2\cdot11^2/243$. Our additional tasks are to identify an exact signed row by complex multiplication (CM), extend the divided error to that disk and retain the crossed factors in each partial block. We give the division argument to fix the varying lift and the conventions. Related precedents include the comparison at a pole in \cite{PMblocks}, the study of inert CM points and endpoint columns in \cite{Dil9}, analytic primitives in \cite{primitives} and the comparison of two truncations in \cite{SunCuts}. The genus-two family belongs to the real multiplication construction in \cite{TTV}. The rational correspondence at the special fibre is due to van Wamelen \cite{vwproof}. No claim of priority is made for these constructions.

The ranks in Theorem~\ref{dualmain} concern paired lists and a specific division normalization. For background on Frobenius structures we refer to Kedlaya \cite{KedHG}. In rank three \cite[Section 3, equation (11)]{Dil9} already uses a quadratic similitude. Its Section 12 studies a branch neighbourhood, with $1\le v_p(R(w))<\infty$ in the CM setup there. Theorem~\ref{branchmain} concerns the actual centre and arbitrary rational complementary parameters. The finite polynomial calculation has antecedents in the finite Clausen method of \cite{LiSun}, and arbitrary-length congruences for repeated half parameters are studied in \cite{BD}. Our claim here is the exact two-row classification with shifted parameters. The Legendre identity, the existence of unit roots and the method of adjunction are classical. We do not claim independent novelty for a zero count by preparation, already used in \cite[Section 12]{Dil9}.

\section{Proof strategy and dependencies}\label{strategy}
The diagram follows Theorems~\ref{thm:factor}--\ref{deform}. The geometric computation fixes a scalar over a field. The divisibility comes from a different computation in an integral norm. A common polynomial lift lets us multiply the two matrices before specializing. In the following diagram dashed boxes indicate external inputs, plain boxes internal steps, and shaded boxes main results. An arrow indicates a mathematical dependency.
\begin{center}
\begin{tikzpicture}[
 stepp/.style={draw,thin,rounded corners=2pt,align=center,text width=3.8cm,inner sep=4pt,font=\small},
 ext/.style={stepp,dashed,draw=citeblue},
 result/.style={stepp,thick,fill=black!6},
 ed/.style={-{Stealth[length=1.7mm]},thin}]
 \node[ext] (cm) at (-4.9,0) {CM correspondence\\\cite[\S11.3]{vwproof}};
 \node[ext] (coh) at (0,0) {Fibre comparison\\\cite[2.6, 4.1]{vdB}, \cite{BLR}};
 \node[stepp] (bl) at (4.9,0) {Varying lift and\\division, \S\S\ref{lift}--\ref{block}};
 \node[stepp] (ln) at (-4.9,-1.6) {CM eigenlines\\\S\ref{geometry}, Appendix~\ref{app:cert}};
 \node[stepp] (fr) at (0,-1.6) {Geometric matrix\\\S\S\ref{mw}, \ref{vertical}};
 \node[stepp] (ar) at (4.9,-1.6) {Arithmetic matrix\\and gauge, \S\ref{geometry}};
 \node[stepp] (sc) at (0,-3.2) {Rigidity and scalar\\\S\ref{rigid}};
 \node[result] (a) at (0,-4.8) {Theorem~\ref{thm:factor}\\signed endpoint};
 \node[result] (b) at (0,-6.4) {Theorem~\ref{allcuts}\\all final digits};
 \node[result] (c) at (0,-8) {Theorem~\ref{deform}\\first variation};
 \draw[ed] (cm)--(ln); \draw[ed] (ln)--(fr); \draw[ed] (coh)--(fr);
 \draw[ed] (bl)--(ar); \draw[ed] (bl.south west)--(fr.north east);
 \draw[ed] (fr)--(sc); \draw[ed] (ar.south west)--(sc.north east);
 \draw[ed] (sc)--(a); \draw[ed] (ar.south) |- (a.east);
 \draw[ed] (ln.south) |- (a.west); \draw[ed] (a)--(b); \draw[ed] (b)--(c);
\end{tikzpicture}
\end{center}
The zero count uses exact rational samples and a contraction in the Tate algebra. Theorem~\ref{deform} needs the cut identity alone. Neither depends on a finite prime search.

For the two general theorems the dependence is shorter. The proof of Theorem~\ref{dualmain} uses the division in Section~\ref{block} and the formal adjoint. The proof of Theorem~\ref{branchmain} uses that pairing, the ordinary-point construction in Lemma~\ref{disk} and the norm argument of Section~\ref{finish}. Neither additional theorem uses a genus-two correspondence. Section~\ref{lower} treats mixed lower parameters, and Section~\ref{tree} treats singular residue classes. Appendix~\ref{oldweights} gives a two-grid construction without testing primality.
\begin{center}
\begin{tikzpicture}[
 unit/.style={draw,rounded corners=2pt,align=center,text width=3.6cm,inner sep=4pt,font=\small},
 answer/.style={unit,thick,fill=black!6},
 dep/.style={-{Stealth[length=1.7mm]}}]
 \node[unit,draw=citeblue,dashed] (g) at (-4.8,0) {Moment division\\\cite[Theorem 10.2]{bounds}};
 \node[unit] (d) at (0,0) {Adjoint and\\reflection, \S\ref{duality}};
 \node[unit] (a) at (4.8,0) {Regular extension\\\S\S\ref{rigid}--\ref{finish}};
 \node[answer] (e) at (-2.4,-1.65) {Theorem~\ref{dualmain}\\dual pairing};
 \node[unit] (p) at (2.4,-1.65) {Parity and the\\first column, \S\ref{branch}};
 \node[answer] (b) at (0,-3.3) {Theorem~\ref{branchmain}\\two signed rows};
 \draw[dep] (g)--(e); \draw[dep] (d)--(e); \draw[dep] (a)--(p);
 \draw[dep] (e)--(b); \draw[dep] (p)--(b);
\end{tikzpicture}
\end{center}
For Theorem~\ref{intro:gap} the arrows run from the cut formula
to the local factorization in Section~\ref{sec:gaps} and the degree
bound in Theorem~\ref{gap}. Proposition~\ref{gap:geometric} removes
the restriction on the gap up to $p-1$. The several-length bound
in Theorem~\ref{gap:many} gives Corollary~\ref{gap:collisions}.

\begin{center}
\begin{tikzpicture}[x=4.7cm,y=1.7cm,>=Stealth,font=\small,
 proofbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=11mm},
 goal/.style={proofbox,thick,fill=black!6}]
\node[proofbox] (sp) at (0,0) {Digit specialization\\Theorem~\ref{reciprocal}};
\node[proofbox] (pair) at (1,0) {Central sign\\Theorem~\ref{oppositedigits}};
\node[proofbox] (h) at (2,0) {Half products\\Corollary~\ref{threeproducts}};
\node[proofbox] (meas) at (0,-1) {Character calculation\\Theorem~\ref{thm:measure}};
\node[proofbox] (ladder) at (0,-2) {Cubic period\\Proposition~\ref{prop:ladder}};
\node[proofbox] (reco) at (1,-1) {Recovery\\Theorem~\ref{thm:goldrecovery}};
\node[proofbox] (table) at (2,-1) {Moment census\\Prop.~\ref{prop:unitcensus}};
\node[goal] (claim) at (1,-2) {Theorem~\ref{intro:unit}\\two valuation laws};
\draw[->](sp)--(pair);\draw[->](pair)--(h);\draw[->](h)--(reco);
\draw[->](meas)--(ladder);\draw[->](meas)--(reco);\draw[->](reco)--(table);
\draw[->](reco)--(claim);\draw[->](table)--(claim);\draw[->](ladder)--(claim);
\end{tikzpicture}
\end{center}
The reflection of Section~\ref{duality} enters the central sign.
The four-specialization identity is proved in full in
Proposition~\ref{prop:ladder}. Theorem~\ref{thm:oddrecovery}
uses the character calculation and the coefficient bounds
of Theorem~\ref{thm:goldrecovery}.

\begin{center}
\begin{tikzpicture}[x=4.7cm,y=1.6cm,>=Stealth,font=\small,
 proofbox/.style={draw,rounded corners=2pt,align=center,text width=39mm,minimum height=11mm},
 goal/.style={proofbox,thick,fill=black!6}]
\node[proofbox] (m) at (0,0) {Block columns\\Lemma~\ref{weight}};
\node[proofbox] (b) at (1,0) {Cubic moments\\Theorem~\ref{thm:twobern}};
\node[proofbox,draw=citeblue,dashed] (mw) at (2,0) {Class formula\\\cite{MW,RubinES}};
\node[goal] (q) at (0,-1) {Half cut\\Theorem~\ref{intro:leg6}};
\node[proofbox] (z) at (1,-1) {Finite range\\Corollary~\ref{cor:hundredb}};
\node[proofbox] (c) at (2,-1) {Odd components\\Theorem~\ref{thm:classcriterion}};
\node[proofbox] (w) at (0,-2) {Other points\\Corollary~\ref{cor:otherleg}};
\node[goal] (j) at (1,-2) {Cubic gains\\Theorem~\ref{intro:minus6}};
\node[proofbox] (a) at (2,-2) {Recovery\\Theorem~\ref{thm:minus6}};
\draw[->](m)--(q);\draw[->](q)--(w);\draw[->](b)--(z);\draw[->](b)--(c);
\draw[->](mw)--(c);\draw[->](c)--(a);\draw[->](z)--(j);\draw[->](a)--(j);
\end{tikzpicture}
\end{center}
The input from \cite{BHMT} is used only in the finite range at
the centre of this diagram. The two outer calculations work at
every admissible prime.

\section{A lift adapted to the CM point and both cusps}\label{lift}
For the proof of Theorem~\ref{thm:factor}, use $b,\eps_a$ as in \eqref{signintro} and $\beta_0=(p-2)/(p-1)$. Fix a finite unramified extension $K/\Q_p$ containing the roots of unity and radicals below, enlarged when necessary. Let $\sigma$ be its arithmetic Frobenius, $\OO$ its valuation ring and $|p|=p^{-1}$. Choose compatible algebraic numbers using an embedding into an algebraic closure of $\Q_p$. Set
\[
 T=11\sqrt6/27,\qquad T^*=\sigma T=\leg6 T,\qquad
 z=z(t)=1-t^2,\qquad z(T)=z(T^*)=z_0.
\]
For both transports we use the polynomial lift
\begin{equation}\label{phi}
 h(t)=t\sum_{j=0}^{p-1}\frac{\binom{2j}{j}}{4^j}z^j,\qquad
 u=\phi(t)=h(t)+(T^*-h(T))(z/z_0)^p,\qquad s=1-u^2.
\end{equation}
\begin{lemma}\label{adapt}
We have $\phi(T)=T^*$, $\phi(\pm1)=\pm1$, $\phi(t)\equiv t^p\bmod p$ and
\[
 s=z^p D(t),\qquad D(t)\in1+p\OO[t].
\]
\end{lemma}
\begin{proof}
The truncated binomial series in $h$ represents $(1-z)^{-1/2}$ modulo $z^p$. Thus $1-h^2$ is divisible by $z^p$. Modulo $p$, its underlying series through degree $p-1$ is $(1-z)^{(p-1)/2}$, so $h\equiv t^p$. This puts $T^*-h(T)$ in $p\OO$ and the correction preserves the divisibility. Reducing $z^pD=1-u^2$ modulo $p$ and cancelling $z^p$ proves the assertion.
\end{proof}
Consider the affinoids in the $t$-line
\[
 \XX=\{|t|\le1,\ |z|=1\},\quad \TT=\{|t|=1\},\quad \YY=\XX\cap\TT .
\]
On $\TT$ we have $|u|=1$, and on $\XX$ we have $|s|=1$. The ratio $q=z^p/s$ means $D^{-1}$ even at $z=0$. On $|t|\le1$ it belongs to $1+p\OO\langle t\rangle$.

\begin{lemma}\label{norm}
Restriction from either $\XX$ or $\TT$ to $\YY$ is isometric for the supremum norm, with closed image.
\end{lemma}
\begin{proof}
The integral models are given by adjoining $z^{-1}$ or $t^{-1}$ to $\OO\langle t\rangle$ and completing, and by adjoining both for $\YY$. Their reductions are the corresponding localisations of $k[t]$ for $k=\OO/p$. They are reduced, and the maps of reductions are injective. Explicitly, a nonzero reduced function stays nonzero at some point over $\bar k$ away from $0,1,-1$. Lifting this point shows that a function with nonzero reduction has norm one on $\YY$. Scaling by a power of $p$ proves isometry and completeness gives closedness. The same injective reductions into domains show norm multiplicativity, hence the absence of nontrivial idempotents. The three affinoids are connected. In particular analytic functions with zero derivative on them are constant.
\end{proof}

\section{Digit blocks with a variable short argument}\label{block}
Let $\mathcal A_a=\{1/2,a,1-a\}$ and $P_a(X)=\prod_{\alpha\in\mathcal A_a}(X+\alpha)$. For $\alpha\in\mathcal A_a$ let $d_\alpha\in\{0,\ldots,p-1\}$ be congruent to $-\alpha$ modulo $p$. The list $(\alpha+d_\alpha)/p$ is $\mathcal A_b$, as one sees by reducing numerators modulo $10$. Indeed, for $\alpha=m/10$, the shifted numerator is the unique integer in $[1,9]$ congruent to $p^{-1}m\bmod 10$. Thus $p\equiv\pm1\bmod10$ preserves the two complementary pairs and $p\equiv\pm3\bmod10$ exchanges them, in agreement with quadratic reciprocity. At $p=7$ the digit of $7/10$ is zero and the same rule applies. In particular the exchange in the arithmetic block is precisely the one in $\rho(p)$.

\begin{lemma}[Filtration]\label{filtration}
The function $\wt$ is nondecreasing, $\wt(i+j)\le\wt(i)+\wt(j)$, $\wt(j)\ge\lceil\beta_0 j\rceil$, and $\wt(j)=j$ for $0\le j\le p-1$.
\end{lemma}
\begin{proof}
Legendre's formula gives $v_p(m!)\le(m-1)/(p-1)$ for $m\ge1$. Thus the minimum exists, with the claimed lower bound. For $m\ge p$ we have $m-v_p(m!)\ge p-1$, and below $p$ the value is $m$. For subadditivity take minimizing integers $m,n$ and apply $v_p\binom{m+n}{n}\ge0$. Monotonicity follows by nesting the index sets.
\end{proof}
Products preserve a coefficient bound $\wt(k)$ by subadditivity and the ultrametric inequality. Translation by an integral constant preserves any nondecreasing lower bound tending to infinity, by expansion of each monomial and uniform convergence. At $k=p-4$ the bound in \eqref{eq:fbnd} is $p-4$, one better than the rounded bound $\lceil(k+3)(p-2)/(p-1)\rceil-3$.

\subsection{An analytic quotient}
For nonnegative integers $n$ put $U(n)=c_a(pn)/c_b(n)$. Removing factors divisible by $p$ in each full block gives $U(0)=1$ and
\[
 \frac{U(n+1)}{U(n)}=Q(n),\qquad
 Q(X)=\frac{\displaystyle\prod_{\alpha\in\mathcal A_a}
 \prod_{\substack{0\le i<p\\i\ne d_\alpha}}(pX+\alpha+i)}
 {\displaystyle\prod_{i=1}^{p-1}(pX+i)^3}.
\]
Thus $U(n)$ is a unit. Treating $pX$ as an independent variable shows that $Q-1\in p\Z_p[[pX]]$, since each list of units reduces to the nonzero residues.

For $\Delta f(n)=f(n+1)-f(n)$ this implies
$\Delta^j(Q-1)(n)\in p^{j+1}\Z_p$ by expansion in $pX$. From $\Delta U=(Q-1)U$ and the finite difference product rule we get $\Delta^k U(n)\in p^k\Z_p$ by induction, uniformly in $n$. Therefore
\[
 U(X)=\sum_{k\ge0}\Delta^kU(0)\binom Xk,\qquad
 \vp([X^j]U)\ge\wt(j),
\]
because the contributing indices have $k\ge j$ and $k-\vp(k!)\ge\wt(j)$. At nonnegative integers binomial inversion gives the prescribed values. This is an overconvergent interpolation, meaning convergence on some disk of radius greater than one.

More explicitly, with $E$ the shift by one,
\[
 \Delta^{k+1}U=
 \sum_{j=0}^k\binom{k}{j}
 (\Delta^j(Q-1))\, E^j\Delta^{k-j}U .
\]
Each summand has valuation at least $j+1+(k-j)$. For the passage
to powers, $k!\binom Xk$ has integral coefficients, so the tail from
index $k$ on has Gauss norm at most $p^{-\wt(k)}$.
The same reasoning applies to $q^X$ using $\log q\in p\OO\langle t\rangle$.
The coefficients of the exponential have valuation at least $k-v_p(k!)\ge\wt(k)$.

For a polynomial weight $W$, with coefficients allowed to depend on $t$, put
\[
 R_j(X)=\frac{\prod_{\alpha\in\mathcal A_a}(pX+\alpha)_j}{(pX+1)_j^3},
 \qquad
 \BB W=q^X U(X)\sum_{j=0}^{p-1}z^j R_j(X)W(pX+j).
\]
Here $q^X=\exp(X\log q)$. In the norm of $\TT$, for $W=1,X,X^2$ the coefficients $[X^k]\BB W$ have valuation at least $\wt(k)$. Indeed $R_j$ has integral coefficients in $pX$ for $j<p$ and the exponential has the same bound as $U$. At each nonnegative integer $n$,
\begin{equation}\label{digit}
 c_b(n)s^n(\BB W)(n)=\sum_{j=0}^{p-1}c_a(pn+j)z^{pn+j} W(pn+j).
\end{equation}

\subsection{Division and the exact boundary}
Use the difference operator
\[
 \LL_{b,s}f=sP_b(X)f(X+1)-X^3 f(X).
\]
On $X^k$ the leading term is $(s-1)X^{k+3}=-u^2X^{k+3}$.
On $\TT$ this divisor is a unit of norm one, and all lower coefficients have norm at most one. Dividing polynomials downwards and taking limits gives a unique representation $\BB W=R+\LL_{b,s}f$ with $\deg R\le2$ and $f$ restricted in $X$. Indeed both division maps are bounded, and applying them by continuity to $\LL_{b,s}$ of polynomial approximations proves uniqueness. Define $H$ and $f=(f_0,f_1,f_2)\tr$ by
\begin{equation}\label{division}
 \BB(1,X,X^2)\tr=H(t)(1,X,X^2)\tr+p^3\LL_{b,s}f .
\end{equation}
The coefficient of $X^k$ in the quotient only receives contributions from input degrees $\ge k+3$. Hence
\begin{equation}\label{fb}
 \|[X^k]f\|_{\TT}\le p^{3-\wt(k+3)}.
\end{equation}
In particular $f$ is integral for $p\ge7$.

For precision, truncate the input after degree $D$. Both projected
parts before dividing by $p^3$ change by at most
$p^{-\wt(D+1)}$ on increasing $D$, since each elimination
is nonexpanding. Translation by one is also nonexpanding.
Thus evaluating the limiting identity at integer indices introduces
no length-dependent denominator. In the weighted sum the two terms
of $\LL_{b,s}f$ are successive differences of
$n^3 c_b(n)s^n f(n)$. The lower term vanishes even at length one.

Both $H$ and $f$ extend to a strict neighbourhood of $\TT$. Here and below this means an annulus with inner radius slightly below 1 and outer radius slightly above 1. To see the estimate, on a sufficiently thin such annulus the norm of $q-1$ is at most $p^{-1+\eta}$ for arbitrarily small fixed $\eta>0$. The input has decay at least $(\beta_0-\eta)k$ up to an additive constant in the valuation. This follows from the same exponential estimate and the finite sum defining $\BB$. In division each elimination costs at most the factor
$\max(1,\|s\|)\max(1,\|u^{-2}\|)$, which tends to one as the annulus shrinks. For a degree $n$ monomial at most $n$ eliminations are required. The resulting bounds still give positive exponential decay. This also justifies termwise differentiation after shrinking slightly.

Write $Y_a(N,z)=\sum_{n<N}c_a(n)z^n(1,n,n^2)\tr$. The identity
$c_b(n)P_b(n)=(n+1)^3c_b(n+1)$ gives, by \eqref{digit} and \eqref{division},
\begin{equation}\label{tel}
 Y_a(pN,z)-H Y_b(N,s)=p^3 N^3 c_b(N)s^N f(N).
\end{equation}
At $t=1$ the term $j=0$ alone survives and $\LL_{b,0}=-X^3$. Thus $H(1)$ is upper triangular with diagonal $1,p,p^2$, even when $q(1)\ne1$.

\subsection{Horizontal equation and conventions}
Denote the companion matrix by
\[
 A_a^{\rm cyc}(z)=
 \begin{pmatrix}0&1&0\\0&0&1\\
 \frac{a(1-a)z}{2(1-z)}&\frac{(a(1-a)+1/2)z}{1-z}&\frac{3z}{2(1-z)}
 \end{pmatrix}.
\]
We write images of basis elements as rows. A column of basis elements $e$ with connection matrix $A$ satisfies $\nabla e=Ae$, and a class is represented by a row acting on $e$. Put $\partial=d/dt$. On $\YY$,
\begin{equation}\label{hor}
 \partial H=(z'/z) A_a^{\rm cyc}(z)H-H(s'/s) A_b^{\rm cyc}(s).
\end{equation}
Indeed, for polynomials $g,W$ one has
\begin{align*}
 \BB\LL_{a,z}g&=\LL_{b,s}\big(p^3q^XU(X)g(pX)\big),\\
 (\partial+(s'/s)X)\BB W&=\BB\big((\partial+(z'/z)X)W\big).
\end{align*}
The first identity telescopes at each nonnegative integer $X$ and then extends by the identity principle in $X$, using an accumulation point at zero. Its upper endpoint uses
$U(X)P_a(pX+p-1)R_{p-1}(X)=p^3P_b(X)U(X+1)$.
The second follows from $q'/q=pz'/z-s'/s$. The operator $\partial+(s'/s)X$ commutes with $\LL_{b,s}$, and likewise on the other side. Reduction of $X(1,X,X^2)\tr$ uses the relation $\LL_{a,z}1=0$ in the quotient and gives the displayed companion matrix. Passing the two identities to the quotient now proves \eqref{hor}.

To make the differentiation of a quotient explicit, put
$D_s=\partial+(s'/s)X$. Then $D_s(sP_b(X)g(X+1))$
equals $sP_b(X)(D_s g)(X+1)$, the additional $s'$ term accounting
for the shift. The term $-X^3g$ commutes separately.
Polynomial truncations converge along with their derivatives on a
slightly smaller strict neighbourhood. Thus $D_s$ preserves the
image of the difference operator also for the restricted quotient
in \eqref{division}. The calculation takes place where $s,z$ are
units, before any use of the cusp.

\section{The geometric connection and the CM lines}\label{geometry}
Write $H^1_{\rm dR}$ for first algebraic de Rham cohomology, $\nabla_t$ for its Gauss--Manin derivative, and $\mathrm d_x$ for the differential along a fibre. On the domain $z=1-t^2$ invertible take the smooth projective model of
\[
 C_t:\quad y^2=f_t(x)=x^5-5x^3+5x-2t.
\]
The discriminant in $x$ is $50000(1-t^2)^2$. At infinity take $v=1/x$, $w=y/x^3$ so that $w^2=v(1-5v^2+5v^4-2tv^5)$. These two charts give good reduction on $\XX$ for every $p\ge7$. Let $\omega_j=x^j\dd x/y$, $0\le j\le3$, and set
\[
 (\Omega_-,E_-)=(\omega_1,\omega_0-\omega_2),\qquad
 (\Omega_+,E_+)=(\omega_0,2\omega_1-\omega_3).
\]
These two pairs give a basis of $H^1_{\rm dR}$. Indeed each $\omega_j$ is regular at the finite branch points. At infinity $x=w^{-2}$ is a formal parametrization with $y=w^{-5}(1+O(w^4))$ up to sign, with only even powers in the parenthesis. There is no residue. A linear combination exact as a differential of the second kind has a primitive with no finite pole and pole order at most three at infinity. Its odd part is a polynomial in $x$ times $y$, necessarily zero since each nonzero such function has pole order at least five. The four forms are linearly independent, and the genus-two de Rham space has dimension four. The change from these forms to the two displayed pairs is invertible.

\subsection{Two regular blocks}
In the respective pairs the connection matrices are
\[
 D_a(t)=\frac{a}{t^2-1}\begin{pmatrix}-t&1\\-1&t\end{pmatrix}.
\]
For explicit verification, write $(g_1,g_2)=(x,1-x^2)$ or $(1,2x-x^3)$ as appropriate. For row $i$ the difference between $\partial_t(g_i\dd x/y)$ and row $i$ of $D_a(g_1,g_2)\tr\dd x/y$ is $\mathrm d_x(P_i/y)$. With common denominator $5(t^2-1)$ the two numerators are
\[
\begin{array}{c|cc}
 & P_1\text{ numerator}&P_2\text{ numerator}\\ \hline
 - & -tx^2+2t+x^3-3x&tx^3-3tx-x^2+2\\
 + & -tx+x^4-4x^2+2&tx^4-4tx^2+2t-x .
\end{array}
\]
The calculation takes place away from $y=0$ and the forms of the second kind represent the indicated projective classes.

For a two by two matrix $G$ write $\Sq(G)$ for substitution on the column $(v_1^2,v_1v_2,v_2^2)\tr$ induced by $v\mapsto Gv$. This is multiplicative. The symmetric square connection in the regular basis $(\Omega_a^2,\Omega_a E_a,E_a^2)\tr$ is
\[
 C_a(t)=\frac{a}{t^2-1}
 \begin{pmatrix}-2t&2&0\\-1&0&1\\0&-2&2t\end{pmatrix}.
\]
Products here are symmetric tensors. Define
\begin{equation}\label{basis}
 M_a(t)=\begin{pmatrix}
 1&0&0\\ t&t/a&0\\
 (a+t^2-1)/a&((2a+1)t^2-1)/a^2&2t^2/a^2
 \end{pmatrix},\qquad \det M_a(t)=2t^3/a^3 .
\end{equation}
Using $\theta=-z\partial_t/(2t)$, this matrix takes the cyclic column formed by $\Omega_a^2$ and its first two $\nabla_\theta$ derivatives to the regular column. Equivalently, direct multiplication gives
\[
 \partial M_a+(z'/z) M_a A_a^{\rm cyc}=C_a M_a.
\]
Consequently on $\YY$ the regular arithmetic matrix
\begin{equation}\label{R}
 \HR=M_a(t)H(t)M_b(u)^{-1}
 \quad\text{satisfies}\quad \partial\HR=C_a(t)\HR-\HR\,u'C_b(u).
\end{equation}
The formula for $\HR$ is analytic on $\TT$ and a strict neighbourhood. Its definition so far involves no geometric Frobenius.

\subsection{A concrete endomorphism at the special fibre}
Put $d=\sqrt6/3$, $v_0^2=\sqrt6/27$. The substitution $x=dX$, $y=v_0Y$ identifies $C_T$ with
\[
 C:\quad Y^2=f(X)=4X^5-30X^3+45X-22 .
\]
Write $\xi_j=X^j\dd X/Y$ for $0\le j\le3$. With complex signs fixed before the $p$-adic embedding, let
\[
 \lambda_-=\mu=i\sqrt{5-\sqrt5},\qquad
 \lambda_+=\nu=-i\sqrt{5+\sqrt5}.
\]
Use $x,y$ temporarily as affine coordinates on this last curve $C$, so $\xi_i=x^i\dd x/y$. In this calculation $s$ denotes a radical. Put
\[
s=\sqrt5,\qquad \mu=i\sm,\qquad \nu=-i\spu,\qquad c=\frac\nu\mu=-\frac{1+\sqrt5}2 .
\]
The value of $c$ follows from $\sqrt{(5+\sqrt5)/(5-\sqrt5)}=(5+\sqrt5)/\sqrt{20}=(1+\sqrt5)/2$. Note $\mu^2=\sqrt5-5$.

\subsection{The trace calculation}
P.~van Wamelen \cite[\S11.3]{vwproof} supplies the CM correspondence. Appendix~\ref{app:cert} lists its normalized rational functions $S,P\in\Q(\sqrt5)(x)$. For a point $(x,y)\in C$ let $X_1,X_2$ be the roots of
\[
U(X)=X^2-S(x)X+P(x),
\]
and put
\begin{equation}\label{eq:Y}
Y_i=\frac{y\,\bigl(S'(x)X_i-P'(x)\bigr)}{\nu X_i+\mu x-\nu S(x)}=\frac{y\,\bigl(S'X_i-P'\bigr)}{\mu\,(cX_i+x-cS)}\qquad(i=1,2),
\end{equation}
primes denoting $\dd/\dd x$. Proposition~\ref{prop:corr} in Appendix~\ref{app:cert} shows $Y_i^2=f(X_i)$. The map $(x,y)\mapsto[(X_1,Y_1)+(X_2,Y_2)-2\infty]$ is a rational map $C\dashrightarrow J(C)$ to its Jacobian, which extends to a morphism $\psi_C$ because $C$ is a smooth curve and $J(C)$ is projective. By the universal property of the Jacobian there is a unique homomorphism $\Phi:J(C)\to J(C)$ with $\Phi([P-\infty])=\psi_C(P)-\psi_C(\infty)$. For holomorphic differentials, the Abel map and addition on the Jacobian give the trace formula below. For forms of the second kind this equality holds in cohomology. Indeed, on the normalization of the correspondence the two projections give pullback followed by trace. Integrating along a loop avoiding the branch values gives the sum of the lifted integrals, and small loops around poles have zero integral. This identifies the class by the period pairing. Equivalently, the pushforward on homology of the map to the Jacobian sums the lifts of a cycle over the two sheets. A translation of the Jacobian acts trivially on first cohomology. The equality thus holds after embedding the algebraic data in $\C$, and hence over the number field by faithful extension of scalars. We can subsequently embed that field into $K$. In this sense we have
\[
\Phi^*\Bigl(g(x)\frac{\dd x}{y}\Bigr)=\sum_{i=1}^2 g(X_i)\frac{\dd X_i}{Y_i}.
\]

\begin{proposition}\label{prop:dR}
In $H^1_{\rm dR}(C)$,
\begin{align*}
\Phi^*\xi_0&=\nu\,\xi_0,\\
\Phi^*\xi_1&=\mu\,\xi_1,\\
\Phi^*\xi_2&=\tfrac32(\mu+\nu)\,\xi_0-\mu\,\xi_1-\mu\,\xi_2,\\
\Phi^*\xi_3&=-\tfrac52\nu\,\xi_0+3(\mu+\nu)\,\xi_1-\nu\,\xi_3 .
\end{align*}
\end{proposition}

\begin{proof}
Differentiating $X_i^2-SX_i+P=0$ gives $(2X_i-S)\dd X_i=(S'X_i-P')\dd x$. With $2X_i-S=X_i-X_j$ ($j\ne i$) and \eqref{eq:Y},
\[
\frac{\dd X_i}{Y_i}=\frac{\nu X_i+\mu x-\nu S}{(X_i-X_j)\,y}\dd x=\frac{\mu x-\nu X_j}{X_i-X_j}\cdot\frac{\dd x}{y},
\]
since $\nu X_i-\nu S=-\nu X_j$. Summing over $i=1,2$ gives
\begin{align*}
\sum_i\frac{\mu x-\nu X_j}{X_i-X_j}&=\frac{(\mu x-\nu X_2)-(\mu x-\nu X_1)}{X_1-X_2}=\nu,\\
\sum_i X_i\frac{\mu x-\nu X_j}{X_i-X_j}&=\frac{X_1(\mu x-\nu X_2)-X_2(\mu x-\nu X_1)}{X_1-X_2}=\mu x,\\
\sum_i X_i^2\frac{\mu x-\nu X_j}{X_i-X_j}&=\mu x(X_1+X_2)-\nu X_1X_2=\mu\,(xS-cP)=:\mu h_2,\\
\sum_i X_i^3\frac{\mu x-\nu X_j}{X_i-X_j}&=\mu x(X_1^2+X_1X_2+X_2^2)-\nu X_1X_2(X_1+X_2)\\&=\mu\bigl(x(S^2-P)-cPS\bigr)=:\mu h_3 .
\end{align*}
The first two lines are the first two claims. For $j=2,3$ the rational functions $h_j$ are reduced modulo exact forms. For any rational $R$,
\[
\mathrm d(Ry)=\Bigl(R'y+\frac{Rf'}{2y}\Bigr)\dd x=\bigl(fR'+\tfrac12f'R\bigr)\frac{\dd x}{y}.
\]
Appendix~\ref{app:cert} gives $R_2,R_3$ with
\[
h_j-q_j=fR_j'+\tfrac12f'R_j,\qquad q_2=\tfrac32(1+c)-x-x^2,\quad q_3=-\tfrac52c+3(1+c)x-cx^3 .
\]
So $\Phi^*\xi_j=\mu q_j\dd x/y$ in cohomology, and $\mu c=\nu$ turns $\mu q_2$, $\mu q_3$ into the stated combinations.
\end{proof}

\begin{corollary}\label{cor:eigen}
The classes
\[
\theta_-=3\xi_0-\xi_1-2\xi_2,\qquad \theta_+=-5\xi_0+12\xi_1-4\xi_3
\]
satisfy $\Phi^*\theta_-=-\mu\,\theta_-$ and $\Phi^*\theta_+=-\nu\,\theta_+$, while $\Phi^*\xi_1=\mu\xi_1$ and $\Phi^*\xi_0=\nu\xi_0$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:dR}, the coefficients of $\Phi^*\theta_-$ are
\[
\xi_0:\ 3\nu-2\cdot\tfrac32(\mu+\nu)=-3\mu,\qquad
\xi_1:\ -\mu+2\mu=\mu,\qquad
\xi_2:\ 2\mu,
\]
that is, $\Phi^*\theta_-=-\mu(3\xi_0-\xi_1-2\xi_2)$. For $\theta_+$ we obtain
\[
\xi_0:\ -5\nu+4\cdot\tfrac52\nu=5\nu,\qquad
\xi_1:\ 12\mu-12(\mu+\nu)=-12\nu,\qquad
\xi_3:\ 4\nu,
\]
that is, $\Phi^*\theta_+=-\nu(-5\xi_0+12\xi_1-4\xi_3)$.
\end{proof}

\subsection{Complex conjugation on the lattice}
The following two statements determine conjugation on the two real lines and on cycles. Denote complex conjugation by $\tau$ to distinguish it from Witt Frobenius. Work in the real embedding at $T$. The quintic has five simple real roots. Indeed, substituting $x=2\cos q$ in $x^5-5x^3+5x-2T$ gives $2(\cos(5q)-T)$ and there is one solution in each consecutive interval of length $\pi/5$ in $0<q<\pi$. Between the consecutive roots in decreasing $x$ order the signs are $-,+,-,+$. Above each gap take the loop along one sheet returning on the other, denoted in order by $\beta_1,\alpha_1,\beta_2,\alpha_2$. Fix either orientation of each loop. Rescaling to $C$ preserves these labels. The intersection matrix has only adjacent nonzero entries above the diagonal, each $\pm1$, because the branches at a shared endpoint are transverse in a square-root parameter. Its determinant is the square of the product of entries $12$ and $34$, hence one. Since the integral intersection form is unimodular in genus two, these four classes form a basis. The real loops $\alpha_j$ are fixed pointwise and the sheets of $\beta_j$ are exchanged, so $\tau_*\beta_j=-\beta_j$.

\begin{lemma}\label{conjR}
The endomorphism obeys $\tau\Phi\tau=-\Phi$.
\end{lemma}
\begin{proof}
The functions $S,P$ and the ratio $c$ are real, and $\overline\mu=-\mu$. Thus conjugating the unordered pair at the conjugate input in \eqref{eq:Y} changes both ordinates by a minus sign. For the hyperelliptic involution $\iota$, the divisor $Q+\iota Q-2\infty$ is principal, being the divisor of the abscissa minus its value at $Q$ for finite $Q$. Therefore applying $\iota$ to both image points negates the class. This gives $\tau\psi_C\tau=-\psi_C$ on the dense open set of definition and then everywhere. Subtracting the value at infinity gives the assertion on the Jacobian.
\end{proof}
\begin{lemma}\label{Nreal}
There is a matrix $N\in M_2(\Z)$ with $\Phi_*\alpha_j=\sum_{i=1}^2N_{ij}\beta_i$.
\end{lemma}
\begin{proof}
Identify first homology with that of the Jacobian by the Abel map. The homomorphism preserves the integral lattice. Lemma~\ref{conjR} gives $\tau_*\Phi_*\alpha_j=-\Phi_*\alpha_j$. In the given basis the negative eigensublattice is exactly $\Z\beta_1+\Z\beta_2$.
\end{proof}

\subsection{The weighted line}
Return now to the notation on $C_T$ and to $s=1-u^2$ in the lift. Corollary~\ref{cor:eigen} gives an endomorphism of the Jacobian of $C$ whose pullback has eigenvectors
\begin{equation}\label{cmvectors}
\begin{array}{c|cc}
 &\lambda_a &-\lambda_a\\ \hline
 - &\xi_1 & 3\xi_0-\xi_1-2\xi_2\\
 + &\xi_0 & -5\xi_0+12\xi_1-4\xi_3 .
\end{array}
\end{equation}
We use the induced endomorphism $\Phi$ at $T$. The extension $K$ can be taken unramified since the fifth roots of unity and the square roots of the units used here lie in finite unramified extensions for $p\ge7$.

Define in the fibre, differentiating before evaluation,
\begin{equation}\label{ella}
 \ell_a(T)=A_a\Omega_a(T)-\frac{Bz_0}{T}\nabla_t\Omega_a(T)
          =(A_a-Ba)\Omega_a(T)+\frac{Ba}{T}E_a(T).
\end{equation}
Under the substitution, $\Omega_a$ becomes $d^{j+1}\xi_j/v_0$, where $j=1$ for minus and $j=0$ for plus. Dividing the pullback of $\ell_a$ by that same factor gives nine times the corresponding second entry in \eqref{cmvectors}. Thus $(\Omega_a,\ell_a)$ is an ordered eigenbasis at $T$ with eigenvalues $(\lambda_a,-\lambda_a)$. Its determinant in the regular basis is $Ba/T$. For later use put
\[
 L_a(t)=\begin{pmatrix}1&0\\ A_a-Ba&Ba/t\end{pmatrix},\qquad
 l_a(t)=(A_a-Ba,Ba/t,0).
\]
The middle row of $\Sq(L_a(t))$ is $l_a(t)$, and $l_a(t)M_a(t)=(A_a,B,0)$. At $T$ the two rows are
\[
 l_-(T)=(-9,9\sqrt6,0),\qquad l_+(T)=(-45,27\sqrt6,0).
\]
In particular they are integral even at $11$.

\subsection{The inverse Galois permutation}\label{sign}
The sign of the permutation inside a pair is essential. For $n$ prime to $60$ let $3^{j(n)}\equiv n\bmod 10$, $j(n)\in\Z/4\Z$, and set $\chi_{12}(n)=+1$ on $\pm1$ and $-1$ on $\pm5$ modulo $12$. With the same residue rule as for primes,
\begin{equation}\label{rho}
 \rho(n)=\chi_{12}(n)J^{j(n)} .
\end{equation}
Indeed, for $n=1,7,11,13,17,19,23,29$ the exponents on the right, absorbing $-I=J^2$, are $0,1,0,1,1,0,1,0$. Adding $30$ reverses the sign on both sides. In particular $\rho$ is multiplicative.

Let $\zeta=\exp(\pi i/5)$ and $D_0=\operatorname{diag}(1,-1)$. Write
\[
 U_*=\sqrt3\,\binom{\zeta-\zeta^{-1}}{\zeta^2-\zeta^{-2}},
 \qquad \lambda=\binom{\mu}{\nu}=\sqrt{2/3}\,D_0 U_*.
\]
Here $\sqrt2(\zeta-\zeta^{-1})=\mu$ and $-\sqrt2(\zeta^2-\zeta^{-2})=\nu$ by squaring and using the specified complex signs. Cubing $\zeta$ acts on the displayed column of differences by $J$. Indeed $\zeta^3-\zeta^{-3}=\zeta^2-\zeta^{-2}$ and $\zeta^6-\zeta^{-6}=-(\zeta-\zeta^{-1})$. The factor $\sqrt3$ transforms by $\chi_{12}$. Hence $\sigma U_*=\rho(p)U_*$. As $D_0 J^{-1}D_0=J$ and $\sqrt{2/3}=\sqrt6/3$, we get
\begin{equation}\label{perm}
 \sigma^{-1}\lambda=\leg6\,\rho(p)\lambda,\qquad
 \sigma^{-1}\lambda_a=\delta_a\lambda_b,\qquad
 \delta_a=\leg6\eps_a .
\end{equation}
This derives the permutation directly from the algebraic eigenvalues.

\section{Geometric Frobenius in the same lift}\label{mw}
We work in the basis of \eqref{R}, using direct reduction and a comparison theorem on smooth fibres. The same lift is used throughout, so no truncated Taylor series is needed to change lifts.

\begin{lemma}\label{geom}
There is a matrix $G(t)$ of size two with entries overconvergent on $\XX$ such that
\begin{equation}\label{forward}
 \partial G=u'D_b(u)G-GD_a(t).
\end{equation}
Its determinant is the constant $pa/b$. At $T$, right multiplication by $G(T)$ on rows is the linearised Frobenius pullback from the $b$-pair at $T^*$ to the $a$-pair at $T$. In the ordered eigenbases its inverse preserves order if $\delta_a=1$ and exchanges the two directions if $\delta_a=-1$.
\end{lemma}

\begin{proof}
Write $H^1_{\rm MW}$ for first Monsky--Washnitzer cohomology of a smooth affine reduction, computed over the fraction field by the de Rham complex of a weak lift. Use the weak completions, after inverting $p$, of the integral base and the open curve
\[
 \OO[t,1/z],\qquad \OO[t,1/z,x,y,1/y]/(y^2-f_t(x)).
\]
Write $S$ and $R$ for the resulting dagger algebras. Thus $S$ consists of functions overconvergent on $\XX$. The relative basis theorem of Hubrechts \cite[Theorem 13]{Hub} gives a basis of nine differential classes. Under $y\mapsto-y$ the four classes $\omega_0,\ldots,\omega_3$ are odd and the five $x^j\dd x/y^2$ for $0\le j\le4$ are even. The quintic is monic, its reduction at $t=0$ is squarefree, and the resultant $50000z^2$ has unit leading coefficient. Below we also justify the particular reductions needed here directly, so the argument does not depend on identifying two presentations of the relative weak completion.

Apply $\sigma$ to constants and send $t\mapsto u$, $x\mapsto x^p$ and
\begin{equation}\label{mwphi}
 y\longmapsto y^p\left(1+\frac{f_u(x^p)-f_t(x)^p}{y^{2p}}\right)^{1/2}.
\end{equation}
The difference in the numerator belongs to $p\OO[t,x]$. The binomial coefficients of the half power are $p$-integral and the $k$th term is divisible by $p^k$ with degrees in the generators at most linear in $k$. The same holds for the inverse half power. The image of $1/z$ is $z^{-p}D^{-1}$. These formulas define a map of weak completions, reducing to the $p$th power map. Indeed an overconvergent series in the generators remains convergent after substitution on a sufficiently thin strict neighbourhood, since their images have norms at most one on the original domain. The map commutes with the involution.

Here are the existence and uniqueness details for the four rows. By the direct reductions in Section~\ref{vertical}, each pulled-back $\omega_i$ is an $S$-linear combination of the $\omega_j$ plus $\mathrm d_x$ of an element of $R$. For uniqueness, specialise a relation $\sum c_j\omega_j=\mathrm d_x L$ at integral parameters with $z$ a unit in arbitrary finite unramified extensions. Specialisation sends weakly convergent primitives to weakly convergent primitives. At each such point the forms are independent by the fibre comparison below, which holds at any such parameter independently of Frobenius compatibility. If some $c_j$ were nonzero, rescale it to norm one and choose a residue point where its reduction is nonzero, as in Lemma~\ref{norm}. Lifting that point gives a contradiction. This proves precisely the relative independence needed to compare coefficients.

The derivations at fixed $x$ and fixed $t$ commute on the weak completion. Indeed $2y$ is invertible, the two partial derivations are determined by $y^2=f_t(x)$, and differentiation preserves the linear valuation bounds after shrinking the neighbourhood. The horizontal equation follows by the chain rule, as in \cite[\S3.6]{Hub}. Explicitly, on a representative $g\dd x$ the image is $g^\phi p x^{p-1}\dd x$. Differentiation at fixed $x$ gives $u'(\partial_t g)^\phi p x^{p-1}\dd x$ since $x^p$ is independent of $t$ and \eqref{mwphi} squares to $f_u(x^p)$. Differentiating exact forms preserves exactness. In the regular pair bases the connection is block diagonal, so the submatrix with input rows $b$ and output columns $a$ satisfies \eqref{forward}. We call this submatrix $G$. No assumption about the other blocks is required. The two connections are traceless, hence $\partial\det G=0$ by the adjugate formula, including before invertibility is known.

In particular constancy is obtained without dividing by the determinant.
The direct reduction in Section~\ref{vertical} and fibrewise independence
suffice here. The relative basis theorem is not needed to identify
the particular coefficient ring with a different weak model.

For a coefficient function $c$ the evaluation formula is
\[
  (c^\phi)(T)=c^\sigma(u(T))=c^\sigma(\sigma T)=\sigma(c(T)).
\]
Here $c^\sigma$ conjugates the coefficients only. Equivalently, on the fibre the homomorphism sends $t-T$ to $\phi(t)-\sigma(T)$ in the ideal $(t-T)$. In particular \eqref{mwphi} specialises to a lift on the open fibre, even if $T$ is not a Teichm\"uller lift. Evaluation of the reduction of forms in $R\dd x/\mathrm d_xR$ gives the reduction in the fibre, since exact forms specialise to exact forms and the specialised elements are a basis. For clarity, the complement of the open affine in the smooth proper model consists of infinity and the five branch points. After an unramified extension these are disjoint sections. The restriction
\[
 H^1_{\rm dR}(C_T/K)\ \longrightarrow\ H^1_{\rm MW}(C_{\bar T}^{\rm open}/K)
\]
identifies the left side with the minus part. Indeed the boundary contributions in the residue sequence are invariant and the four basis forms are anti-invariant. The van den Bogaart comparison \cite[Theorem 2.6 and Proposition 4.1]{vdB} applies to the open model and intertwines the restriction with Frobenius. The comparison uses the $p$-power Frobenius with Witt action $\sigma$ on constants. The model is smooth and proper and the removed sections are a relative normal crossings divisor. Thus at this point the full matrix represents the crystalline Frobenius, which is invertible after inverting $p$.

More precisely, Theorem 2.6 of \cite{vdB} gives the comparison for
the open affine and Frobenius compatibility of restriction.
Proposition 4.1 there identifies the odd part after passage to the
fraction field. The deleted divisor contributes only fixed classes
under the hyperelliptic involution, since every geometric point of
that divisor is fixed. Neither comparison is used as an assertion
that these differentials span an integral crystalline lattice.

On the open lift the calculation uses the Monsky--Washnitzer definition of Frobenius by a lift of the absolute $p$-power map. The choice of $\sigma$ is forced by the reduction on constants. The proper crystalline pullback is an isomorphism over $K$ since the relative Frobenius is an isogeny on the Jacobian, with Verschiebung giving the inverse up to multiplication by $p$ on first cohomology.

The section at infinity gives an Abel--Jacobi map over $\OO$ to the relative Jacobian, an abelian scheme. Its pullback identifies first cohomology, compatibly with the comparison and Frobenius by functoriality. The endomorphism $\Phi$ extends over the good reduction ring by the N\'eron mapping property of the abelian scheme~\cite{BLR}. Functoriality of crystalline cohomology and of the smooth proper crystalline--de Rham comparison makes its action commute with the semilinear Frobenius $\mathcal F$. For a class $v$ of eigenvalue $\lambda'$ this means
\[
 \Phi^*(\mathcal F v)=\mathcal F(\Phi^*v)=\sigma(\lambda')\,\mathcal F v.
\]
Equivalently the linearised map takes an input at $T^*$ with eigenvalue $\sigma(\lambda')$ for $\Phi^\sigma$ to the same eigenvalue at $T$ for $\Phi$. The four eigenvalues are distinct in characteristic zero. By \eqref{perm} the $b$-pair maps bijectively to the $a$-pair, with the indicated order for the inverse. In particular $\det G(T)\ne0$. In matrix terms, if $U$ is the full row matrix of Frobenius and $A$ is that of $\Phi^*$, commutation reads $\sigma(A)U=UA$. Thus a row with eigenvalue $\lambda'$ maps, after conjugation of its coefficients, to one with eigenvalue $\sigma(\lambda')$. Reading from an output row back to its input requires $\sigma^{-1}$. This is the reason for the inverse in \eqref{perm}.

We can now determine the determinant independently of the arithmetic block. Write $\langle\Omega_a,E_a\rangle=k_a$ for the cup product. With the convention $\operatorname{Res}_\infty((\int\Omega_a)E_a)$ one has
\[
 k_-=-4,\qquad k_+=-4/3,\qquad k_a=-2/(5a).
\]
Indeed for $x=w^{-2}$ the common factor in $\omega_i$ is $-2w^{2-2i}(1+O(w^4))\dd w$. The leading terms give these residues, and changing the common sign convention does not affect the ratio. The cup product of the two input rows at $T^*$ is multiplied by $p$ under linearised pullback. This follows from functoriality of cup product and the action on the degree-two class of infinity, whose line bundle pulls back under absolute Frobenius to its $p$th power. The two images lie entirely in the $a$-pair. Consequently
\[
 (\det G(T))\,k_a=p\,\sigma(k_b)=p k_b,\qquad
 \det G(t)=p\,a/b.
\]
Only nonvanishing and constancy of this determinant are needed for the signed congruence.
\end{proof}

\section{Rigidity and the normalising scalar}\label{rigid}
\begin{lemma}\label{comm}
Every overconvergent solution of $\partial P=[C_a(t),P]$ on $\YY$ is a constant scalar matrix.
\end{lemma}
\begin{proof}
We first justify passage from an analytic solution to a rational one. The deleted residue disks are centred at $0,1,-1,\infty$. An overconvergent solution is defined on a nonempty outer annulus in each disk. For the rank-two system a first component $f$ satisfies
\[
 (1-t^2)f''-2tf'-a(1-a)f=0,\qquad
 f_{\rm second}=tf+(t^2-1)f'/a .
\]
We list local solutions so that the radius of each gauge is explicit.

Write $\gauss(A,B;C;x)=\sum_{n\ge0}(A)_n(B)_n x^n/((C)_n n!)$. At $1$ or $-1$ use $v=(1\mp t)/2$, respectively. Take the value and first $h$-derivative at $h=0$ of
\[
 v^h\sum_{n\ge0}\frac{(a+h)_n(1-a+h)_n}{(1+h)_n^2}\,v^n .
\]
The indicial remainder is $h^2v^h$, so this gives the logarithmic pair. At $0$ use
\[
 \gauss(a/2,(1-a)/2;1/2;t^2),\quad
 t\gauss((1+a)/2,(2-a)/2;3/2;t^2).
\]
At infinity take $v=2/(1-t)$ and $v^\lambda\gauss(\lambda,\lambda;2\lambda;v)$ for $\lambda=a,1-a$. To check them, the substitution $t=\pm(1-2v)$ gives
$v(1-v)f_{vv}+(1-2v)f_v-a(1-a)f=0$. After multiplication by $v$, the recurrence is
$(n+h)^2 b_n=(n-1+h+a)(n+h-a)b_{n-1}$. At the ordinary point the Taylor coefficients obey
$(j+2)(j+1)b_{j+2}=(j+a)(j+1-a)b_j$, separating the two parities. At infinity invert the first cusp coordinate, set $f=v^\lambda g$ and cancel the constant indicial factor $(\lambda-a)(\lambda-1+a)$. This leaves $v(1-v)g''+(2\lambda-(2\lambda+1)v)g'-\lambda^2g=0$.

For each fixed positive rational parameter with denominator prime to $p$, the number of factors among $\alpha,\dots,\alpha+n-1$ divisible by $p^j$ differs from $n/p^j$ by at most one and is zero for $p^j>C_\alpha(n+1)$. Thus the valuation of the ratio of equal numbers of rising factorials is bounded below by $-O(\log(n+2))$. The parameter derivative costs at most another $O(\log(n+2))$ by the ultrametric inequality. Hence all analytic parts converge on the open unit disks.

Form the two-component columns by the formula for $f_{\rm second}$. Factoring the formal logarithms or powers on the right gives a fundamental matrix $B(v)v^R$ with constant $R$ and $B$ meromorphic at the centre, analytic off the centre in the disk. Its inverse gauge $B^{-1}$ has the same properties. In fact the determinant of the full fundamental matrix is a nonzero constant by tracelessness and linear independence (a logarithmic partner, distinct initial parities, or distinct powers, respectively), and the factor removed from the determinant is $1$ or $v$ according to the chart. The formal notation only encodes the equation for $B$, so it requires no single-valued logarithm on an annulus. Explicitly, in the cusp charts the derivative in the parameter gives the second column as the first times $\log v$ plus an analytic column, so $R$ is nilpotent there. At infinity the second-component operation can introduce a finite pole, which is harmless. Taking symmetric squares gives such a gauge also for $C_a$ with the induced constant residue $R_3$.

For clarity, the local coordinate at infinity is a unit times $t^{-1}$ and the overlap with a strict neighbourhood contains a full annulus $r<|v|<1$ in each chart. The horizontal identity on $\YY$ continues to these overlaps. Indeed one can take a connected rational neighbourhood by slightly weakening the bounds on $|t|, |t|^{-1}, |t-1|^{-1}, |t+1|^{-1}$ and apply the identity principle there. In this gauge, $P$ becomes a single-valued Laurent series $P_0$ satisfying $vP_0'=[R_3,P_0]$. Its degree $n$ term is killed by $nI-\operatorname{ad}R_3$, invertible for all but finitely many integers. This finite Laurent series extends meromorphically to the disk. Undoing the gauge and gluing on the overlap annuli gives a meromorphic matrix on the rigid projective line, hence a rational matrix. Equivalently, subtract its finitely many principal parts and use constancy of global analytic functions on the projective line.

A pole at an ordinary point is impossible by the leading derivative. At $t=\pm1$ the residues of $C_a$ are nilpotent. At infinity the residue is $\operatorname{diag}(2a,0,-2a)$ and the nonzero differences $\pm2a,\pm4a$ are nonintegral. Thus a negative Laurent exponent cannot be a leading exponent at any singularity either. A constant commuting with the residue at infinity is diagonal. Commuting also with the residue at $1$ forces its three diagonal entries to agree.
\end{proof}

\begin{proposition}\label{normalize}
On $\YY$ one has $\HR=\kappa\Sq(G^{-1})$ for a constant $\kappa\ne0$, and
\begin{equation}\label{scale}
 \frac{\kappa}{\det G}=p\,\frac ba .
\end{equation}
In particular $\kappa=p^2$ and $\HR$ extends analytically to $\XX$ as $\Sq(pG^{-1})$ in the regular basis.
\end{proposition}
\begin{proof}
By \eqref{forward}, $\partial\Sq(G)=u'C_b(u)\Sq(G)-\Sq(G) C_a(t)$. Multiplying \eqref{R} on the right by $\Sq(G)$ gives a horizontal endomorphism as in Lemma~\ref{comm}. Both matrices are defined on a strict neighbourhood of $\YY$ by the block and cohomology constructions. Hence $\HR\Sq(G)=\kappa I$. The scalar is nonzero, since otherwise $\HR=0$ on $\YY$, thus also on $\TT$ by Lemma~\ref{norm}, contrary to the diagonal of $H(1)$. The right side $\kappa\Sq(G^{-1})$ defines the claimed extension to $\XX$ by Lemma~\ref{geom}.

It remains to identify the scalar without any ambiguity by a root of unity. Put
\[
 J_3=\begin{pmatrix}0&0&1\\0&-1/2&0\\1&0&0\end{pmatrix},
 \qquad h_0=\kappa/\det G .
\]
Direct multiplication gives $\Sq(P)J_3\Sq(P)\tr=(\det P)^2J_3$ and $\det\Sq(P)=(\det P)^3$. Thus
\begin{equation}\label{normequations}
 \HR J_3\HR\tr=h_0^2J_3,\qquad \det\HR=h_0^3.
\end{equation}
Both equations hold on $\TT$ by restriction injectivity. We may evaluate at $t=u=1$ even though the curve there is singular. Only the arithmetic matrix is evaluated. By \eqref{basis} and the diagonal of $H(1)$,
\[
 h_0^3=p^3(b/a)^3,\qquad
 M_a(1)^{-1}J_3(M_a(1)^{-1})\tr
 =\frac{a^2}{2}\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix}.
\]
Conjugating the first equation of \eqref{normequations} to the cyclic bases and taking its top-right entry now gives $p^2 b^2/2=h_0^2 a^2/2$. Here one uses just the first and last diagonal entries of the upper triangular $H(1)$. Dividing the cubic identity by the quadratic one gives \eqref{scale}. This step works before specifying $\det G$. The independent determinant calculation in Lemma~\ref{geom} then gives $\kappa=p^2$.
\end{proof}

\begin{lemma}[Removal at the centre without geometric comparison]\label{disk}
The arithmetic matrix $\HR$ alone extends integrally to the entire closed unit disk in $t$. The cyclic matrix $H$ has at worst a pole of order three at zero.
\end{lemma}
\begin{proof}
Use only the arithmetic construction and the connection in \eqref{R}. In the disk $|t|<1$, both ordinary-point solutions at zero in Lemma~\ref{comm} converge, as do the second components. The rank-two fundamental matrix has determinant $-1/a$ at zero and throughout this disk. Its symmetric square $B_a$ is analytic and invertible there. Because $u\equiv t^p\bmod p$, one has $|u|<1$ there as well.

On an overlap $r<|t|<1$ where the arithmetic matrix is defined, the derivative of
\[
 B_a(t)^{-1}\HR(t)B_b(u)
\]
vanishes by \eqref{R}. To see that the differential equation holds on the overlap, first multiply it by $zs$ to clear the connection denominators. The resulting analytic identity holds on $\YY$, hence on $\TT$ by Lemma~\ref{norm} and on a thin annulus by the identity principle. The displayed matrix is therefore a constant $K_0$, as is seen coefficientwise in its Laurent series. Now $B_a(t)K_0B_b(u)^{-1}$ gives the extension. The Gauss norm on the closed disk is read on $\TT$, where $M_a,H,M_b(u)^{-1}$ are integral. Finally $H=M_a^{-1}\HR M_b(u)$ and $\det M_a=2t^3/a^3$ bound its pole.
\end{proof}
The extensions of $\HR$ in Proposition~\ref{normalize} and Lemma~\ref{disk} agree on $\XX$ by restriction to $\YY$. The latter proof uses neither the CM endomorphism nor geometric Frobenius.

\section{Evaluation and the integral boundary}\label{finish}
\begin{lemma}\label{weight}
The regular matrix evaluated at the CM point satisfies
\[
 l_a(T)\HR(T)=p\eps_a\,l_b(T^*).
\]
\end{lemma}
\begin{proof}
The rank-two matrix in the respective ordered CM bases is
\[
 P=L_a(T)G(T)^{-1}L_b(T^*)^{-1},\qquad
 \det P=\frac{a}{b}\,\frac{T^*}{T}\,\frac{1}{\det G}.
\]
By Lemma~\ref{geom}, $P$ is diagonal for $\delta_a=1$ and anti-diagonal for $\delta_a=-1$. In either case its symmetric square acts on the middle row by $\delta_a\det P$. The corresponding middle factor for $\HR$ is
\[
 \kappa\delta_a\det P
 =p\,\frac ba\,\delta_a\,\frac ab\,\leg6=p\eps_a
\]
by \eqref{scale} and \eqref{perm}. The middle row in the original regular basis is exactly $l_a(T)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factor}]
Write $\widetilde Y_a(N,t)=M_a(t)Y_a(N,1-t^2)$. For every $N\ge1$ consider the function on $\XX$ given by
\begin{equation}\label{boundary}
 E_N(t)=\frac{\widetilde Y_a(pN,t)-\HR(t)\widetilde Y_b(N,u)}
 {p^3 N^3 c_b(N)s^N}.
\end{equation}
It is analytic there by Lemma~\ref{disk}, since the moment columns in the regular basis are polynomial, $s$ is a unit and the remaining denominator is a nonzero constant. On $\YY$, \eqref{tel} gives
\[
 E_N(t)=M_a(t)f(N,t).
\]
The right hand side has norm at most one by \eqref{fb}. Lemma~\ref{norm} gives the same bound on $\XX$. In particular the factor $p^3N^3c_b(N)$ survives without loss at $T$.

To keep the analytic dependence on $N$, write
$M_a(t)f(X,t)=\sum_{k\ge0}e_k(t)X^k$ on $\YY$. Let $\mathcal A$ be the image of the analytic functions on $\XX$ inside those on $\YY$. It is a closed $K$-linear subspace by Lemma~\ref{norm}. Each $e_k$ belongs to $\mathcal A$ componentwise. Indeed $e_0=\lim_{j\to\infty} E_{p^j}|_{\YY}$, and inductively
\[
 e_k=\lim_{j\to\infty}
 \frac{E_{p^j}|_{\YY}-\sum_{i<k} e_i p^{ji}}{p^{jk}}.
\]
The bounds in \eqref{fb} justify these uniform limits.
Indeed after subtraction and division the remaining tail has norm
at most $p^{-j}\sup_{i>k}\|e_i\|$, independently of the point of $\YY$.
For $N=mp^{r-1}$ the scalar $p^3N^3$ has valuation $3r+3v_p(m)$.
The argument estimates the quotient before specialization and therefore
does not require $c_b(N)$ to be a unit. The unique extensions $\widehat e_k$ have the same norms, so $\widehat E(X,t)=\sum_k\widehat e_k(t)X^k$ converges on $\XX$ for $|X|\le1$ and equals $E_N$ at $X=N$ by injectivity.

Now set $f_a(X)=F_{a,p}(X)=l_a(T)\widehat E(X,T)$. The row is integral, so \eqref{eq:fbnd} follows. Use Lemma~\ref{weight} in \eqref{boundary}, with $u(T)=T^*$ and $s(T)=z_0$, to obtain \eqref{eq:factor}. Although constructed over $K$, the series has values in $\Q_p$ at all positive integers by \eqref{eq:factor}. Taking the same limits at $p^j$ shows successively that its coefficients are in $\Q_p$, hence in $\Z_p$.

At $p=11$ one has $T^*=-T$ and $\vp(T)=1$. The inverse matrix $M_b(u)^{-1}$ was used only on the unit annulus and a sufficiently thin neighbourhood. The expression \eqref{boundary} at $T$ uses the extension and the integral row $l_a(T)$, with no division by $1-z_0$ or by a nonunit determinant. This includes the exceptional disk in the same proof.

For example, at $11$ both $B=220$ and $T$ have valuation one,
so $Ba/T$ is a unit. The extension of \eqref{boundary} is obtained
for each fixed $N$ over the fraction field. Its norm is then bounded
on $\YY$ after division by the entire scalar, including $c_b(N)$.
The isometry transfers that bound to $\XX$. Merely bounding the
undivided numerator at $T$ would not justify this step.

At $p=7$, $T$, $a$, $b$, $z_0$ and the discriminant at $T$ are units. The CM radicals are units since $(5-\sqrt5)(5+\sqrt5)=20$. All the local hypergeometric parameters used above have denominators prime to 7. The potential nonunit $c_+(1)=21/200$ is covered by the same fraction-field division at \eqref{boundary}. No unit hypothesis on that coefficient is used. Finally the positive integers contain the sequence $p^j\to0$, so the identity principle gives uniqueness.
\end{proof}

\section{A direct estimate for the geometric lift}\label{vertical}
Here is another check on the use of the relative basis theorem in Lemma~\ref{geom}. We verify that \eqref{mwphi} gives overconvergent entries in the specified algebraic basis, for the modified lift as well. This is the branch-point argument of Kedlaya \cite[Lemma 2]{Ked} applied at the Gauss norm of the parameter. Kedlaya's bound uses $2j+1$. We spell out the local bound using $2j-1$ here.

Write $f=f_t$ in this section. The image of $\omega_i$, $0\le i\le3$, is a sum of terms
\[
 p\binom{-1/2}{k}
 \frac{x^{p(i+1)-1}\big(f_u(x^p)-f^p\big)^k}{y^{p(2k+1)}}\,\dd x,\qquad k\ge0.
\]
Remove $p^{k+1}$ from each term. The remaining numerator has integral coefficients and $x$-degree at most $4p-1+(5p-1)k$, since the leading powers cancel in the difference. Expanding it in powers of the monic $f$ with coefficients of degree at most four gives terms $A\dd x/y^{2j+1}$, $j\le pk+(p-1)/2$. For a term with $f$-power $l$ the new index is $j=pk+(p-1)/2-l$. If $j\le0$, its remaining polynomial degree is at most
$4p-1+(5p-1)k-5(pk+(p-1)/2)=(3p+3)/2-k$.
Terms with $j\le0$ give a polynomial times $\dd x/y$ of degree bounded in terms of $p$ alone. They reduce to degree at most three by subtracting multiples of $\mathrm d_x(x^n y)$ whose leading coefficient relative to $\dd x/y$ is $n+5/2$ in degree $n+4$. The loss here is bounded independently of $k$.

For $j>0$, write $A=B_1 f+C f'$ with $\deg C\le4$ by inverting $f'$ modulo $f$. Then
\[
 \frac{A\dd x}{y^{2j+1}}=
 \left(B_1+\frac{2C'}{2j-1}\right)\frac{\dd x}{y^{2j-1}}
 -\frac{2}{2j-1}\,\mathrm d_x\!\left(\frac C{y^{2j-1}}\right).
\]
Each new numerator has degree $\le3$. Iteration gives a remainder $B_0\dd x/y$ and the differential of $L=\sum_{h=1}^j C_h(x)/y^{2h-1}$, $\deg C_h\le4$. To bound all the $C_h$, extend the completed Gauss field of $t$ to split $f$. Its roots are integral and distinct modulo the maximal ideal since the discriminant has Gauss norm one. At each root $\beta$ the local expansion $x=\beta+O(y^2)$ has integral coefficients and $\dd x=2y\dd y/f'(x)$. Thus the negative Laurent coefficients of $\mathrm d_x L$ are integral, since $B_0\dd x/y$ is regular there. Those of $L$ lose at most $\lfloor\log_p(2j-1)\rfloor$ digits by integration. The coefficient at $y^{1-2j}$ gives $C_j(\beta)$ at each of the five roots. Inverting their unit Vandermonde matrix bounds all coefficients of $C_j$ by the same loss. Subtract this term and descend to $C_1$. The ultrametric inequality preserves the bound at every step. Clearing $y^{2j+1}$ and dividing by the monic $f^j$ gives the same bound for $B_0$.

All parameter denominators aside from constants are powers of $z$. The input has $t$-degree $O_p(k+1)$, division by $f$ adds at most one per polynomial elimination, and each reduction using the fixed inverse of $f'$ modulo $f$ increases the degree and denominator exponent by a bounded amount. Thus after clearing a common $z^{O_p(k+1)}$, the degrees are still $O_p(k+1)$. The Gauss bound applies to each coefficient of the cleared polynomials because $z$ has Gauss norm one. Restoring $p^{k+1}$ gives valuation at least $k-O_p(\log(k+2))$ for both the reduced terms and the primitives, whose degrees in $x,y,y^{-1}$ are also $O_p(k+1)$. Consequently the reductions converge in the weak completions, including on a sufficiently thin strict neighbourhood. This argument uses no comparison of numerical traces.
\section{Cuts through a block in arbitrary rank}\label{cuts}
The next statement gives both the signed conclusion and an application to the general moment theorem of \cite{bounds}. We use the same digit notation with multiplicities. In Proposition~\ref{generic} and Proposition~\ref{jetprop} allow any odd prime and $d\ge1$. Let $\boldsymbol\alpha$ be a list of $d$ elements of $\Z_p$ outside $\Z_{\le0}$, and $\boldsymbol\alpha'$ its shifted list. The exclusions ensure that none of the rising factorials vanishes, including after shifting. Let $x$ be a unit of the integer ring $\OO$ of a finite extension of $\Q_p$, $q\in1+p\OO$, $x'=x^p/q$. Write
\[
 t(k)=x^k\prod_{\alpha}\frac{(\alpha)_k}{k!},\quad
 t'(k)=(x')^k\prod_\alpha\frac{(\alpha')_k}{k!}.
\]
Here the prime on $t'$ denotes a shifted sequence. For polynomials $W,V$ with integral coefficients put
$S(N)=\sum_{k<N}t(k)W(k)$ and $S'(N)=\sum_{k<N}t'(k)V(k)$.

\begin{proposition}[From full blocks to all cuts]\label{generic}
Suppose for all positive integers $N$ we have
\[
 S(pN)-S'(N)=p^{\wt(d)}N^d t'(N) f(N),\qquad
 v_p([X^k]f)\ge\wt(k+d)-\wt(d).
\]
Then for $n\ge0$ and every $L$ there is a unique integral overconvergent $F_L$ with
\begin{align}
 S(pn+L)-S'(n+1)&=p^{\wt(r)} t'(n)D_L^*(n)F_L(n),\label{gc}\\
 v_p([X^k]F_L)&\ge\wt(k+r)-\wt(r).\label{gcb}
\end{align}
For $1-x$ a unit and $\deg W<d$, such a $V$ of degree $<d$ exists by \cite[Theorem 10.2]{bounds}. All cuts then use the same $V$.
\end{proposition}
\begin{proof}
Use $U(X)$ from Section~\ref{block}, taking the ratio of the unweighted factorial parts and replacing the three denominator copies by $d$ copies. The proof by unit products and finite differences works verbatim because a unit list still runs through every nonzero residue for each parameter. Define $G(X)=q^X U(X)$ and
\[
 R_j(X)=\frac{\prod_\alpha(pX+\alpha)_j}{(pX+1)_j^d},\qquad
 H_L(X)=\sum_{0\le j<L} x^j R_j(X)W(pX+j).
\]
Here $H_L$ is a scalar block sum, distinct from the moment matrix. For $j\ge L$ remove the individual factors $pX+\alpha+d_\alpha$ with $\alpha\in I_L$. The stripped tail is
\[
 T_L^*(Y)=\sum_{j=L}^{p-1} x^j W(Y+j)
 \frac{\displaystyle\prod_{\alpha}\ \prod_{\substack{0\le i<j\\
          \alpha\notin I_L\ {\rm or}\ i\ne d_\alpha}}(Y+\alpha+i)}
 {\displaystyle\prod_{i=1}^j(Y+i)^d}.
\]
Every denominator has unit constant term. The product is stripped algebraically, even if a removed factor will have arbitrarily large valuation. Since
$t(pn+j)=t'(n)G(n)x^j R_j(n)$ and $(n+1)^d t'(n+1)=x't'(n)\prod_\alpha(n+\alpha')$, subtracting the tail from the full block of length $p(n+1)$ gives \eqref{gc} with
\begin{align}
 F_L(X)={}&p^{\wt(d)-\wt(r)} x'
 \prod_{\alpha\notin I_L}(X+\alpha') f(X+1)\notag\\
 &-p^{r-\wt(r)}G(X)T_L^*(pX).\label{stripped}
\end{align}
In degree $k$ the first line has valuation at least
$\wt(\max(d,k+r))-\wt(r)$ by translation and the degree $d-r$ of the product. The second line has valuation at least $r-\wt(r)+\wt(k)$, which suffices by subadditivity and $\wt(r)\le r$. The growth is linear, and density yields uniqueness. For the final assertion apply the row of coefficients of $W$ to the matrix identity of \cite[Theorem 10.2]{bounds}. Its product with the integral matrix gives the coefficients of $V$. The stated hypotheses give precisely the unit condition and the shifted argument of that theorem.
\end{proof}

\begin{proof}[Proof of the cut identity in Theorem~\ref{allcuts}]
Apply Proposition~\ref{generic} to Theorem~\ref{thm:factor} with $d=3$, $W=W_a$, $V=p\eps_a W_b$, $x=x'=z_0$ and $q=z_0^{p-1}$. This $q$ is principal by Fermat's theorem, and $\wt(r)=r$ for $0\le r\le3$. The half digit is $(p-1)/2$. The other two digits sum to $p-1$ and neither equals the half digit since $p$ divides neither $2$ nor $4$. Their shifted values below and above $1/2$ are $b$ and $1-b$, respectively. Hence the half and full formulas stated after Theorem~\ref{allcuts} follow from \eqref{stripped}.
\end{proof}

\section{Taylor coefficients from one block and geometric zeros}\label{jets}
\begin{proposition}[Local recovery]\label{jetprop}
Under the hypotheses and in the notation of Proposition~\ref{generic},
\begin{equation}\label{jetidentity}
 p^{\wt(r)}D_L^*(X)F_L(X)
 =G(X)H_L(X)-V(X)+p^{\wt(d)} X^d f(X).
\end{equation}
Consequently the residue class of $F_L$ modulo $p^{\wt(d+r)-\wt(r)}$ can be computed from the first $d$ Taylor coefficients of $(G H_L-V)/(p^{\wt(r)}D_L^*)$ alone. For Family 10 these are the constant, linear and quadratic coefficients, and the modulus is $p^3$, including when $p=7$.
\end{proposition}
\begin{proof}
Split $S(pn+L)$ after $pn$ terms. The first part uses the full hypothesis at $N=n$, valid also at $n=0$ since both sides then vanish. The partial block contributes $t'(n)G(n)H_L(n)$, and $S'(n+1)-S'(n)=t'(n)V(n)$. Divide by $t'(n)\ne0$ and use the identity principle. Since $D_L^*(0)\ne0$ in the field, the term with $X^d$ affects no Taylor coefficient of degree below $d$. The higher coefficients vanish at the stated precision by \eqref{gcb}. For Family 10, $3+r\le6\le p-1$.
\end{proof}

\subsection{Uniform finite precision, including a nonunit pivot}
All data used for $H_L$ are products through $j<p$. To compute $G$ set $G(0)=1$ and $G(i+1)=q Q(i)G(i)$, using the single rational function $Q$ in Section~\ref{block}. Since $qQ-1$ again has coefficients in $p\OO[[pX]]$, $\Delta^mG(0)\in p^m\OO$. Thus
\[
 G(X)=\sum_{m\ge0}\Delta^mG(0)\binom Xm .
\]
Truncation to $0\le m\le10$ determines $G$ modulo $p^9$ for Family 10 because $m\ge11$ gives $m-v_p(m!)\ge\lceil5m/6\rceil\ge10$. Computing the eleven values modulo $p^{10}$ suffices since $v_p(10!)\le1$. Only evaluations of the same unit factors are used. In particular $Q$ can first be expanded through degree nine in $pX$ and all later terms discarded. No longer hypergeometric sum is needed.

Let $e=v_p(D_L^*(0))$. It is zero except at $p=7$, $b=3/10$, $5\le L\le7$, when $e=1$. Indeed the shifted parameters are $1/2,b,1-b$, and $7/10$ as a shifted parameter has preimage $9/10$ with digit 4 at $p=7$.
To determine the first three coefficients through division by $p^r D_L^*$, a precision loss of at most $r+3e$ suffices. Divide first by $p^r$ and then solve the lower triangular convolution system in increasing degree, dividing once per degree by the constant. This proves the asserted bound on losses, at most six. Hence $p^9$ before division suffices even when the pivot is a nonunit. The formulas yield all $L$ by adding one term at a time to $H_L$.

\subsection{Valuation and a shorter slope test}
Write $c=F_L(0)$, $u=(F_L(1)-c)/p$. We have
\[
 F_L(X)=c+pu X+p^2R(X),\qquad R\in\Z_p\langle X\rangle ,
\]
since the bounds in \eqref{cutformula} are $1$ in degree one and at least $2$ thereafter. The excess over $v_p(h_L(n))$ is zero for every length if and only if $c$ is a unit. If $p\mid c$ and $u$ is a unit there is a unique $\xi\in\Z_p$ with
\begin{equation}\label{rootvalue}
 v_p(F_L(n))=1+v_p(n-\xi).
\end{equation}
In fact $X\mapsto-(c/p+pR(X))/u$ is a contraction because an integral restricted function is $1$-Lipschitz by factoring differences of powers. Subtraction at its fixed point proves \eqref{rootvalue}. If $p\mid u$ and $v_p(c)=1$, the excess is one everywhere. If $p\mid u$ and $p^2\mid c$, the excess is at least two.

For $r\le2$, the tail alone gives $c\equiv-T_L^*(0)\bmod p$. If this vanishes, then
\[
 u\equiv {\bf1}_{r=2}z_0 f_a(1)-(T_L^*)'(0)\pmod p,\qquad
 f_a(1)=\frac{S_a(p)-p\eps_a A_b}{p^3t_b(1)} .
\]
Indeed $G(0)=1$, $G'(0)\in p\Z_p$ and $T_L^*(0)\in p\Z_p$ in this case. The first term of \eqref{stripped} contributes modulo $p^2$ only when $r=2$, then with linear coefficient $p z_0 f_a(1)$ modulo $p^2$. Differentiate the stripped products before reducing to avoid division by zero residues.

\subsection{A finite zero count}
\begin{proof}[Completion of the proof of Theorem~\ref{allcuts}]
In the real embedding $0<c_a(k)\le1$ and
\[
 0<S_a(L)\le\sum_{k\ge0}(21+220k)243^{-k}<23<91\le p A_b.
\]
Thus $c\ne0$ as a rational number. Set $d_0=v_p(c)$ and
\[
 J_0=\max\{k\ge0:\wt(k+r)\le d_0+r\}.
\]
This maximum is finite and the set contains zero. Let $P$ have degree at most $J_0$ and interpolate the exact rational samples $F_L(0),\ldots,F_L(J_0)$. Its coefficients agree with those of $F_L$ modulo $p^{d_0+1}$, taking missing coefficients as zero. Indeed polynomial remainder modulo $\prod_{j=0}^{J_0}(X-j)$ is nonexpanding by monic division and extends to restricted series. Its values agree at the listed points, and all discarded coefficients have valuation $>d_0$. This argument also works for $J_0\ge p$.

Let $s_0$ be the largest index attaining the minimum coefficient valuation of $P$. This is also the corresponding index of $F_L$ since the minimum is at most $d_0$. Divide $F_L$ by its coefficient at $s_0$, obtaining $A+B_1$ with $A$ monic integral of degree $s_0$ and $\|B_1\|<1$. The bounded quotient map $Q_A$ by $A$ gives a contraction $q\mapsto1-Q_A(qB_1)$ on the integral Tate algebra. The fixed point is a unit congruent to one, and $Q_A(q(A+B_1))=1$. Hence $q(A+B_1)$ is an integral monic polynomial of degree $s_0$. Every root is integral by its monic equation, proving that $s_0$ is precisely the number of geometric zeros with multiplicity. Rationality over $\Q_p$ in singular residue classes requires further analysis.
\end{proof}

\section{Which deformations can hold simultaneously?}\label{weights}
Appendix~\ref{oldweights} gives a two-grid interpolation.
Here we use finite rational approximation. It allows a local prescription at every cut and makes the obstruction at a fixed length visible.

\begin{proof}[Proof of Theorem~\ref{deform}]
For necessity take $n=0,L=1$. Both sums have only their constant term, and the coefficient of $Y$ forces $\eta_{p,a,1}=0$. For any fixed $L$ and all sufficiently large $p$ there are no crossed factors, so $h_L(0)=1$. Indeed $d_\alpha<L$ implies $p\mid(10\alpha+10d_\alpha)$, a positive integer $<10L$. The coefficient $[Y]T_{a,L}(Y)$ is a fixed rational number, integral outside finitely many primes. On substituting $p^3Y$ the first variation is therefore divisible by $p^3$ away from those primes, forcing $\eta=0$ there.

For sufficiency construct rational $P_{a,M}$ with constant $S_a(M)$, positive coefficients in all degrees $<M$, and degree $M-1$. Start with $P_{a,1}=A_a$. We will take $T_{a,M}=P_{a,M}/D_{M-1}$. Fix a prime, a row and a cut temporarily, suppress their subscripts and put
\[
 N_i=p(i-1)+L,\quad h_i=h_L(i-1),\quad
 E_i(U)=\prod_{\substack{1\le j<N_i\\p\nmid j}}(1-U/j^3),\qquad i\ge1 .
\]
Then $D_{N_i-1}(p^3Y)=D_{i-1}(Y)E_i(p^3Y)$, since the multiples of $p$ are exactly $p,2p,\ldots,(i-1)p$. Write $Z_i(Y)$ for the nonconstant part of the normalized left side of \eqref{Qintro}, explicitly
\[
 Z_i(Y)=\frac{P_{a,N_i}(p^3Y)/E_i(p^3Y)-S_a(N_i)
       -p\eps_a(P_{b,i}(Y)-S_b(i))}{h_i}.
\]
We seek $g_i=Z_i-pY\Lambda(i-1)$ satisfying
\begin{equation}\label{binomialcontrol}
 v_p([Y^l]\Delta^{m-1}g_1)\ge 2(m-1+l),\qquad m,l\ge1 ,
\end{equation}
where the difference acts on $i$. This holds at $m=L=1$ since the intercept is zero.

At stage $M\ge2$, each prime determines just one pair $(m,L)$ by $M=N_m$ with $1\le L\le p$. Necessarily $m<M$, so $P_{b,m}$ and $Z_i$ for $i<m$ are available. Let $\mathcal P$ consist of all primes $7\le p\le10M$ and those $p>10M$ with $\eta_{p,a,M}\ne0$. This is finite by hypothesis. For $p\in\mathcal P$ construct a rational target polynomial using $Y=U/p^3$,
\begin{align*}
 X_p(U)=E_m(U)\bigg[&S_a(M)+p\eps_a(P_{b,m}(Y)-S_b(m))\\
 &+h_m\bigg(pY\,\gamma_m-
 \sum_{i=1}^{m-1}(-1)^{m-i}\binom{m-1}{i-1}Z_i(Y)\bigg)\bigg],
\end{align*}
where $\gamma_m=(\Delta^{m-1}\Lambda)(0)$, using the fixed integer polynomial lift. Use the lift with coefficients in $[0,p-1]$ throughout the construction, so $\gamma_1=\eta$. Other lifts differ by $p$ times an integer polynomial and only change the final $G$. Because $E_i$ divides $E_m$, the expression is polynomial. Its constant term is $S_a(M)$. We have $\deg E_i=N_i-i$, so $(E_m/E_i)P_{a,N_i}$ has degree at most $M-m+i-1$ and $E_m P_{b,i}$ has the same upper bound, with the indicated rescalings understood. The only possible term in degree $\ge M$ occurs at $m=1$ from $h_1\eta E_1(U)U/p^2$. Its degree is at most $M$ and its top coefficient has valuation at least $v_p(h_1)-2$.

For each $1\le l<M$ choose a positive rational coefficient of $P_{a,M}$ with denominator supported on $\mathcal P$ and such that
\[
 v_p([U^l](P_{a,M}-X_p))\ge v_p(h_m)+2m \qquad(p\in\mathcal P).
\]
To do this choose a common positive denominator $D$ supported on $\mathcal P$ making $D[U^l]X_p$ integral at its respective $p$. Choose a numerator congruent to this local integer modulo $p^{v_p(D)+v_p(h_m)+2m}$ for every $p$ by the Chinese remainder theorem. The moduli have positive exponents by integrality of $h_m$. Adding multiples of their product makes the numerator positive. This is done independently for the two rows.

By the definition of $\gamma_m$,
\[
 \Delta^{m-1}g_1(Y)=
 \frac{P_{a,M}(p^3Y)-X_p(p^3Y)}{h_m E_m(p^3Y)} .
\]
Before multiplying by the inverse of $E_m(p^3Y)$ the coefficient in degree $l$, $1\le l<M$, has valuation at least $2m+3l$. At $m=1$, $l=M$ the lower bound is $3M-2\ge2M$. The inverse has coefficient valuation at least $3j$ in degree $j$. This proves \eqref{binomialcontrol} for $p\in\mathcal P$. Outside $\mathcal P$ we have $p>10M$, $m=1$, $r=0$, $\eta=0$ and $h_1=1$. The new polynomial is integral there, including its constant by the factorial formula. Thus $Z_1$ in positive degree $l$ has valuation at least $3l$, also sufficient. This completes the induction.

The constant of the left side of \eqref{Qintro} is $F_L(n)$ by Theorem~\ref{allcuts}. Binomial inversion gives its remaining discrepancy as
\[
 \sum_{j\ge0}\binom nj\Delta^j g_1(Y).
\]
The summand indexed by $j$ in degree $l\ge1$ has valuation at least $2j+2l-v_p(j!)$ in every power of $n$ and degree at most $j$ in $n$. The sum converges coefficientwise and defines an integral overconvergent series even after division by $p^2Y$, since $v_p(j!)\le j/(p-1)$. Finally set
\[
 \Omega_{a,0}=A_a,\qquad
 \Omega_{a,k}(Y)=
 \frac{P_{a,k+1}(Y)-(1-Y/k^3)P_{a,k}(Y)}{t_a(k)}
 \quad(k\ge1).
\]
Telescoping realizes $T_{a,M}=P_{a,M}/D_{M-1}$. The degrees and constant terms follow by construction. At $Y=k^3$ the surviving numerator $P_{a,k+1}(k^3)$ is positive, as is $t_a(k)$.
\end{proof}

\begin{corollary}[Motion of a simple exceptional length]\label{motion}
Suppose $\Lambda(X)=\eta+\mu X$, $p\mid c$, $u$ is a unit and $Y\in\Z_p$ satisfies $u+\mu Y\not\equiv0\bmod p$. Then the normalized expression \eqref{Qintro} has one zero $\xi_Y\in\Z_p$ in the length variable. Its valuation at $n$ is $1+v_p(n-\xi_Y)$ and
\[
 (u+\mu Y)\xi_Y+c/p+\eta Y\equiv0\bmod p .
\]
\end{corollary}
\begin{proof}
After division by $p$ the expression is affine with the displayed slope modulo $p$, plus $p$ times an integral restricted function. The contraction proving \eqref{rootvalue} applies. When $D_n(Y)=0$ the expression is evaluated after cancellation, using $E_{n+1}(p^3Y)$, a unit on this disk.
\end{proof}

\begin{corollary}[Prescribing the reduced equation]\label{choose}
Fix finitely many triples $(p,a,L)$ with $p\mid c$ and $L>1$. At each triple choose $y\in\Z_p^\times$ and a nonzero polynomial $R_0\in\mathbb F_p[X]$. A single weight system makes the reduction of the analytic right side of \eqref{Qintro} at $Y=y$, divided by $p$, equal to $R_0$ at each triple. The number of geometric zeros of this normalized function in the closed disk is then $\deg R_0$. If $R_0$ is a product of distinct linear factors over $\mathbb F_p$, all these zeros are in $\Z_p$ and simple.
\end{corollary}
\begin{proof}
Choose $\Lambda=(R_0-\overline{c/p}-\bar u X)/\bar y$ at the designated triples, and zero elsewhere. This meets both conditions of Theorem~\ref{deform}. Reduction of $F_L/p$ gives the stated affine part. The monic division argument in Section~\ref{jets} counts the zeros since the last unit coefficient is in degree $\deg R_0$. At each simple residue root, in a lift $x_0+p t$, division by $p$ of the translated function gives unit linear coefficient and higher coefficients divisible by $p$. The contraction used in \eqref{rootvalue} supplies a unique simple lift.
\end{proof}

\section{Duality at every rank}\label{duality}

\subsection{The matrix with a fixed normalization}
We prove Theorem~\ref{dualmain}. For this section resume its notation, temporarily treating $x$ as a variable while $q$ is constant. Use $\theta=x\,d/dx$ and $P_{\boldsymbol\alpha}(X)=\prod_i(X+\alpha_i)$. For a list $\boldsymbol\gamma$ and parameter $y$ define the order-$d$ differential operator and its companion matrix by
\[
 L_{\boldsymbol\gamma,y}=\theta_y^d-y P_{\boldsymbol\gamma}(\theta_y),\qquad
 A_{\boldsymbol\gamma}(y)=
 \begin{pmatrix}
 0&1& &0\\
 &\ddots&\ddots&\\
 0&&0&1\\
 \frac{y P_0}{1-y}&\frac{y P_1}{1-y}&\cdots&\frac{y P_{d-1}}{1-y}
 \end{pmatrix}.
\]
Here $\theta_y=y\,d/dy$, the coefficients are those for $\boldsymbol\gamma$, and for $d=1$ only the last row is used. For a solution $f$, the column of its first $d$ Euler derivatives, starting at order zero, satisfies $\theta_y v=A_{\boldsymbol\gamma}(y)v$.

The digit operator of Section~\ref{block} has its following rank-$d$ version, with $U_{\boldsymbol\alpha}(n)=b_{\boldsymbol\alpha}(pn)/b_{\boldsymbol\alpha'}(n)$ initially on integers. Here the subscript in $U_{\boldsymbol\alpha}$ is a list, distinct from the scalar sum $U_a$ at one. Write
\[
 G_{\boldsymbol\alpha}(X)=q^X U_{\boldsymbol\alpha}(X),\quad
 \mathcal D W=G_{\boldsymbol\alpha}(X)\sum_{j=0}^{p-1}
 x^j W(pX+j)\frac{\prod_i(pX+\alpha_i)_j}{(pX+1)_j^d}.
\]
For $0\le i<d$ divide $\mathcal D(X^i)$ by the operator
$\mathcal L g=x' P_{\boldsymbol\alpha'}(X)g(X+1)-X^d g(X)$.
The remainder row on $(1,X,\ldots,X^{d-1})\tr$ is row $i$ of $F_{\boldsymbol\alpha}$. This fixes its normalization without choosing a fundamental matrix.

Here and below division is in the ring of analytic functions on $|x|\le1$, $|1-x|=1$ with a restricted series variable $X$. Its pivot $x'-1$ is a unit of norm one since $1-x'$ reduces to $(1-x)^p$. The estimates of Section~\ref{block} use only the equality of the numbers of rising factorials and factorials. They therefore give $v_p([X^j]\mathcal D(X^i))\ge\wt(j)$ for all $i$ above. Downward division is nonexpanding. Entries in column $j$ of the remainder have valuation at least $\wt(j)$, and degree $k$ of each quotient has valuation at least $\wt(k+d)$. At integers the same telescoping calculation yields
\begin{equation}\label{matrixfull}
 Y_{\boldsymbol\alpha}(pN,x)-F_{\boldsymbol\alpha}Y_{\boldsymbol\alpha'}(N,x')
 =p^{\wt(d)}N^d b_{\boldsymbol\alpha'}(N)(x')^N f_{\boldsymbol\alpha}(N)
\end{equation}
with $v_p([X^k]f_{\boldsymbol\alpha})\ge\wt(k+d)-\wt(d)$. This is the part already supplied by \cite[Theorem 10.2]{bounds}.

For the differential equation differentiate $\mathcal D$ holding $X$ fixed. Then
$(\theta+pX)\mathcal D W=\mathcal D((\theta+X)W)$, where $X$ inside the right hand operator denotes the index before substitution. Also $\mathcal D$ carries $xP_{\boldsymbol\alpha}(X)g(X+1)-X^d g(X)$ to $\mathcal L(p^dG_{\boldsymbol\alpha}(X)g(pX))$ by telescoping a single block. Finally $\theta+pX$ commutes with $\mathcal L$, since $\theta x'=px'$ supplies exactly the shift by one. These identities pass to the limits of the divisions because differentiation is bounded on this algebra, as is seen on the integral generators $x,(1-x)^{-1}$. Reduction of $X^d$ now gives
\begin{equation}\label{genericF}
 \theta F_{\boldsymbol\alpha}=A_{\boldsymbol\alpha}(x)F_{\boldsymbol\alpha}
 -p F_{\boldsymbol\alpha} A_{\boldsymbol\alpha'}(x').
\end{equation}

\subsection{Adjunction and the constant at the cusp}
With respect to the Euler derivation the formal adjoint sends $\theta$ to $-\theta$ and reverses products. The relation $\theta x=x(\theta+1)$ gives
\[
 L_{\boldsymbol\alpha,x}^{*}
 =(-\theta)^d-P_{\boldsymbol\alpha}(-\theta)x
 =(-1)^d L_{\boldsymbol\alpha^\vee,x}.
\]
For a coefficient $c$ and functions $f,g$, expansion by the product rule shows
\[
 g c\theta^j f-f(-\theta)^j(cg)=
 \theta\sum_{i=0}^{j-1}(-1)^i
   (\theta^{j-1-i}f)\,\theta^i(cg).
\]
The inner terms cancel in consecutive pairs. Apply this with the coefficients of $L_{\boldsymbol\alpha,x}$. Since $\theta^i(xg)=x(\theta+1)^i g$, the quantity differentiated is exactly \eqref{pairing}. For the solution columns $v,w$ of the two equations its derivative is zero. At an ordinary point the initial derivatives are free as formal data, hence as a rational matrix identity
\begin{equation}\label{flatK}
 \theta K_{\boldsymbol\alpha,x}
 =-A_{\boldsymbol\alpha}(x)\tr K_{\boldsymbol\alpha,x}
  -K_{\boldsymbol\alpha,x}A_{\boldsymbol\alpha^\vee}(x).
\end{equation}
The entries with index sum exceeding $d-1$ vanish, and those at index sum $d-1$ are $(-1)^i(1-x)$ in column $i$. Thus the pairing is unimodular throughout this affinoid.

To normalize the transfer we need its full matrix at zero. For the ratio
$Q_{\boldsymbol\alpha}(X)=U_{\boldsymbol\alpha}(X+1)/U_{\boldsymbol\alpha}(X)$ use the explicit product of the units in Section~\ref{block}, now with $d$ copies in the denominator. In each numerator replace $i$ by $p-1-i$, and in each denominator replace $i$ by $p-i$. The omitted positions correspond under this change, and all minus signs cancel. Thus
\[
 Q_{\boldsymbol\alpha}(-1-X)=Q_{\boldsymbol\alpha^\vee}(X),\qquad
 G_{\boldsymbol\alpha}(-X) G_{\boldsymbol\alpha^\vee}(X)=1 .
\]
For the second identity the product is invariant under $X\mapsto X+1$ by the first one. Its value at zero is one, so agreement at all nonnegative integers proves the identity. All denominators are units on the disk.

At $x=0$ division is reduction modulo $X^d$. Consequently row $i$ of $F_{\boldsymbol\alpha}(0)$ consists of the coefficients of $p^i X^iG_{\boldsymbol\alpha}(X)$ below degree $d$. For column indices $j,k$ with $j+k\ge d-1$, the corresponding entry of
$F_{\boldsymbol\alpha}(0)\tr K_{\boldsymbol\alpha,0}F_{\boldsymbol\alpha^\vee}(0)$ is
\[
 p^{d-1}(-1)^k [X^{j+k-d+1}]
  G_{\boldsymbol\alpha}(X)G_{\boldsymbol\alpha^\vee}(-X).
\]
For $j+k<d-1$ it is zero. Reflection therefore gives $p^{d-1}K_{\boldsymbol\alpha',0}$, with no undetermined unit.

\begin{proof}[Proof of Theorem~\ref{dualmain}]
By \eqref{genericF} and \eqref{flatK} the difference $C$ between the two sides of \eqref{dualrelation} satisfies
\[
 \theta C=-p A_{\boldsymbol\alpha'}(x')\tr C
          -p C A_{(\boldsymbol\alpha^\vee)'}(x').
\]
Here $(\boldsymbol\alpha^\vee)'=(\boldsymbol\alpha')^\vee$ term by term. The constant matrices at $x'=0$ are nilpotent shifts. If the first nonzero Taylor coefficient of $C$ were in degree $m>0$, multiplication by $m$ on that coefficient would equal the action of a sum of two commuting nilpotents. Subtracting this action from $mI$ gives an invertible linear map, a contradiction. As $C(0)=0$, all coefficients vanish. Restriction to the residue disk of zero is injective. Indeed the affinoid is smooth and connected by the reduction argument of Lemma~\ref{norm}, and the identity principle applies. This proves the claimed equality everywhere.

The two pairings are unimodular. Thus $F_{\boldsymbol\alpha^\vee}$ is integrally equivalent to $p^{d-1}F_{\boldsymbol\alpha}^{-\mathsf T}$, giving the reflected invariant factors. When $d\le p$, column $j$ is divisible by $p^j$ in both matrices. Their determinant valuations sum to $d(d-1)$ by \eqref{dualrelation} and each is at least $d(d-1)/2$. Equality for each means that after dividing column $j$ by $p^j$ the matrix is invertible over $\OO$. This proves the exact list without using a separate determinant formula.

For each of the two columns in the pairing write its left side as $Fv+E$ by \eqref{matrixfull}, using subscripts $1,2$ for the two lists with lengths $N,M$. For $K=K_{\boldsymbol\alpha,x}$ the difference of pairings is exactly
\begin{equation}\label{pairerror}
 E_1\tr K F_2 v_2+v_1\tr F_1\tr K E_2+E_1\tr K E_2.
\end{equation}
All remaining factors are integral. This proves the ideal statement. More generally replace the two lengths $pN,pM$ by $p n_1+L_1,p n_2+L_2$, where $n_i\ge0$ and $1\le L_i\le p$ independently. Take $v_i$ at the short length $n_i+1$. Formula \eqref{pairerror} still holds, with $E_i$ obtained by applying Proposition~\ref{generic} row by row to \eqref{matrixfull}. In particular its scalar factor for the list $\boldsymbol\gamma$ and cut $(n,L)$ is
$p^{\wt(r)}b_{\boldsymbol\gamma'}(n)(x')^n D_L^*(n)$, with coefficient bound \eqref{gcb} on the remaining column. This retains both sets of crossed factors separately.
\end{proof}

\section{The signed permutation at argument one}\label{branch}
The point $x=1$ is not in the domain of Theorem~\ref{dualmain}. The cyclic pairing is degenerate there. We will continue both the transfer and its divided error in another basis. Throughout this section $p$ is odd and $a,b,d_a,e,h$ refer to Theorem~\ref{branchmain}. In particular $b=a'$ need not equal $a$ or $1-a$. No denominator-ten hypothesis is in force.

\subsection{A regular model with no parameter denominators}
Write $z=1-t^2$. Use the odd polynomial $u=h(t)$ from \eqref{phi} without its correction term, and $s=1-u^2$. In this section $h(t)$ is the polynomial, whereas $h=\wt(3)$ is the exponent. We have $u(0)=0$, $s=z^p D(t)$ and $q(t)=D(t)^{-1}\in1+p\Z_p\langle t\rangle$. Set
\[
 M_a^\circ(t)=\operatorname{diag}(1,a,a^2) M_a(t)
 =\begin{pmatrix}
 1&0&0\\at&t&0\\
 a(a+t^2-1)&(2a+1)t^2-1&2t^2
 \end{pmatrix}.
\]
Its determinant is $2t^3$ even when $a$ is a nonunit. For a column $v=(v_0,v_1,v_2)\tr$ let $\mathcal Q(v)=v_0v_2-v_1^2$. For the self-dual triple $\boldsymbol\alpha=(1/2,a,1-a)$, direct expansion gives
\begin{align}
 \mathcal Q(M_a^\circ(t)v)
 &=(1-z)(2v_0v_2-v_1^2)-z\bigl(a(1-a)v_0^2+v_0v_1\bigr)\notag\\
 &=v\tr K_{\boldsymbol\alpha,z} v.\label{quadmatch}
\end{align}
Indeed the term of \eqref{pairing} with $j=3$ contributes the bracket $2v_0v_2-v_1^2+v_0v_1+v_0^2$ inside the sum multiplied by $-z$. The other two terms add $(-3/2+1/2+a(1-a))v_0^2$.

Use the affinoids $\XX,\TT,\YY$ of Section~\ref{lift}. Over $\TT$ form $H=F_{\boldsymbol\alpha}$ by the digit division at $x=z$, $q=q(t)$,
and put
\[
 R^\circ=M_a^\circ(t) H M_b^\circ(u)^{-1}.
\]
The input of the short triple is $s$. For each fixed point of $\TT$, $1-z=t^2$ is a unit. The proof of \eqref{dualrelation} extends to $x=0$ before specialization, so Theorem~\ref{dualmain} and \eqref{quadmatch} imply
\begin{equation}\label{circleQ}
 \mathcal Q(R^\circ v)=p^2 \mathcal Q(v).
\end{equation}
The determinant is $p^3$ on the annulus. In fact its square is $p^6$ by nondegeneracy of $\mathcal Q$, and the value at $t=u=1$ is $p^3$ by triangularity and the determinant of $M^\circ$. Connectedness fixes the sign.

The normalized connection of $M_a^\circ$ is obtained by conjugating $C_a$ with $\operatorname{diag}(1,a,a^2)$. Its entries have numerator matrix
\[
 \begin{pmatrix}-2at&2&0\\-a^2&0&1\\0&-2a^2&2at\end{pmatrix}
\]
over $t^2-1$. Differentiating the variable $q(t)$ as in Section~\ref{block} gives the regular horizontal equation \eqref{R} in these bases. The ordinary-point argument of Lemma~\ref{disk} now extends $R^\circ$ to the closed disk. To verify that argument for this enlarged range, the two scalar solutions at zero have the even and odd recurrences of Lemma~\ref{comm}. The parameters $a/2,(1-a)/2,(1+a)/2,(2-a)/2,1/2,3/2$ have denominators prime to $p$. The factor counts there give convergence on $|t|<1$. Their two-component fundamental matrix has nonzero constant determinant $-1/a$ in the field. After the constant change of basis and symmetric square it remains invertible, also for $a=1/2$. Only the ordinary point is involved, so resonances at infinity are immaterial. The argument for $b$ uses the same facts. Overlap with the outer annulus gives the extension by a constant matrix in these solution bases. Its norm on the disk is at most one because the normalized gauges and the required inverse on $\TT$ are integral. The identities \eqref{circleQ} and $\det R^\circ=p^3$ persist by restriction.

For the endpoint, equation \eqref{matrixfull} gives on $\YY$ the regular moment identity with divisor $p^hN^3c_b(N)s^N$. For fixed $N$ divide the difference of the two regular columns by this entire scalar on $\XX$. It is analytic there, including at zero. Its restriction is $M_a^\circ f_{\boldsymbol\alpha}(N)$, with coefficient bounds $\wt(k+3)-h$. Lemma~\ref{norm} and the successive limits of \eqref{boundary} extend these coefficients with the same bounds. This proves the divided regular identity at $t=0$ as well. In particular no nonunit $a$, $b$ or $c_b(N)$ was removed from the final precision.

\subsection{Reading the permutation modulo the prime}
The polynomial $u$ is odd, and $z,s,q$ are even in $t$. The digit matrix $H$ is even by uniqueness of division. Since $M_a^\circ(-t)=D M_a^\circ(t)$ with $D=\operatorname{diag}(1,-1,1)$, we have $R^\circ(-t)=D R^\circ(t)D$. At zero the plane spanned by coordinates zero and two is therefore invariant. On this plane $\mathcal Q$ is the product of the two coordinates. An invertible map preserving the product up to $p^2$ sends the two isotropic axes either to themselves or to one another. It is diagonal or antidiagonal with its two nonzero entries having product $p^2$.

To identify which, reduce the whole arithmetic construction modulo $p$ on $\TT$. Since $G_{\boldsymbol\alpha}\equiv1$, each factor in the short rational products reduces to its constant for $0\le j<p$. Reduction of the moment of order $i$ thus gives the polynomial $\sum_{j=0}^{p-1} j^i c_a(j)z^j$ in column zero, with all other columns zero. The division maps are nonexpanding, so the reduction of the actual remainder has this form. The first row of $M_b^\circ(u)^{-1}$ is $(1,0,0)$. By the disk Gauss norm the resulting polynomial congruence for $R^\circ$ also holds at the centre. If
\[
 P(z)=\sum_{j=0}^{p-1} c_a(j) z^j\bmod p ,
\]
the two entries in column zero on the invariant plane are
\begin{equation}\label{firstcolumn}
 P(1),\qquad -a(1-a)P(1)-P'(1)\pmod p .
\end{equation}

For completeness, $P(1-t^2)=P_D(t)^2$ over $\mathbb F_p$. The polynomial $P_D$ is given by Rodrigues' expression
$(2^D D!)^{-1}(d/dt)^D(t^2-1)^D$.
Differentiating $(t^2-1)((t^2-1)^D)'=2Dt(t^2-1)^D$ a further $D+1$ times gives its Legendre equation
$(1-t^2)P_D''-2tP_D'+D(D+1)P_D=0$.
Its value at one is one by differentiating $(t-1)^D(t+1)^D$, and its parity is $D\bmod 2$. If $D>0$, use the connection calculation of Section~\ref{geometry} with parameter $-D$. It is an identity over $\Q(t)$ for every nonzero parameter. The square is a polynomial in $z=1-t^2$ of degree at most $D$ and satisfies the cyclic equation for $(1/2,-D,1+D)$. At zero its coefficients are determined by $n^3 c_n=P_{\boldsymbol\alpha}(n-1)c_{n-1}$ with this triple and $c_0=1$. For $D=0$ the polynomial is one. Since $D\le(p-1)/2$ and $\{a,1-a\}\equiv\{-D,1+D\}\bmod p$, reduction gives the claim through degree $D$, with both sides zero thereafter through degree $p-1$.

If $D=2j$, then $P_D(0)=(-1)^j\binom{2j}{j}/4^j$ is nonzero modulo $p$. If $D=2j+1$, then $P_D'(0)=(-1)^j(2j+1)\binom{2j}{j}/4^j$ is nonzero. Both follow from the binomial expansion of Rodrigues' expression. Since $p-1$ is even, $D$ and $d_a$ have the same parity. In the odd case $P(1)=0$ and the coefficient of $t^2$ gives $-P'(1)=P_D'(0)^2$. Thus \eqref{firstcolumn} identifies a unit in the first entry in the even case and in the second entry in the odd case.

\begin{proof}[Proof of Theorem~\ref{branchmain}]
The plane matrix is consequently $\operatorname{diag}(\lambda,p^2/\lambda)$ in the even case, and has off-diagonal entries $p^2/\lambda,\lambda$ in the odd case, with the units specified in the theorem. Since the three-dimensional determinant is $p^3$, the remaining coordinate acts by $(-1)^e p$. At $t=0$ the regular moment column is exactly $(U_a,0,-V_a)\tr$. Negating the last coordinate on both sides gives the two minus signs in $B_1$ and the divided errors proved above. This proves \eqref{branchlinear}. In particular
\[
 U_a(pN)V_a(pN)-p^2 U_b(N)V_b(N)
 \in p^h N^3 c_b(N)\Z_p
\]
by expanding the two products. This is the value at one of the degenerate pairing in \eqref{quadmatch}, kept with its endpoint.

For the assertion on heights, let $p\ge5$ exceed the denominator of $a$. Every shifted parameter has the same reduced denominator, because its numerator is multiplied by $p^{-1}$ modulo that denominator. Both $U_a(1)=1$ and $V_a(1)=a(1-a)$ are units, likewise for all shifts. At height $r$ the errors in \eqref{branchlinear} have valuations at least $3r$. By induction the predicted main terms have valuations at most $2r$, since each step either adds zero or adds two. Strict inequality makes cancellation impossible. Thus the two valuations at height $r$ are those at height $r-1$ for $b$, kept in place or swapped according to $e$, with two added in the row carrying $p^2/\lambda$. In the even case this adds zero to the first row and two to the second. In the odd case the first row receives two plus the previous second valuation and the second receives the previous first. Equivalently at step $j$ the first row has accumulated an increment two precisely when the first $j$ digits have odd parity. This proves \eqref{branchvaluations}.

At $N=p^r$ the ratio
\[
 \frac{U_a(p^{r+1})}{U_b(p^r)}\quad(e=0),\qquad
 -\frac{V_a(p^{r+1})}{U_b(p^r)}\quad(e=1)
\]
differs from $\lambda$ by a quantity of valuation at least $3(r+1)-2r=r+3$. This also proves uniqueness in this range. For smaller primes the construction by the disk matrix still defines a unit, without the assertion on heights.
\end{proof}

\subsection{Cuts, periodicity and numerical examples}
For $e=1$ the short row for $U_a$ has weight $-p^2(X+b(1-b))/\lambda$ and that for $V_a$ has weight $-\lambda$. For $e=0$ the respective weights are $\lambda$ and $p^2(X+b(1-b))/\lambda$. Thus both \eqref{gc} and \eqref{jetidentity} apply at $x=x'=1$ by their full-endpoint hypotheses, without invoking the unit clause of Proposition~\ref{generic}. For $p\ge7$ they give every cut modulo $p^3$ after normalization. If the short weight involves $\lambda$, this assertion takes its required precision as input.

Let $m$ be the denominator of $a$ and $l$ the multiplicative order of $p$ modulo $m$. The shifted parameters repeat after $l$ steps. Their cumulative parities repeat after at most $2l$ steps, since two such periods have even total parity. In the height range of the theorem the two valuation sequences therefore have periodic increments. For $a=1/10$ and $p=13$ the shifted numerators cycle through $1,7,9,3$ and the digits are $9,11,3,1$. Hence $v_{13}(U_a(13^r))=2\lceil r/2\rceil$. The first two levels give $\lambda\equiv21930\bmod13^4$. For $a=2/7$ and $p=11$ the digit is $6$, $b=4/7$, and $\lambda\equiv2300\bmod11^4$ by the same quotient at $r=1$. These examples distinguish parameter change from exchange of the rows.

\section{Cuts with nontrivial lower parameters}\label{lower}
We give an additional extension of \cite[Theorem 11.1]{bounds}. This section uses local notation. Let $p$ be odd, $\OO$ as in Theorem~\ref{dualmain}, $x,1-x\in\OO^\times$, $q\in1+p\OO$ and $x'=x^p/q$. Let $\boldsymbol\alpha,\boldsymbol\beta$ be lists of length $d$ in $\Z_p\setminus\Z_{\le0}$, with digits and shifts defined by the same residue rule. Put
\[
 g_n=\prod_i\frac{(\alpha_i)_n}{(\beta_i)_n},\quad
 g'_n=\prod_i\frac{(\alpha_i')_n}{(\beta_i')_n},\quad
 A(X)=\prod_i(X+\alpha_i').
\]
Call a lower index active when $d_{\beta_i}<p-1$. Write $t$ for the number of active indices, $s=d-t$, and define
\[
 B(X)=\prod_{\rm active}(X+\beta_i'),\qquad
 D_0(X)=\prod_{\rm inactive}(X+\beta_i'-1),\qquad D(X)=B(X)D_0(X).
\]
For $0\le j<p$ set
\begin{align*}
 \delta_j&=\#\{i:d_{\alpha_i}<j\}-\#\{i:d_{\beta_i}<j\},\qquad e=-\min_{0\le j<p}\delta_j,\\
 T_j(X)&=\prod_{d_{\alpha_i}<j}(X+\alpha_i')
           \prod_{\substack{i\ {\rm active}\\d_{\beta_i}\ge j}}(X+\beta_i'),\\
 U_j(Y)&=\frac{\displaystyle\prod_i\prod_{0\le l<j,\ l\ne d_{\alpha_i}}(Y+\alpha_i+l)}
 {\displaystyle\prod_i\prod_{0\le l<j,\ l\ne d_{\beta_i}}(Y+\beta_i+l)} .
\end{align*}
Use the last formula also at $j=p$. Then $\deg T_j=t+\delta_j$. Let $\Phi(0)=1$ and $\Phi(X+1)=U_p(pX)\Phi(X)$. This defines the integral overconvergent interpolation of Section~\ref{block}, since numerator and denominator of $U_p$ reduce to the same polynomial in $Y$ with unit constant. Write $G=q^X\Phi(X)$.

Fix an integral weight $W$ of degree $<d$. Use the row version of \cite[Theorem 11.1]{bounds} with its polynomial remainder $V$ of degree $<d$ and quotient $Q$. Explicitly they are obtained by downward division in the identity
\begin{equation}\label{ldiv}\begin{gathered}
 \sum_{j=0}^{p-1} C_j(X)=V(X)+D(X)Q(X)-x'A(X)Q(X+1),\\ C_j=p^{\delta_j}T_j(X)G(X)U_j(pX)x^j W(pX+j).\end{gathered}
\end{equation}
In fact the pivot $1-x'$ is a unit, and degree $k$ of $C_j$ has valuation at least
$\delta_j+\wt(\max(0,k-t-\delta_j))$.
The expression is nondecreasing in $\delta_j$ because $0\le\wt(l+1)-\wt(l)\le1$. As degree $k$ of the quotient receives inputs only from degrees at least $k+d$, we get
$v_p([X^k]Q)\ge-e+\wt(k+s+e)$.
These are the known full-block estimates.

Write $S(N)=\sum_{l<N}g_l x^l W(l)$, $S'(N)=\sum_{l<N}g'_l(x')^l V(l)/B(l)$, starting at zero. For $1\le L\le p$ let
\[
 M_L=\gcd(A,T_L,T_{L+1},\ldots,T_{p-1}),\quad
 J_L=\gcd(D,M_L),\qquad N_L=D/J_L ,
\]
all monic, with $M_p=A$. Put $r=\deg M_L$ and $m=\deg N_L$. The common factor $M_L$ contains every upper factor crossed by the cut, and can contain more when parameters coincide.

\begin{proposition}[Common factors and recovery at the lower roots]\label{lowerprop}
For every integer $n\ge0$ there is an identity
\begin{align}
 S(pn+L)-S'(n+1)-D_0(0)Q(0)
   &=\frac{g'_n(x')^n}{B(n)}M_L(n) F_L(X)\big|_{X=n},\label{lowerid}\\
 v_p([X^k]F_L)&\ge-e+\wt(\max(0,k+r-t+e)).\label{lowerbound}
\end{align}
Here $F_L$ is overconvergent over the fraction field. When $m>0$ its residue modulo $p^{-e+\wt(m+r-t+e)}$ is represented by a polynomial of degree $<m$. This polynomial can be obtained from $\sum_{j<L} C_j-V$ by two polynomial remainder operations and inversion of a coprime factor. The computation takes place over the field, and may require extra precision.
\end{proposition}
\begin{proof}
Removing the exceptional factors in the full products gives $g_{pn}=\Phi(n)g'_n$. The partial term indexed by $j$ is $g'_n(x')^n C_j(n)/B(n)$, because multiplying by $B(n)$ cancels each active lower factor that is crossed. With $\widetilde t(n)=g'_n(x')^n/B(n)$ one has
$D(n+1)\widetilde t(n+1)=x'A(n)\widetilde t(n)$ by the ratio of consecutive terms. Thus the full blocks telescope by \eqref{ldiv}, retaining $D_0(0)Q(0)$. Subtracting the tail after length $p(n+1)$ gives
\[
 F_L(X)=-x'\frac{A(X)}{M_L(X)}Q(X+1)-
     \sum_{j=L}^{p-1}\frac{C_j(X)}{M_L(X)} .
\]
Each quotient of linear-factor products is an integral polynomial after the cancellation, without any unit condition on their values. The first term has degree-$k$ valuation at least $-e+\wt(s+e+\max(0,k-d+r))$. For a tail term use the residual degree $t+\delta_j-r$ to obtain
$\delta_j+\wt(\max(0,k+r-t-\delta_j))$. Both imply \eqref{lowerbound}. All values $B(n)$ and $M_L(n)$ are nonzero, since a shifted parameter equal to a nonpositive integer would give such an original parameter.

Now set $H=\sum_{j<L} C_j-V$. By \eqref{ldiv}, $H=M_L F_L + DQ$. Take the remainder of $H$ by the monic $D$ in the restricted series ring. This is a polynomial divisible by $J_L$ because both terms are multiples of $J_L$ and the discarded part is a multiple of $D$. Divide the remainder by $J_L$, multiply by the inverse of $M_L/J_L$ modulo $N_L$, and take the remainder modulo $N_L$. The inverse exists since the two factors are coprime, including when roots have multiplicities. This gives exactly $F_L\bmod N_L$. Monic division is nonexpanding since all roots and coefficients are integral. All degrees at least $m$ have valuation at least $-e+\wt(m+r-t+e)$, as $m+r\ge d$. Hence the recovered polynomial agrees coefficientwise with $F_L$ at the claimed precision. For $m=0$ no lower-root data survive this cancellation. If all $\beta_i=1$ then $D=X^d$, $J_L=1$, $r$ counts the crossed upper factors, and the procedure recovers Proposition~\ref{jetprop} after its normalization.
\end{proof}

\subsection{Two examples with active lower factors}
Let $p=5$, $x=2$, $q=1$, $\boldsymbol\beta=(1,1/3)$ and first take $\boldsymbol\alpha=(1/2,1/2)$ as in the example following \cite[Theorem 11.1]{bounds}. The lower digits are $4,3$, so $D=X(X+2/3)$, $t=1$. The upper digits are both 2, giving $e=0$. At $L=3$ both upper factors are common. Thus $M_L=(X+1/2)^2$, $J_L=1$, $m=2$ and the recovered polynomial of degree at most one gives the quotient modulo $5^3$. The two data are evaluations at $0,-2/3$, which are distinct modulo 5.

Instead let $\boldsymbol\alpha=(1/3,1/2)$ and keep $L=3$. The upper digits are $3,2$, so by the cut only the second has been crossed. But $T_3=(X+1/2)(X+2/3)$ and $T_4=A=T_3$. Thus $M_3=A$, $J_3=X+2/3$ and $N_3=X$. The additional common factor exactly cancels the active denominator. This agrees with cancelling the identical $1/3$ parameters before forming the coefficients. Only a constant is recovered, now modulo $5^2$.
\section{Half blocks and singular roots}\label{tree}
Return to Family 10, $p\ge7$, $a\in\{1/10,3/10\}$, $b=\pi_p(a)$ and the sums at $z_0=1/243$. For $L=(p+1)/2$ put $F_H=F_L$, $c=F_H(0)$ and $u=(F_H(1)-c)/p$. From \eqref{cutformula}
\[
 F_H(n)=\frac{S_a(pn+L)-p\eps_a S_b(n+1)}
 {p^2(n+1/2)(n+b)t_b(n)} .
\]
Since $b/2$ is a unit, the valuation of the numerator equals
$2+v_p(n+1/2)+v_p(n+b)+v_p(t_b(n))$ at every length precisely when $S_a(L)-p\eps_a A_b$ is nonzero modulo $p^3$. If this fails, every length gains a digit by the affine expansion of Section~\ref{jets}. This argument includes the boundary prime 7.

\subsection{The short residue test}
Write $d=10a$, let $D$ be the larger digit of $a,1-a$, and put
\[
 B_i=(2i+1)(10i+d)(10i+10-d),\qquad C_i=48600(i+1)^3,\]\[
 \quad H_{a,p}=\sum_{j=L}^D (A_a+220j)\prod_{i=L}^{j-1}\frac{B_i}{C_i}\quad\bmod p .
\]
\begin{proposition}\label{halfcriterion}
One has $p\mid c$ exactly when $H_{a,p}=0$. A zero $\xi\in\Z_p$ with $v_p(F_H'(\xi))=1$ exists exactly when $H_{a,p}=0$ and $F_H(1)-F_H(0)\not\equiv0\bmod p^2$. It is then unique.
\end{proposition}
\begin{proof}
The ratio $t_a(i+1)/t_a(i)$ is $B_i/C_i$. The three digits are $p-1-D,L-1,D$ in increasing order. The first two crossed factors are $pb$ and $p/2$, both of valuation one even at $7$. Thus $v_p(t_a(L))=2$, the terms through $D$ retain this valuation, and the remaining terms through $p-1$ have valuation at least three. This last inequality permits the third factor $p(1-b)$ to have valuation two. By Theorem~\ref{thm:factor} the full difference at $N=1$ is zero modulo $p^3$. Subtracting the tail gives
\[
 (b/2)c\equiv-\bigl(t_a(L)/p^2\bigr)H_{a,p}\pmod p .
\]
The two multipliers are units. Finally $F_H'/p\equiv u\bmod p$ by the coefficient bounds, so \eqref{rootvalue} and its converse give the result.
\end{proof}

\subsection{All residue classes, including multiple zeros}
The next test works on every cut. In this subsection let $L$ be arbitrary again, $r=|I_L|$, $F=F_L$. Put $\beta=(p-2)/(p-1)$ and, for integers $h\ge1$, take
\[
 b_h=\min\{j\ge0:\wt(j+r)\ge h+r\},\qquad
 P_h(X)=\sum_{j=0}^{b_h-1}\binom Xj
              \sum_{i=0}^j(-1)^{j-i}\binom ji F(i).
\]
One can use any larger cutoff, including $\lceil(h+r)/\beta\rceil-r$.
\begin{theorem}\label{rootTree}
A zero in $\Z_p$ exists exactly when for every $h\ge1$ some integer $0\le x<p^{h-1}$ satisfies $P_h(x)\equiv0\bmod p^h$. A multiple zero exists exactly when at every level the same candidate can also satisfy $F(x+p^h)-F(x)\equiv0\bmod p^{2h}$. A zero with nonzero derivative exists exactly when for some integers $s\ge1$, $0\le x<p^{2s}$,
\[
 P_{2s+1}(x)\equiv0\bmod p^{2s+1},\qquad
 v_p(F(x+p^{s+1})-F(x))=2s+1 .
\]
\end{theorem}
\begin{proof}
By \eqref{cutformula} all powers of degree at least $b_h$ can be discarded modulo $p^h$. Newton interpolation reproduces the polynomial remaining after truncation, because the differences of order $j$ at zero are its coefficients in the binomial basis. Changing its samples to those of $F$ preserves the congruence at every $x\in\Z_p$ since each $\binom xj$ is integral by continuity. Thus $P_h(x)\equiv F(x)\bmod p^h$ uniformly even when $j!\notin\Z_p^\times$.

Every positive-degree coefficient of $F$ or $F'$ is divisible by $p$, so both are constant modulo $p^h$ on classes modulo $p^{h-1}$. Binomial expansion in the Tate algebra gives
$F(x+p^t)-F(x)=p^t F'(x)+p^{2t}E$ with $E\in\Z_p$ for $t\ge1$. At $t=h$ the second condition of the multiple-root test is precisely $F'(x)\equiv0\bmod p^h$. In either test the closed sets for successive $h$ are nested. Compactness gives a point in their intersection exactly when all are nonempty. Thus a failed level is decisive, while finitely many surviving levels alone do not certify multiplicity.

At $t=s+1$ the condition on differences is exactly $v_p(F'(x))=s$. Then $F(x+p^{s+1}z)/p^{2s+1}$ is integral, its linear coefficient is a unit and higher coefficients are divisible by $p$. Solving for $z$ is a contraction. The resulting root has derivative valuation $s$ since the change in derivative is divisible by $p^{s+1}$. Conversely a zero with nonzero derivative has derivative valuation $s\ge1$. Its integer representative modulo $p^{2s}$ has the same derivative valuation and satisfies the required function congruence by the preceding precision bounds.
\end{proof}

\subsection{The deformed zero as a graph}
For a fixed cut with $\Lambda=1$ in Theorem~\ref{deform}, denote the right side of \eqref{Qintro} by $\mathcal Q(X,Y)$, replacing $n$ by $X$. The same notation applies to the half grid of Appendix~\ref{oldweights}.
\begin{corollary}\label{graph}
For every $x\in\Z_p$ there is a $Y\in\Z_p$ with $\mathcal Q(x,Y)=0$ if and only if $p\mid F_L(0)$. In that event the solution is unique at every $x$ and is a restricted function $Y(x)$, whose zeros are precisely the original zeros. At the half cut the criterion is $H_{a,p}=0$.
\end{corollary}
\begin{proof}
When the constant is a unit the reduction is nonzero everywhere. Otherwise $F_L/p$ is integral restricted and $Y\mapsto-F_L(X)/p-pY G_{p,a,L}(X,Y)$ contracts the unit ball in $\Z_p\langle X\rangle$ by the Gauss norm product bound and the factorization of differences of powers. Evaluation gives a solution, and contraction after evaluation gives pointwise uniqueness. At $Y=0$ the equation reduces to $F_L(x)=0$.
\end{proof}

\subsection{How often can a normalized cut take a prescribed value?}
\label{sec:gaps}
For this subsection and the next we write $P_h$ for a gap
polynomial, separately from the interpolation polynomial of
Theorem~\ref{rootTree}. The prime-by-prime test at the half cut singles out one length. A
different question is whether, for a fixed prime, many cuts can fail
simultaneously. We answer it by a short polynomial argument. The idea
of comparing nearby indices is familiar in problems on factorials
modulo primes, for instance in \cite{GLS}. Here the normalization can
change inside a block.

Use the notation of Proposition~\ref{generic}, with reduction in the
residue field $k$ indicated by a bar. Partition $1,\ldots,p$ into
maximal consecutive intervals on which the multiset $I_L$ is constant.
Write $s$ for their number, so $s\le d+1$. Fix one point $z\in\OO$
and put $u_L=F_L(z)$. For each interval $J$ choose a target
$y_J\in\OO$, independently. Put $r_J=|I_L|$ there.
For $h\ge1$ define the polynomial in $k[T]$
\[
 P_h(T)=\sum_{j=0}^{h-1}\bar x^j\overline W(T+j)
 \prod_{i=0}^{j-1}\prod_{\alpha}(T+i+\bar\alpha)
 \prod_{i=j+1}^{h-1}(T+i)^d .
\]
It has degree at most $e+d(h-1)$ if $\deg W\le e$. For a subinterval
of $m$ cuts let $s_0$ be the number of pieces it meets.

\begin{theorem}[Short gaps and arbitrary targets]\label{gap}
Count a cut in $J$ if
\[
 v_p(u_L-y_J)>r_J-\wt(r_J).
\]
If $P_1,\ldots,P_H$ are nonzero polynomials for an integer $H\ge1$,
the number $R$ of counted cuts in any such subinterval satisfies
\[
 R\le s_0+\frac{m-s_0}{H+1}+\frac{eH}{2}+
                 \frac{dH(H-1)}6 .
\]
It suffices that some upper parameter $\alpha$ has
$\overline W(d_\alpha)\ne0$ and $d_\alpha+H-1<p$.
\end{theorem}
\begin{proof}
Within a piece the first line of \eqref{stripped} cancels when
subtracting $F_L$ from $F_{L+h}$. The remaining difference is
$p^{r_J-\wt(r_J)}G(z)$ times the sum of terms with $L\le j<L+h$
in $T_L^*(pz)$. All removed factors are identical. At index $L$,
the product of the surviving numerator factors, divided by the
denominator and multiplied by $x^L$, is a unit because exactly the
crossed digits have been removed. With that unit omitted, reduction
of the difference after the indicated division by a power of $p$
is $P_h(L)/\prod_{i=1}^{h-1}(L+i)^d$. Indeed $G(z)$ reduces to
one, and successive unweighted factors have ratios
$\bar x\prod_{\alpha}(L+i+\bar\alpha)/(L+i+1)^d$ for
$0\le i<h-1$. There is no denominator at $p$ even for $L+h=p$.
Both ends meeting the same target imply $P_h(L)=0$. Since the
initial indices are distinct modulo $p$, a given gap $h\le H$
occurs at most $e+d(h-1)$ times \emph{across all pieces together}.
For the sufficient condition evaluate at $T=d_\alpha$. Only the
first term survives and none of its factors vanish.

Take the consecutive gaps between counted indices in each piece,
and write $N_h$ for their combined frequencies. Their total length is
at most $m-s_0$, and their number is at least $R-s_0$. Thus
\[
 (H+1)(R-s_0)\le m-s_0+
     \sum_{h=1}^H (H+1-h)(e+d(h-1)).
\]
Summation gives the claimed bound, also when some pieces are empty
of counted indices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:gap}]
For Family 10 set $z=0$, $e=1$ and $d=3$. The values at the half
digit are $-97$ and $-89$ modulo $p$. When the relevant value vanishes,
use the lesser of $d_a,d_{1-a}$. The two alternative values of $W_a$
are $-9,-185$ for the first row and $-45,-133$ for the second.
They are nonzero at the respective exceptional primes. This permits
every $H\le(p+1)/2$. Proposition~\ref{gap:geometric} below covers the rest of the stated range independently. The coefficient estimate \eqref{cutformula}
makes $F_L$ constant modulo $p$ on the whole closed unit disk, so any
zero even over $\C_p$ forces $F_L(0)\equiv0\bmod p$. Since $r_J=\wt(r_J)$,
the bound applies, giving the assertion. In particular all but
$O(p^{2/3})$ cuts have exactly the valuation of $h_L(n)$ for every
integer $n\ge0$, simultaneously.
\end{proof}

A first consequence holds for any fixed positive rational list in $(0,1)$
and fixed nonzero rational polynomial $W$ that does not vanish at one
of its negative parameters. Indeed, write that parameter as $A/B$
in lowest terms. For $p>B$ we have $B d_\alpha=k p-A$ with
$1\le k\le B-1$, so $p-d_\alpha\ge p/B$. Only finitely many primes
affect the nonvanishing of $W(-A/B)$. For $p>d+1$ the constant term
determines the reduction of the full series, and one can take
$H=\lfloor m^{1/3}\rfloor$ for all sufficiently large primes. This
gives a local $O_{d,e}(1+m^{2/3})$ concentration bound whenever the
full-block hypothesis holds. The estimate controls lengths at each
prime. It does not bound the number of primes exceptional at a
specified length rule.

\subsection{The exceptional polynomials and tests at several lengths}
\begin{proposition}\label{gap:geometric}
Suppose \(\overline W\ne0\) and \(1\le h<p\). Put
\[
 J_0(T)=\prod_{\bar\alpha\ne1}\prod_{i=0}^{d_\alpha}(T-i),
\]
counting parameter multiplicities. Then \(P_h\) is the zero polynomial
exactly when
\[
 \bar x\ne1,\quad \bar x^h=1,\qquad
 \overline W(T)=J_0(T) A(T^p-T)\quad\text{for some }A\in k[T].
\]
\end{proposition}
\begin{proof}
Work in \(k(T)\), with
\[
 \rho(T)=\bar x\,\frac{\overline W(T+1)\prod_\alpha(T+\bar\alpha)}
                        {\overline W(T)(T+1)^d}.
\]
Divide \(P_h\) by \(\overline W(T)\prod_{i=1}^{h-1}(T+i)^d\).
The quotient is \(D(T)=\sum_{j=0}^{h-1}\prod_{i=0}^{j-1}\rho(T+i)\).
If \(D=0\), subtraction of \(\rho(T)D(T+1)\) gives
\(\prod_{i=0}^{h-1}\rho(T+i)=1\). Shifting by one and dividing
shows that \(\rho(T+h)=\rho(T)\). As \(h\ne0\) in the prime field,
\(\rho\) has period one. Therefore \(\rho^h=1\), so \(\rho\) is
constant and equals \(\bar x\) by evaluation at infinity. The
geometric sum vanishes precisely under the two conditions on
\(\bar x\), as \(h<p\).

It remains to characterize \(\rho=\bar x\). At \(T=i\) for
\(i=p-2,p-3,\ldots,0\), the multiplicities \(m_i\) of the roots of
\(\overline W\) satisfy
\(m_i=m_{i+1}+\#\{\alpha:d_\alpha=i\}\). Thus \(J_0\) divides
\(\overline W\). Each factor string in \(J_0\) has consecutive quotient
\((T+1)/(T-d_\alpha)\), so \(\overline W/J_0\) has period one. Such
polynomials are exactly those in \(T^p-T\). Indeed a nonconstant
invariant polynomial has degree divisible by \(p\) by comparing the
next-to-leading coefficients under translation. Subtracting a multiple
of a power of \(T^p-T\) now gives induction on the degree. The
converse follows from the consecutive quotient.
\end{proof}

Thus for Family 10 all \(1\le H\le p-1\) are permitted, since the half
digit alone gives \(\deg J_0\ge(p+1)/2\) and each linear weight
has nonzero reduction, including at \(11\). More generally any fixed
nonempty rational list in \((0,1)\) and any fixed nonzero rational
weight polynomial have \(P_h\ne0\) for all \(1\le h<p\) and all
sufficiently large \(p\). For a parameter \(A/B\) in lowest terms
the positive integer \(B d_\alpha+A\) is a multiple of \(p\), so
\(d_\alpha+1\ge p/B\). Eventually \(\deg J_0>\deg W\). No restriction
on the values of \(W\) at the negative parameters is needed.

\begin{theorem}[Several targets and several lengths]\label{gap:many}
In the notation of Theorem~\ref{gap} choose \(\ell\) integral nodes
\(z_i\) with distinct residues, \(1\le\ell\le p\). One may take
\(0,\ldots,\ell-1\). On each piece \(J\) allow up to \(t\) target
vectors \(y\in\OO^\ell\). Count a cut once if some allowed vector
satisfies
\[
 v_p(F_L(z_i)-y_i)>r_J-\wt(r_J)+\ell-1\qquad(1\le i\le\ell).
\]
Whenever \(P_1,\ldots,P_H\) are nonzero the count satisfies
\[
 R\le t s_0+\frac{t(m-s_0)}{H+1}
     +\frac{1}{\ell}\left(\frac{eH}{2}+\frac{dH(H-1)}6\right).
\]
In particular for Family 10 and \(1\le t\le m\) one has
\[
 R\le 4t+\frac32 (tm)^{2/3}\ell^{-1/3}.
\]
\end{theorem}
\begin{proof}
Assign each counted cut to one matching vector. Within each piece and
each assigned class take the gaps between consecutive indices.
Write \(\widetilde P_h\) for the polynomial defining \(P_h\) with the
original integral coefficients. For both ends of such a gap, the
argument of Theorem~\ref{gap} now gives the exact factorization
\[
 \frac{F_{L+h}(z)-F_L(z)}{p^{r_J-\wt(r_J)}}=
 G(z)U_L(z)\frac{\widetilde P_h(L+pz)}
                     {\prod_{j=1}^{h-1}(L+pz+j)^d},
\]
where \(U_L\) is the stripped unweighted factor at \(L\), including
\(x^L\). All factors outside \(\widetilde P_h\) are units at each
node. Therefore \(v_p(\widetilde P_h(L+pz_i))>\ell-1\). Write
\(\widetilde P_h(L+Y)=\sum b_jY^j\). The terms with \(j\ge\ell\)
at \(Y=pz_i\) have valuation at least \(\ell\). The Vandermonde
matrix on the nodes has unit determinant, so
\(v_p(p^j b_j)>\ell-1\) for each \(j<\ell\). Thus \(L\) is a root
of multiplicity at least \(\ell\) modulo the maximal ideal.

Each starting index is used at most once, even when the allowed
vectors differ from one piece to another. Hence at most
\(\lfloor(e+d(h-1))/\ell\rfloor\) gaps can have a given size
\(h\le H\). Their total length over all sizes is at most
\(t(m-s_0)\), and their number is at least \(R-ts_0\).
The weighted summation of Theorem~\ref{gap} proves the estimate.
For Family 10 take
\(H=\min(p-1,\lfloor(\ell tm)^{1/3}\rfloor)\), so \(H+1\ge
(\ell tm)^{1/3}\).
\end{proof}

\begin{corollary}\label{gap:collisions}
For Family 10 label each cut in the interval by the vector of
\(F_L(z_i)\) modulo \(p^\ell\) at the \(\ell\) integer nodes
\(0,\ldots,\ell-1\). Let \(n_y\) be the multiplicity of a label.
Uniformly in the interval and the prime,
\[
 \sum_y n_y^2\ll m+\frac{m^{3/2}}{\sqrt\ell},\qquad
 \#\{y:n_y>0\}\gg \min(m,\sqrt{m\ell}).
\]
In particular even the first digit at zero takes at least a constant
times \(\sqrt m\) distinct values.
\end{corollary}
\begin{proof}
Order the positive multiplicities as \(n_1\ge n_2\ge\cdots\),
padding by zeros up to \(m\). Apply Theorem~\ref{gap:many} to the
\(j\) largest classes, using the same targets on all pieces. Then
\(n_j\le4+\tfrac32 m^{2/3}\ell^{-1/3}j^{-1/3}\).
Put \(B=\min(m,\lfloor\sqrt{m\ell}\rfloor)\). Summing squares
through \(B\) costs \(O(B+m^{4/3}\ell^{-2/3} B^{1/3})\).
If \(B<m\), the remaining squares sum to at most \(m^2/(B+1)\)
by \(n_{B+1}\le m/(B+1)\). These estimates give the first bound.
Cauchy--Schwarz gives the second.
\end{proof}

\subsection{A bound including all geometric multiplicities}
\begin{theorem}\label{gap:zeros}
For a fixed row of Family 10 let $s_L$ be the number of zeros of
$F_L$ in the closed unit disk of $\C_p$, with multiplicities. For
$1\le j\le p-4$ put $R_j=\#\{L:s_L\ge j\}$. Then
\[
 R_j\le 4+\min\left\{\frac{3p}{j+2},
                 \frac32 p^{2/3}j^{-1/3}\right\},
 \qquad \sum_{L=1}^p s_L=O(p\log p)
\]
with an absolute implied constant.
\end{theorem}
\begin{proof}
By the preparation argument of Section~\ref{jets}, the coefficient
at $s_L$ realizes the least valuation of all coefficients.
If $s_L\ge j$ and $j\le p-4$, this minimum is at least
$\wt(j+r)-r=j$, since $r\le3$ and $j+r\le p-1$.
In particular the label at $j$ distinct nodes is zero modulo $p^j$.
Theorem~\ref{gap:many} with one target proves the second estimate
inside the minimum. For the first, any gap $h$ between such cuts
within a piece gives a root of multiplicity at least $j$ in $P_h$.
Its degree is at most $3h-2$, and Proposition~\ref{gap:geometric}
excludes the zero polynomial for $1\le h<p$. Thus each gap is at
least $(j+2)/3$. Summing their lengths proves the first estimate.

It remains to control the part beyond $p-4$. There are at most
$4+3p/(p-2)$ cuts with $s_L\ge p-4$. For each, the nonzero rational
difference $S_a(L)-p\eps_a A_b$ has absolute value below $23+21p$.
Multiplication by $48600^p(p!)^3$ clears its denominator by the
coefficient ratios in Section~\ref{tree}. Since $h_L(0)$ is integral,
\[
 v_p(F_L(0))\le\log_p\big((23+21p)48600^p(p!)^3\big)=O(p).
\]
The lower bound $\wt(s_L+r)-r\ge (s_L+r)(p-2)/(p-1)-r$
therefore gives $s_L=O(p)$ on every cut. Summing $R_j$ through
$p-4$ with the first gap estimate, then allowing these boundedly
many larger contributions, proves the assertion.
\end{proof}

\subsection{Testing many primes at the same length}\label{sec:windows}

For clarity, call a pair $(a,p)$ \emph{exceptional at the first digit}
if $p\mid F_H(0)$. Such a pair need not a priori give a zero.
We now replace the variable start, stop and summand of
Proposition~\ref{halfcriterion} by rational sequences valid at once
for intervals of primes. We also give a single sequence for testing
both rows at the shortest possible stopping index of this construction.

For $e=1,2$ set $a_e=1/2-e/5$.
These subscripts run in the reverse order from $a_-,a_+$.
For a positive integer $M$ let
\[
 R_e(M)=\sum_{j=0}^{M-1}
 (139-8e+220j)
 \frac{j!\,(1-e/5)_j(1+e/5)_j}
      {243^j(3/2)_j^3}.
\]
Write $\operatorname{num}(x)$ for the signed numerator in lowest
terms, including $\operatorname{num}(0)=0$.

\begin{theorem}[One rational sum for a whole interval]\label{window}
For $p\ge7$ let $n_e$ be the unique integer in $[1,(p-1)/2]$
with $5n_e\equiv\pm e\bmod p$. For every integer
$n_e\le M\le(p-1)/2$,
\[
 H_{a_e,p}\equiv R_e(M)\pmod p.
\]
In particular, take $M\ge3$ and integers
$2M\le u<v\le\lfloor5M/2\rfloor+1$. Define
\[
 B(u,v)=\operatorname{num}\!\left(\frac{v!}{(u!)^3}\right).
\]
Then
\[
 \gcd\big(\operatorname{num}(R_e(M)),B(u,v)\big)
   =\prod_{\substack{u<p\le v\\ p\ {\rm prime}\\p\mid F_H(0)
                     \ {\rm for}\ a_e}}p .
\]
\end{theorem}
\begin{proof}
With $L,D$ as in Proposition~\ref{halfcriterion}, write $n=D-L+1$.
The digits of the complementary pair sum to $p-1$ and are distinct
from $L-1$, so $1\le n\le(p-1)/2$. Since $D$ reduces to
$-a_e$ or $a_e-1$, we have $5n\equiv\pm e$. Of two opposite nonzero
residues, exactly one has a representative in the required interval.
Thus $n=n_e$.

Put $i=L+j-1$. In the ratio $B_i/C_i$ the three upper factors
$i+1/2,i+a_e,i+1-a_e$ reduce to $j,j-e/5,j+e/5$ in some order.
The lower argument $i+1$ reduces to $j+1/2$. The weight at $L+j$
reduces to $139-8e+220j$. The $n$ summands in the test therefore
give the first $n$ summands of $R_e$. For $n\le j<M$ the numerator
of the unweighted summand contains a factor $n-e/5$ or $n+e/5$
that vanishes modulo $p$. All denominators remain units, since
the largest odd integer in them is $2M-1<p$. This proves the
congruence.

We have $5n_e=kp\pm e$ with $k=1$ or $2$, by the range of $n_e$.
For $p\le v$ the bound $5n_e\le 2p+2\le 5M+4$ implies $n_e\le M$.
The lower bound on $p$ gives $M\le(p-1)/2$ for both rows.
It remains to compute the numerator in $B$. In fact
$B(u,v)=\prod_{u<p\le v}p$ whenever $2\le u<v\le3u/2$.
A prime above $u$ occurs at most once and exactly when it is at most $v$.
For a prime $l\le u$ and a power $q=l^j\le u$ let
$k=\lfloor u/q\rfloor\ge1$. Then $v/q<3(k+1)/2$ gives
$\lfloor v/q\rfloor\le2k$. At most one further power lies in $(u,v]$,
with contribution one. Thus $v_l(v!)\le2v_l(u!)+1\le3v_l(u!)$.
This proves the exact product and hence the assertion.
\end{proof}

There is a resulting formulation of first-digit uniqueness containing
no primality condition. Start at $u_0=6$ and set
$M_j=\lfloor u_j/2\rfloor$, $u_{j+1}=\lfloor5M_j/2\rfloor+1$.
The first endpoints are $6,8,11,13,16,21,26,33$.
The sequence grows geometrically after these initial steps, since
$u_{j+1}=\tfrac54 u_j+O(1)$ and is strictly increasing.
For $j=6$ the first row in the order $e=1,2$ gives gcd $31$, the
second gives $1$. This follows by evaluating the thirteen terms
in $R_e(13)$ at $29$ and $31$. Thus uniqueness of $(3/10,31)$ at
the first digit is equivalent to the gcd being one for all remaining
intervals and both rows. A proof that no further zero exists could
also allow further exceptional pairs if they fail the root tests in
Theorem~\ref{rootTree}. The two uniqueness questions are distinct.

\subsection{A common recurrence for the two rows}\label{sec:contiguous}
For $n\ge1$ let
\[
 Y_n(x)=\sum_{j=0}^{n-1}
 \frac{j!\,(1-n)_j(1+n)_j}{(3/2)_j^3}x^j,\qquad
 h=x\frac{\mathrm d}{\mathrm dx}+\frac12,\]
\[
 C(n)=\big[(71-200n^2)Y_n+660hY_n\big]_{x=1/243}.
\]
In particular $C(1)=201$. Set
\[
 D(n)=(25n^2-1)(25n^2-4).
\]
\begin{proposition}\label{commonsequence}
The exceptional pairs are in bijection with the pairs $(n,p)$
where $n\ge1$ and $p\ge7$ is a prime greater than $2n$ dividing
$\gcd(\operatorname{num}(C(n)),D(n))$. The row is specified by
$25n^2\equiv e^2\bmod p$. Moreover, the three values
$Y_n,hY_n,h^2Y_n$ advance by a rational affine recurrence whose
only possible denominator primes, apart from 2 and 3 at $x=1/243$,
divide $(n+1)(2n+1)$.
\end{proposition}
\begin{proof}
In the term of index $j$ the new weight is
$401-200n^2+660j$. If $5n\equiv\pm e$, its reduction is
$401-8e^2+660j=3(139-8e+220j)$ for either $e$.
Also the two complementary factors in the numerator agree as
an unordered pair with those of $R_e(n)$. Hence
$C(n)\equiv3R_e(n)$ with unit denominators. The condition $p>2n$
forces $n=n_e$, and the two factors of $D(n)$ cannot both vanish
since they differ by three. Theorem~\ref{window} proves the bijection.

For the recurrence put $\lambda=n+1/2$, $r=n/(n+1)$ and write
$(U,V,W)=(Y_n,hY_n,h^2Y_n)$, with a superscript $+$ for $n+1$.
Starting from $(1,1/2,1/4)$ the rule is
\begin{align*}
 \lambda^3 U^+&=\frac{1+r}{8}
 +r\lambda\big[2(1-x)W+(2\lambda-(2\lambda+1)x)V
                         +\lambda(\lambda-x)U\big],\\
 V^+&=\lambda U^+-r(V+\lambda U),\\
 W^+&=\lambda V^+-r(W+\lambda V).
\end{align*}
Indeed comparing consecutive summands gives
\[
 \big[h^3-x(h+1/2)((h+1/2)^2-n^2)\big]Y_n=1/8 .
\]
The highest putative coefficient on the left is zero by the
factor $1-n$ in the rising product at its last step.
For $0\le j<n$ the ratio of the coefficients of $Y_{n+1}$ and
$Y_n$ is $r(n+1+j)/(n-j)$. Thus
$(h-\lambda)Y_{n+1}=-r(h+\lambda)Y_n$, also in degree $n$
since $h-\lambda$ kills $x^n$. This gives the last two equations.
In the differential equation for $Y_{n+1}$ the cubic in $h$ multiplying
$x$ has factor $h-\lambda$. Subtract $\lambda^3$ from $h^3$ and
use the same factor in the difference. We obtain
\[
 \lambda^3 Y_{n+1}=\tfrac18+
 r\big[h^2+\lambda h+\lambda^2-x(h+1/2)(h+\lambda+1)\big]
       (h+\lambda)Y_n.
\]
Eliminating $(1-x)h^3Y_n$ by its differential equation yields the
first equation. All $x$ factors here stand to the left of $h$.
The listed divisors follow directly and are units at the primes
tested at every step before reaching $n=n_e$.
\end{proof}

For example $C(6)=-28516758513303785887417/4359744722104192575$.
Its numerator has gcd $31$ with $D(6)$ after removing primes at
most twelve. The value $n=6$ detects the row $e=1$ at $31$.
The shorter recurrence also has an interpretation independent of
the exceptional set. For any $1\le n\le(p-1)/2$ its three entries
at $1/243$ give the zeroth and first two shifted moments of the
translated terminating polynomial modulo $p$. Only at the two
specified indices do these moments specialize to the two rows
of Family 10.

\subsection{A rank-two test and two quadratic unit quotients}
\label{sec:legtest}
The half cut admits a description using the Legendre polynomial of
the \emph{smaller} outer digit. A single pair of quadratic unit
quotients works in both rows. The dependence on the row lies in
two polynomials over the rationals, specified without reference
to the prime. The first variation of a polynomial block determines
a common slope, including at a zero of the Legendre polynomial.

Use $p\ge7$, $a=a_e=1/2-e/5$, $e=1,2$,
$D=\min(d_a,d_{1-a})$, $m=(p-1)/2$ and $n=m-D=n_e$.
Here $D$ is the smaller digit, whereas the upper endpoint in
the defining sum for $H_{a,p}$ is the larger digit $p-1-D$.
Thus $0\le D<m$ and $D(D+1)\equiv-a(1-a)\bmod p$.
In this subsection abbreviate $A=A_a$ and write
\[
 z=1-t^2,\qquad \delta=(t^2-1)\partial_t,\qquad
 T=11\sqrt6/27,\qquad k=B/(2T)=45\sqrt6 .
\]
Use the last expression for $k$ in the residue field, also at
$11$. Reductions of algebraic numbers take place in a finite
unramified extension with arithmetic Frobenius $\sigma$.
For a local unit $v$ define
\[
 \mathfrak q(v)=\frac{v^p/\sigma(v)-1}{p}\bmod p .
\]
It is additive on products and zero on roots of unity of order
prime to $p$. Set
\[
 \beta=\frac{-1+2\sqrt{-2}}3,\qquad \gamma=5+2\sqrt6,\qquad
 \mathfrak q(\beta)=b_p\sqrt{-2},\qquad
 \mathfrak q(\gamma)=c_p\sqrt6 .
\]
The coefficients $b_p,c_p$ belong to $\mathbb F_p$, since both
numbers have norm one and conjugation negates the quotient.
Equivalently use $\beta^{p-\leg{-2}}$ and
$\gamma^{p-\leg6}$, subtract one, divide by $p$ and take
the coefficients of $\sqrt{-2}$ and $\sqrt6$, respectively.
These two coefficients are unrelated to the shifted upper
parameter $b$ and the constant of the cut error.

Let $P=P_D(t)$ be the Legendre polynomial. At infinity put
\[
 L(t)=\sum_{j\ge0}\frac{t^{-2j-1}}{2j+1},
 \qquad W=\text{polynomial part of }P L .
\]
Define an even polynomial $J_D$ and an odd polynomial $R_D^\circ$
by
\begin{align}
 tJ_D+\delta J_D&=tP^2,\qquad \deg J_D\le 2D, \label{eq:JD}\\
 tR_D^\circ+\delta R_D^\circ
 &=J_D-tPW-\frac{1}{2D+1},\qquad
 \deg R_D^\circ\le 2D-1 .\label{eq:RD}
\end{align}
In particular $J_0=1$ and $R_0^\circ=0$ in this local notation.
The superscript distinguishes this polynomial from the sums
$R_e(M)$. Their construction and the solvability of the second
equation are justified below. Since $T^2=242/243$, the numbers
$J_D(T)$ and $R_D^\circ(T)/\sqrt6$ are rational.

\begin{theorem}[Half-cut evaluation by quadratic unit quotients]
\label{thm:twoquadratic}
Write $\tau=1$ if $P(T)\ne0\bmod p$ and $\tau=-1$ otherwise.
Then $\tau=\delta_a=\leg6\eps_a$ in the notation of~\eqref{perm}.
For either row and every $p\ge7$,
\begin{equation}\label{eq:twoquadratic}
 H_{a,p}=270\tau\left(
 \frac{R_D^\circ(T)}{\sqrt6}+\frac32 c_p J_D(T)
       +\frac{45 b_p}{2(2D+1)}\right)\quad\text{in }\mathbb F_p .
\end{equation}
Thus first-digit exceptionality is equivalent to the vanishing
of the expression in parentheses, with no need to determine
$\tau$. This uses no nonvanishing hypothesis on
$J_D(T)$, $b_p$ or $c_p$.
\end{theorem}

\paragraph{The two rational polynomials.}
For this calculation work over $\Q$. Put $g=D(D+1)(t^2-1)$.
The Legendre equation is $\delta^2P=gP$. Write $Q=PL-W$.
By Rodrigues' formula and integration by parts,
\[
 Q(t)=\frac12\int_{-1}^{1}\frac{P(v)}{t-v}\,dv
       = O(t^{-D-1}) \quad(t\to\infty).
\]
Indeed the polynomial part of $PL$ is the integral of
$(P(t)-P(v))/(2(t-v))$, and the moments through degree $D-1$
vanish by the $D$ integrations by parts. We have
$\delta L=-1$, so $(\delta^2-g)Q=-2\delta P-(\delta^2-g)W$
is polynomial. For $D\ge1$ the potential term of degree $1-D$
at infinity cancels since $(-D-1)(-D)=D(D+1)$. Thus this
polynomial vanishes, and the claim is immediate for $D=0$.
Consequently the Wronskian $P\delta Q-Q\delta P$ is constant.
At $t=1$ its polynomial expression is $-1$, so
\begin{equation}\label{eq:Wleg}
 P^2+P\delta W-W\delta P=1,\qquad
 (\delta^2-g)W=-2\delta P .
\end{equation}
At infinity the Wronskian now gives $PQ\sim1/((2D+1)t)$.
We will also use $W(1)=\sum_{j=1}^{D}1/j$. In fact the
Legendre recurrence for $P_d$ gives the same recurrence
for the polynomial parts $W_d$ for $d\ge1$ since $tQ_d$
has no polynomial part. At one the recurrence reads
$(d+1)(W_{d+1}(1)-W_d(1))=d(W_d(1)-W_{d-1}(1))$,
with $W_0=0,W_1=1$.

The map $f\mapsto tf+\delta f$ takes $t^j$ to
$(j+1)t^{j+1}-jt^{j-1}$. This proves the first construction
by descending coefficients. For the second, the possible
obstruction on even polynomials is the functional
\[
 \mathcal M(F)=[t^{-1}]\frac{F(t)}{\sqrt{t^2-1}}
\]
at infinity, with the square root $r_-$ starting with $t$.
Indeed $(tf+\delta f)/r_-=(r_-f)'$, so its image has zero
functional, and the triangular calculation misses just
one constant. To compute the obstruction put $K=r_-J_D$.
Then $K'=tP^2/r_-$, hence
\[
 \frac{J_D-tPW}{r_-}=-(LK)'+\frac{tPQ}{r_-}.
\]
The coefficient of $t^{-1}$ is $1/(2D+1)$. This proves
\eqref{eq:RD}. All divisions in these constructions are by
integers with prime factors at most $2D+1$ or by powers of two.
In particular the polynomials reduce at $p$, including when
$D=0$.

\paragraph{The forced Legendre equation.}
Work now in characteristic $p$, with a symbol $r$ satisfying
$r^2=z$ and $\delta r=tr$. Put
$\theta=z\partial_z$ and use $Y_n$ of
Proposition~\ref{commonsequence}. For $y=rY_n(z)$ the
differential equation there gives
\[
 [\theta^3-z(\theta+1/2)(\theta+a)(\theta+1-a)]y=r/8 .
\]
Indeed $n^2\equiv(1/2-a)^2$. As $\delta=2t\theta$ and
$g=a(1-a)z$ after reduction, the operator multiplied on the
left by $8t$ is $\delta^3-4g\delta-2(\delta g)$.
Consequently
\begin{equation}\label{eq:forcedleg}
 V=P\delta y-2(\delta P)y,\qquad
 (\delta^2-g)V=P\delta r .
\end{equation}
For the second identity, differentiating the first twice
and using $\delta^2P=gP$ gives
$(\delta^2-g)V=P(\delta^3y-4g\delta y-2(\delta g)y)$.
This step lowers the differential order by one. The polynomial
$V/r$ has degree at most $D+2n-1=p-D-2$ and parity $D+1$.

Define
\[
 I=P\delta V-(\delta P)V,\qquad
 M=PV-W\delta V+(\delta W)V .
\]
Equations~\eqref{eq:Wleg} and \eqref{eq:forcedleg} give
\begin{equation}\label{eq:IMleg}
 V=PM+WI,\qquad
 \delta I=P^2\delta r,\qquad
 \delta M=I-PW\delta r .
\end{equation}
Here $I/r$ is even of degree at most $p-1$, and $M/r$ is
odd of degree at most $p-2$. Since $I$ is therefore an odd
polynomial in $r$ of degree at most $p$, the first integration
has the form $I=rJ_D+\lambda r^p$. This undetermined last term
is essential.

For the second integration let $U_j$ be the Chebyshev polynomial
defined by $U_0=1$, $U_1=2t$, $U_{j+1}=2tU_j-U_{j-1}$. Put
\[
 E_p(t)=-\sum_{j=1}^{m}\frac{U_{2j-1}(t)}{j}.
\]
Then
\begin{equation}\label{eq:Cheb}
 tE_p+\delta E_p=1-(-1)^m z^m .
\end{equation}
Indeed set $x=t+\mathrm i r$ with $\mathrm i^2=-1$.
Then $x^{-1}=t-\mathrm i r$, $\delta x=\mathrm i r x$ and
$U_{2j-1}=(x^{2j}-x^{-2j})/(2\mathrm i r)$. Differentiating
$r E_p$ gives $-r\sum_{j=1}^m(x^{2j}+x^{-2j})$.
The sum including the term $1$ is
$(x^p-x^{-p})/(x-x^{-1})=(-1)^m z^m$.
Equations~\eqref{eq:RD} and \eqref{eq:Cheb} now imply
\begin{equation}\label{eq:legprimitives}
 \frac{I}{r}=J_D-\frac{(-1)^m z^m}{2D+1},\qquad
 \frac{M}{r}=R_D^\circ+\frac{E_p}{2D+1}.
\end{equation}
To check uniqueness, subtract these candidates from the actual
primitives. The difference of the equations for $M/r$ gives
$tf+\delta f$ equal to a constant multiple of $z^m$, with
$f$ odd of degree at most $p-2$. The functional $\mathcal M$
above reduces in this degree, and
$\mathcal M(z^m)=\binom{2m}{m}/4^m\equiv(-1)^m\bmod p$.
Hence the multiple is zero. The triangular map on this odd
space is injective, proving both formulas.

\paragraph{The finite logarithm at the marked point.}
Put $t=T$, $r=1/(9\sqrt3)$, $x=T+\mathrm i r$ and
$v=(1-x)/(1+x)$, choosing $\mathrm i^2=-1$ and $\sqrt{-2}=\mathrm i\sqrt6/\sqrt3$.
Since $1\pm T$ are units, $1\pm x$ are units as well.
With $\chi=\leg{-3}$ we have
\begin{equation}\label{eq:chebvalue}
 \frac{E_p(T)}{\sqrt6}=\frac32(15 b_p+\chi c_p).
\end{equation}
To see this, write $\mathcal L(w)=\sum_{i=1}^{p-1}w^i/i$.
For any integral lift of $w$ the binomial expansion gives
$\mathcal L(w)\equiv(1-w^p-(1-w)^p)/p\bmod p$.
Pairing even powers and using
$\mathcal L(x^{-1})=-x^{-p}\mathcal L(x)$ gives
\begin{align*}
 E_p(T)
 &=\frac{\mathrm i}{2r}
 \big((1+x^{-p})\mathcal L(x)+(1-x^{-p})\mathcal L(-x)\big)\\
 &\equiv\frac{\mathrm i}{2r}(1+x^{-p})(1+x)^p
 \frac{(1-x^p)/(1+x^p)-v^p}{p}\pmod p.
\end{align*}
Write $X=\sigma(x)$. In the last quotient substitute
$x^p\equiv X(1+p\mathfrak q(x))\bmod p^2$ and the corresponding
identity for $v$. Since $\sigma(v)=(1-X)/(1+X)$, multiplication
of this quotient by $(1+X^{-1})(1+X)$ gives
$-2\mathfrak q(x)-(X^{-1}-X)\mathfrak q(v)$ modulo $p$.
Now $X^{-1}-X=-2\chi\mathrm i r$ and direct multiplication gives
$x^2=-\beta^5$ and $v^2=-\gamma^{-3}$.
Consequently
\[
 E_p(T)=-\mathrm i\mathfrak q(x)/r-\chi\mathfrak q(v)
 =-\frac{5\mathrm i\sqrt{-2}}{2r}b_p+\frac{3\chi\sqrt6}2 c_p ,
\]
as required.

\paragraph{First variation of the digit polynomial.}
Write $h_d=\sum_{j=1}^d1/j$, $A=A_a$, and put
\[
 C_j(u)=\frac{\prod_{\alpha\in\mathcal A_a}(\alpha+u)_j}
                  {(1+u)_j^3},\qquad
 F=\sum_{j<p}C_j(0)z^j,\qquad F_1=\sum_{j<p}C'_j(0)z^j .
\]
In characteristic $p$ one has $F=P^2$. Indeed $P^2$ solves
the homogeneous equation for $y$ by the symmetric square
calculation above. It is a polynomial of degree $D$ in $z$,
its constant term is one, and comparison of coefficients through
degree $p-1$ determines all coefficients in that range. Moreover
$\deg_z F_1\le m$, since $j>m$ gives at least two factors
vanishing at $u=0$.

We claim that
\begin{equation}\label{eq:variationleg}
 F_1=2t^p P W+
 P^2\left(\sum_{j=1}^m\frac{t^{2j}-1}{j}-2h_D\right).
\end{equation}
Adjoin a formal symbol $\ell$ with $\theta\ell=1$.
Then $f=F_1+\ell F$ satisfies the same homogeneous equation.
Indeed, apply the operator to
$(1+u\ell)\sum_{j<p}C_j(u)z^j$ modulo $u^2$.
The interior terms cancel by the coefficient ratio. At degree
zero the remainder is divisible by $u^3$, and at degree $p$
the product $C_{p-1}(u)\prod_{\alpha\in\mathcal A_a}
(p-1+\alpha+u)$ has three vanishing factors.

Thus $U=P\delta f-2(\delta P)f$ satisfies $\delta^2 U=gU$.
The formal symbol drops out since $F=P^2$, so $U$ is a
polynomial of degree at most $p+D$ and parity $D+1$.
The even polynomial $P\delta U-U\delta P$ is killed by $\delta$
and has degree at most $p+2D+1<2p$. Hence it is constant,
and evaluation at $1$ makes it zero. By~\eqref{eq:Wleg},
$P$ and $\delta P$ are coprime, so $U/P$ is a polynomial.
It is odd, killed by $\delta$, of degree at most $p$, and
equals $2$ at $1$ since $\delta\ell=2t$. Therefore $U=2t^pP$.
It follows that
\[
 \delta\left(\frac{F_1}{2P^2}\right)=\frac{t^p}{P^2}-t,
 \qquad
 \delta\left(\frac{W}{P}\right)=\frac1{P^2}-1 .
\]
Subtracting $t^p W/P$ and $\sum_{j=1}^m(t^{2j}-1)/(2j)$
from $F_1/(2P^2)$ leaves a rational function with zero derivative.
Its finite poles have order at most two, since $P$ has simple
roots by~\eqref{eq:Wleg}, and its pole at infinity has order at
most $p-1$. Such a function is constant, as is seen by partial
fractions. Its value at $1$ is $-h_D$. This proves
\eqref{eq:variationleg}.

\paragraph{The common slope in the ordered CM basis.}
We next show that the following two alternatives hold at $t=T$,
where $s_p=\tfrac32\sqrt6\,c_p$.
\begin{align}
 P(T)\ne0:\quad & AP+2k\delta P=0,\qquad W=s_pP ,
       \label{eq:ordinaryleg}\\
 P(T)=0:\quad & \delta W+\frac{A}{2k}W=s_p\delta P .
       \label{eq:nonordinaryleg}
\end{align}
All these equalities are in the residue field.
First suppose $p\ne11$. For any scalar function $f$ set
\[
 \mathcal J(f)=\left.\Sq(L_a(t))M_a(t)
          (f,\theta f,\theta^2 f)\tr\right|_{t=T}.
\]
If $Z_1,Z_2$ satisfy $\delta^2 Z_i=gZ_i$, then
\[
 \mathcal J(Z_1 Z_2)=\mathbf z_1\odot\mathbf z_2,\qquad
 \mathbf z_i=(Z_i,AZ_i+2k\delta Z_i)\tr\big|_{t=T},
\]
where $\odot$ has coordinates
$(x_1y_1,(x_1y_2+x_2y_1)/2,x_2y_2)\tr$ on vectors $x,y$.
For a square this follows by inserting $\delta=2t\theta$
in~\eqref{basis} and using $\delta^2 Z_i=a(1-a)zZ_i$.
Polarizing gives the assertion. For formal differential symbols
we specify their values only after taking the indicated derivatives.

We need the first two columns of
$\Sq(L_a(T))M_a(T)H(T)$. Its constant column modulo $p$ is
$\mathcal J(F)$ by~\eqref{division}. Its middle entry is zero
by Lemma~\ref{weight}, so for
$\mathbf p=(P,AP+2k\delta P)\tr|_{t=T}$ one has
$\mathbf p_1\mathbf p_2=0$. By~\eqref{eq:Wleg} the two entries
cannot vanish together.

In addition, the two outer entries of the column of $X$ are
zero modulo $p^2$. To see this, factor the matrix in question as
\[
 \big[\Sq(L_a(T))\HR(T)\Sq(L_b(T^*))^{-1}\big]
 \big[\Sq(L_b(T^*))M_b(T^*)\big].
\]
The first factor is diagonal or anti-diagonal by the proof
of Lemma~\ref{weight}. The last column of the product is
divisible by $p^2$, by the coefficient bound in
Section~\ref{block} and~\eqref{division}. Since the second factor
is lower triangular with unit diagonal entries in the local ring,
the last column of the first factor is divisible by $p^2$ too.
Its middle column is supported on the middle entry, proving
the assertion for the product. Its constant column modulo $p$
is consequently supported on the first entry if $\delta_a=1$
and on the last entry if $\delta_a=-1$, because the first
factor acts in the order specified in Lemma~\ref{geom} and
the middle multiplier is divisible by $p$. This identifies
$\tau=\delta_a$.

At the marked point put $G(X)=z_0^{(p-1)X}U(X)$, using here the
interpolation of Section~\ref{block}. The same coefficient bounds
give
\[
 g_1:=\frac{G'(0)}{p}\equiv\frac{G(1)-1}{p}
 \equiv\mathfrak q(z_0)+2h_D+h_m\pmod p.
\]
Indeed, in the factor for $\alpha$ of $U(1)$ write
$\alpha+i=i-d+p\alpha'$ with $d=d_\alpha$ and
$\alpha'=(\alpha+d)/p$. After removing $i=d$ and dividing
by $(p-1)!$ the result is
\[
 \frac{(-1)^d}{\binom{p-1}{d}}
 (1+p\alpha'(h_{p-1-d}-h_d))\equiv1+p h_d\bmod p^2
\]
since $h_{p-1-d}\equiv h_d\bmod p$.
The three digits are $D,m,p-1-D$.

In~\eqref{division} we have $R_j(X)=C_j(pX)$. Consequently
the column of $X$ divided by $p$ reduces to
$\mathcal J(f+g_1 F)$, taking $\ell(T)=0$ and keeping $g_1$
constant. Indeed differentiating the moment $(j+pX)^i$
contributes $i j^{i-1}$ after division by $p$ for $i=1,2$,
exactly the contribution of $\ell F$.
Adjoin a second formal symbol $\Lambda$ with $\delta\Lambda=-1$
and put $\Lambda(T)=0$ after differentiation. By~\eqref{eq:variationleg},
\[
 f+g_1F=2P\big(t^p(W-P\Lambda)+KP\big),\qquad
 K=t^p\Lambda+\tfrac12\left(\ell+g_1-2h_D+
                   \sum_{j=1}^m(t^{2j}-1)/j\right).
\]
Here $\delta K=0$ and $(\delta^2-g)(W-P\Lambda)=0$ by
\eqref{eq:Wleg}. At the marked point,
\begin{align*}
 K(T)&=\tfrac12\big(\mathfrak q(z_0)+\mathcal L(T)+\mathcal L(-T)\big)\\
 &=-\tfrac12 T^p\big(\mathfrak q(1+T)-\mathfrak q(1-T)\big)
 =-T^p s_p .
\end{align*}
The second equality follows by the binomial expression for
$\mathcal L$ and $(1+T)(1-T)=z_0$. The last uses
$(1+T)/(1-T)=\gamma^3$.
Thus the column after division reduces to
\[
 2T^p\mathbf p\odot(\mathbf w-s_p\mathbf p),\qquad
 \mathbf w=(W,AW+2k(\delta W+P))\tr\big|_{t=T}.
\]
Its vanishing outer entries prove the asserted slope in each
case, since exactly one coordinate of $\mathbf p$ is nonzero.
At $p=11$, $T=0$ in the residue field, and $D=3,1$ for
$e=1,2$ respectively. Both Legendre polynomials are odd,
in agreement with $\delta_a=-1$ in both rows. Now $c_{11}=6$ by direct squaring modulo
$121$. Substitution of $P_3=(5t^3-3t)/2$, $W_3=5t^2/2-2/3$,
$P_1=t$, $W_1=1$ proves~\eqref{eq:nonordinaryleg} directly.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:twoquadratic}]
At $T$ the translated sum of Theorem~\ref{window} reads
$H_{a,p}=(Ay+k\delta y)/r$, since $kT=B/2$.
If $P(T)\ne0$, equation~\eqref{eq:ordinaryleg} gives
\[
 H_{a,p}=\frac{kV}{rP}=\frac{k}{r}(M+s_p I).
\]
If $P(T)=0$, we have $V=-2(\delta P)y$ and
$\delta V=-(\delta P)\delta y$ there. Differentiating
$V=PM+WI$ and using~\eqref{eq:IMleg} gives
$\delta V=(\delta P)M+(\delta W)I$ at $T$.
Therefore~\eqref{eq:nonordinaryleg} gives
$H_{a,p}=-k(M+s_p I)/r$. Substituting~\eqref{eq:legprimitives}
and~\eqref{eq:chebvalue}, the two terms involving $\chi c_p$
cancel because $(-1)^m z_0^m=\chi$. Since $k\sqrt6=270$,
the result follows.
\end{proof}

At $31$ the unit coefficients are $(b_{31},c_{31})=(13,7)$.
In the order $e=1,2$ the tuples
$(D,\tau,J_D(T),R_D^\circ(T)/\sqrt6,H_{a,p})$
are $(9,1,28,21,0)$ and $(3,1,10,11,17)$.
In particular, the vanishing at $31$ is a cancellation with
both unit quotients nonzero. For a fixed prime the two exceptional
conditions are affine lines in the same two coordinates
$(b_p,c_p)$. Subtracting the two equations after multiplication
by their respective $2D+1$ eliminates $b_p$ without dividing by
a possibly vanishing difference. The evaluation alone does
not rule out another prime on either line.

\begin{corollary}[Other marked points]\label{cor:otherleg}
Let $p\ge7$ and let $a$ be any rational $p$-adic unit for which
$D=\min(d_a,d_{1-a})<m$. Use $n=m-D$, $Y_n$ as above, and
let $T,r$ be unramified units with $T^2+r^2=1$. For an integral
$A$ and a unit $k$, use $\mathcal J$ as above with $B=2kT$,
$a$ in place of the row parameter, and $A_a=A$.
Form $F,F_1,f=F_1+\ell F$ by the same finite formulas, with
$\ell(T)=0$, and put $g_1=\mathfrak q(r^2)+2h_D+h_m$.
Assume the middle entry of $\mathcal J(F)$ and both outer
entries of $\mathcal J(f+g_1 F)$ vanish in the residue field.
With $\tau=1$ if $P_D(T)\ne0$ in that field and $-1$ otherwise,
put $s=\mathfrak q((1+T)/(1-T))/2$. Then
\[
 \left.\frac{(A+k\delta)(\sqrt z\,Y_n(z))}{\sqrt z}\right|_{t=T}
 =\tau k\left(R_D^\circ(T)+sJ_D(T)
 -\frac{\mathrm i\,\mathfrak q(T+\mathrm i r)}{r(2D+1)}\right).
\]
\end{corollary}
\begin{proof}
The two finite hypotheses give the same slope calculation with
$s$ replacing $s_p$. The forced equation and its two primitives
only used $n^2=(1/2-a)^2$ in the residue field.
In the finite logarithm calculation replace $\chi$ by
$(-r^2)^m$, since $X^{-1}-X=-2(-r^2)^m\mathrm i r$ modulo $p$.
Now $v^2=-(1-T)/(1+T)$ gives $\mathfrak q(v)=-s$.
Thus $E_p(T)=-\mathrm i\mathfrak q(T+\mathrm i r)/r+(-r^2)^m s$,
and the last term cancels in~\eqref{eq:legprimitives}.
\end{proof}

\subsection{Rationally moving cuts}\label{sec:rays}
The common-length test extends to other hypergeometric systems.
Return to Proposition~\ref{generic}. Fix the list in
$(0,1)\cap\Q$, a nonzero rational argument $x$ and a rational
polynomial $W$. Assume the full-block hypothesis there for the
primes considered, allowing its output to depend on $p$.
Take $L=\gamma p+\delta$ with rational $0\le\gamma<1$ and
$\delta\in\Q$. Fix a reduced residue class modulo a common denominator
of the parameters, $\gamma$ and $\delta$ on which $L$ is integral
and eventually $1\le L\le p$. Each digit $d_\alpha$ is affine
in $p$ on that class. More explicitly, for $\alpha=A/B$ in lowest
terms choose $1\le t<B$ with $tp\equiv A\bmod B$. Then
$d_\alpha=(tp-A)/B$ for sufficiently large primes. Thus the order
of the digits relative to the cut stabilizes. Assume at least one
digit remains at or above the cut. Denote the smallest such digit
by $D_*$, and write $D_*=\sigma p+\tau$ with $\sigma<1$.

\begin{proposition}\label{rays}
For all sufficiently large primes of the class and
$D_*-L+1\le M\le p-L$ the condition $p\mid F_L(0)$, meaning
$v_p(F_L(0))\ge1$, is equivalent to divisibility by $p$ of the
numerator of the rational number
\[
 \sum_{j=0}^{M-1} W(\delta+j)x^j
        \frac{\prod_\alpha(\delta+\alpha)_j}{(1+\delta)_j^d}.
\]
Here $\delta$ is required to avoid the negative integers.
The same $M$ works for all sufficiently large primes of the class
in each interval $(T,cT]$ with fixed $c>1$ satisfying
$c(\sigma-\gamma)<1-\gamma$.
\end{proposition}
\begin{proof}
For $p>d+1$ the filtration through degree $d$ is the degree itself.
Since $r<d$, the first term in \eqref{stripped} disappears modulo
$p$. All factors already stripped precede index $L$. In the
second term divide out the common unweighted product through
index $L-1$ with those factors omitted. It is a unit, as is $G(0)$.
The terms left have numerators starting at $L+\alpha$ and
denominators starting at $L+1$ in each position. These reduce to the
displayed factors, with unit denominators since $L+M-1\le p-1$.
Every term of index $j>D_*-L$ vanishes modulo $p$. This proves the
equivalence, including repeated digits. Finally the required lower
bound on $M$ is at most $(\sigma-\gamma)cT+\tau-\delta+1$ and
the upper bound is at least $(1-\gamma)T-\delta$. Their difference
allows an integer choice for all large $T$.
\end{proof}

\subsection{Integer products and cost of the interval test}\label{sec:binary}
For the denominator-ten pair one can test all the first digits
through $X$ using $O(\log X)$ gcds of integers, with total bit
cost $\widetilde O(X)$ using fast arithmetic. Here the tilde
suppresses powers of $\log(2X)$. For comparison with existing
algorithms, Costa, Kedlaya and Roe \cite{CKR,CKR2} use accumulating
remainder trees for simultaneous hypergeometric trace computations.
Our observation is the common rational value on each interval and
the resulting gcd test. We use ordinary balanced products.

For $k\ge1$ put
\[
 b_k=8k(5k-e)(5k+e),\qquad c_k=6075(2k+1)^3,\qquad
 w_k=139-8e+220k ,
\]
and put $w_0=139-8e$. Multiply in increasing order,
\[
 \begin{pmatrix}b&t\\0&c\end{pmatrix}
 =\prod_{k=1}^{M-1}
 \begin{pmatrix}b_k&w_{k-1}c_k\\0&c_k\end{pmatrix},
 \qquad R_e(M)=\frac{t+bw_{M-1}}{c}.
\]
Indeed $b_k/c_k$ is the successive ratio of the unweighted
terms. An added matrix increments $t/c$ by the current $b/c$
times the new weight. The convention of stopping at $M-1$ keeps
the denominator prime to every $p>2M$.

To cover all $7\le p\le X$, start with integer $v=\lfloor X\rfloor$
and take $M=\lceil 2(v-1)/5\rceil$, $u=2M$. Use $(u,v]$ and restart
at $v=u$, stopping at six. For $v\ge7$ we have $6\le u<v$ and
$v\le\lfloor5M/2\rfloor+1$. Since $u=4v/5+O(1)$ the total of all
upper endpoints is $O(X)$. The products of $O(v)$ small integers
for $B(u,v)$ and of $O(v)$ matrices of fixed size for $R_e$ have
$O(v\log(2v))$ bits at each level in total. Multiplication,
division and gcd on $b$ bits with $\widetilde O(b)$ cost give
$\widetilde O(v)$ operations per interval, including reduction to
lowest terms. One may instead form $B$ by a sieve. The gcd lists
the exceptional primes as a product. To report them individually,
split a nontrivial product by taking gcds down the tree of the
interval primes. The bit sizes at each level are again bounded in
sum by $O(v\log(2v))$. The same argument applies on each of the
finitely many residue classes of Proposition~\ref{rays}, with a
sieve for the primes in the class and fixed rational polynomial
factors after clearing constant denominators.

Here are details of the exact divisions that reduce the memory
cost in the supplied program. For a block of length $m$ let
\[
 d_m=\prod_{\substack{l\ {\rm odd\ prime}\\ l\le m}}
 l^{\,\nu_l\sum_{j\ge1}\max(0,\lfloor m/l^j\rfloor-1)},
 \qquad \nu_5=1,\quad \nu_l=3\ \ (l\ne5).
\]
Every entry of that block product is divisible by $d_m$.
In $h$ consecutive positions, for $l\ne2,5$, each of the three
linear factors of $b_k$ has at least $\lfloor h/l^j\rfloor$
multiples of $l^j$. For $c_k$ count its repeated odd progression.
At $l=5$ it suffices to use $k$ in $b_k$ and one copy of the
odd progression in $c_k$. Each term of the upper-right entry
has a prefix of $h$ factors $b_k$ followed by $m-h$ factors
$c_k$, times a weight. The bound follows by adding the two
floors. The diagonal entries use the two extreme cases.
For a dyadic block $d_{2m}/d_m^2$ is integral by the same floor
inequality. Divide by this quotient when joining two children
already divided by $d_m$. These divisions leave only $O(m)$ bits per
entry when the indices are $O(m)$ by the factorial formula for $d_m$
and the elementary bound $\log\operatorname{lcm}(1,\ldots,m)=O(m)$.
For the latter, prime powers between $k$ and $2k$, excluding $k$,
contribute their prime as a factor of $\binom{2k}{k}$, by the
factorial valuations. Summing on dyadic intervals proves the bound.
To see the claimed bit estimate explicitly, ignoring the prime two
and lowering the exponent at five cost $O(m)$ in the logarithm of
$(m!)^3$. The lcm corrections cost another $O(m)$. Before division,
each term has size at most $(C m^3)^m C m$ when $k=O(m)$, with at
most $m$ terms and $C$ a fixed positive constant. The stated estimate
follows from $\log(m!)=m\log m+O(m)$.

The implementation processes the intervals in increasing order.
It appends the next segment to the previous product and may reduce
the accumulated entries modulo the product of primes still to be
tested. Later interval moduli divide this product. All exact
divisions occur within the new segments, before the append, and
their prime factors are at most the segment length. This is smaller
than the least remaining prime, so division does not affect the gcd.

\subsection{A limitation on direct telescoping}\label{sec:polebound}

One possible route to global uniqueness would be an elementary
antidifference for the common summand, leaving only its endpoints
to test. The degree required by this approach must grow with the
prime. Fix $e$ and put
\[
 b(T)=8T(5T-e)(5T+e),\qquad c(T)=6075(2T+1)^3,\qquad
 w(T)=139-8e+220T .
\]
These are the three polynomials of Section~\ref{sec:binary}.
Write $t_j$ for the unweighted summand of $R_e$, so that
$t_0=1$ and $t_{j+1}/t_j=b(j+1)/c(j+1)$.

\begin{proposition}\label{polebound}
Over characteristic zero there is no rational function $P$ such
that $P(j+1)t_{j+1}-P(j)t_j=w(j)t_j$ for all $j\ge0$.
Over $\mathbb F_p$, $p\ge13$, suppose the same equation holds at
$0\le j<n_e-1$ and $P$ is regular at $0,\ldots,n_e-1$.
If $d$ is the maximum of the degrees of its reduced numerator
and denominator, then
\[
 d\ \ge\ \min\left\{\frac{n_e-5}{2},\,\frac{p-1}{2}-n_e\right\}
       \ \ge\ \frac{p-27}{10}.
\]
\end{proposition}
\begin{proof}
The $t_j$ in the stated range are nonzero. Writing $P=A/B$
gives the equation
\[
 b(T+1)P(T+1)-c(T+1)P(T)=c(T+1)w(T)
\]
at every tested index. Clearing $B(T)B(T+1)$ gives a polynomial
of degree at most $2d+4$ vanishing there. Hence it vanishes
identically in characteristic zero. In characteristic $p$ we
may assume $2d+4<n_e-1$, since otherwise we have the first
bound in the minimum. This again gives a rational identity.

Consider the finite poles over an algebraic closure. In characteristic
$p$, a complete orbit under addition of one already requires $d\ge p$.
Otherwise take a maximal consecutive string of poles
$\alpha,\alpha+1,\ldots,\alpha+m-1$. The identity at $T=\alpha-1$
forces $b(\alpha)=0$, and that at $T=\alpha+m-1$ forces
$c(\alpha+m)=0$. In characteristic zero no number among
$0,\pm e/5$ differs from $-1/2$ by an integer. In characteristic
$p$ the first pole is $0$ or $\pm n_e$, and $\alpha+m=(p-1)/2$
in the field. The smallest possible positive length is at least
$(p-1)/2-n_e$, so $d$ has the required lower bound.

It remains to exclude a polynomial $P$. The relatively prime
polynomials $b,c$ force $c(T+1)$ to divide $P(T+1)$.
Thus a nonzero $P$ must have degree at least three. The leading
coefficient on the left is that of $P$ multiplied by
$200-48600=-48400$, nonzero in the indicated characteristics
since $48400=220^2$. The degree on the left would be at least
six and the right side has degree four. The zero polynomial
cannot work either. Finally
$(p-2)/5\le n_e\le(2p+2)/5$ gives the last inequality.
\end{proof}

This obstruction is specific to a rational multiple of the
unweighted term as a primitive. It leaves open transformations to
other summands and comparisons with independent arithmetic periods.

\subsection{Higher digits for a list of cuts}\label{sec:alljets}

The gcd test treats the first digit without constructing a value
at each prime. For higher digits one can instead recover the
entire polynomial needed for the local tests, simultaneously for
different primes. We state the running time to distinguish this
finite computation from the problem of proving global uniqueness.

\begin{theorem}\label{simjets}
Let \(X\ge7\) and \(h\ge1\) be integers. Prescribe one cut
\(1\le L_p\le p\) for every prime \(7\le p\le X\), independently
in each row. All coefficients of \(F_{L_p}\bmod p^h\) can be
computed in \(\widetilde O(h^2 X)\) bit operations in total.
If this reduction is nonzero it determines the number of geometric
zeros in the closed disk, with multiplicities. At the half cut
\(h=2\) suffices to list every prime with a zero of derivative
valuation one, together with its first digit.
\end{theorem}
\begin{proof}
Put \(D=\lceil6(h+3)/5\rceil\), \(q_p=v_p((D-1)!)\). Here
\(D\) is an interpolation length. We will account for the denominators of the interpolation before using the Taylor bound.

For \(0\le n<D\) let
\[
 N=pn+L_p,\quad e=v_p(h_{L_p}(n)),\quad c=3v_p(N!).
\]
We have \(c=O(D)\), since \(N\le pD\), and \(0\le e=O(D)\).
For the latter use the integrality of \(t_b(n)\) and bound the
valuation of each numerator progression by \(v_p((10D)!)\).
Each factor in \(D_{L_p}^*(n)\) has numerator at most \(10D\)
after clearing its unit denominator. These bounds hold at seven.

Use the upper triangular step matrix of Proposition~\ref{range}
starting at index zero. Its ordered product over \(0\le i<N\)
has lower diagonal entry \(C=48600^N(N!)^3\) and upper right
entry \(T=C S_a(N)\), by induction. For each request compute these
entries modulo \(p^{c+e+h+q_p}\). Both are divisible by \(p^c\).
Divide them by this power and invert the resulting denominator.
This gives \(S_a(N)\bmod p^{e+h+q_p}\).
Subtract \(p\eps_a S_b(n+1)\), then divide by \(p^e\) and by
the unit part of \(h_{L_p}(n)\). This supplies
\(F_{L_p}(n)\bmod p^{h+q_p}\) including any nonunit pivot.

For interpolation we only need the terms of degree \(j\ge D\)
to vanish modulo \(p^h\), which follows from \(r\le3\).
For every \(j\), the \(j\)-th forward difference at zero of an
integral restricted series belongs to \(j!\Z_p\), by the
Stirling-number identity on monomials and passage to the limit.
This holds also for the discarded tail divided by \(p^h\).
Consequently division of the computed differences by \(j!\)
for \(j<D\) gives the coefficients of the truncated polynomial
in the falling factorial basis modulo \(p^h\). The extra \(q_p\)
digits suffice even if \(D\ge p\). The last coefficient of
minimum valuation gives the geometric zero count by
Section~\ref{jets} whenever the reduction is nonzero.
For the last assertion use Proposition~\ref{halfcriterion}.
If \(F_H(0)\equiv0\bmod p\) and \(F_H'(0)/p\) is a unit, the
first digit is \(-(F_H(0)/p)/(F_H'(0)/p)\bmod p\).

We give the bit estimates. Build a balanced product tree of the
step matrices up to \(DX\), and a parallel tree with the product
of all requested moduli at each endpoint as leaf, or one at
unused endpoints. The leaf numbered \(N\) receives the product
strictly before \(N\), and one extra step may be appended at the
end as a dummy. Propagate prefix products from the root, passing
the same prefix to the left child and its product with the full
left interval to the right child. Reduce modulo the child modulus
at each descent. This works for repeated prime factors because
every child modulus divides its parent. At each level exact matrix
products occupy \(O(DX\log(2DX))\) bits in total. The moduli have
total bit size \(O(D^2 X\log(2DX))\), by the estimates on \(c,e,q_p\).
The small valuations can be read by binary search for divisibility by powers of the prime, and the factorial valuation uses its floor sum. Each parent prefix and each exact interval is used a bounded number
of times per level. Fast integer operations and logarithmic depth
give the asserted cost. The short exact sequences through \(D\)
can be formed iteratively with \(O(D\log(2D))\) bits per entry.

For completeness, fast interpolation need not invert any factorial
modulo a nonunit. Put \(J=(D-1)!\). Convolve the two lists
\(F_{L_p}(i)J/i!\) and \((-1)^i J/i!\), \(0\le i<D\), using the
available integer representatives of the samples. Entry \(j\)
of the convolution is \(J^2\Delta^j F_{L_p}(0)/j!\) for those
representatives. Divide exactly by the integral factor \(J^2/j!\),
then remove the \(p\)-part of \(j!\) before unit inversion as above.
The convolution of the nonnegative and negative parts separately
is integer multiplication after spacing entries by
\(O(D\log(2DX))\) bits, enough to avoid carries. This costs
\(\widetilde O(D^2)\) per prime, suppressing logarithms in \(DX\).
To convert to powers, combine adjacent intervals of coefficients
by adding to the left polynomial the right polynomial times the
left product of \(X'-i\), where \(X'\) is the polynomial variable.
Carry the corresponding products up the same tree. Coefficients
are reduced modulo \(p^h\) throughout, so the same bound holds
by the total degree at each level. This proves the theorem.
\end{proof}

The small reference implementation \texttt{alljets.py} uses direct
differences for interpolation. With \(h=5\) it tests both rows at
each prime from seven through \(101\) and at the five cuts
\(1,(p+1)/2,p,p-1,\lceil p/3\rceil\). It compares \(2300\)
tree samples with independently formed rational sums, then tests
the power coefficients at \(2760\) arguments including two unused
points per polynomial. At the half cut the only exception has
\(F_H(0)\equiv930,\ F_H'(0)\equiv310\bmod31^2\), hence first
digit \(28\).

\subsection{Reciprocal sums at the next digit}\label{sec:reciprocal}
We can evaluate the error at a point where the unknown full-block
function drops out. This gives a rational test for its valuation
at every precision, and a second test for singular slopes.
We first describe the evaluation for all cuts with at least one
digit still to come.

Fix a row of Family 10 and a cut \(L\) with \(r<3\). Write \(D\)
for the least digit at or above \(L\), and \(\alpha\) for the
corresponding parameter. Put
\[
 m=D-L+1,\qquad x_*=-\alpha'=-(D+\alpha)/p,\qquad
 U_* = z_0^D
 \frac{\displaystyle\prod_{\gamma\in\mathcal A_a}
        \prod_{\substack{0\le i<D\\i\ne d_\gamma}}
        (p x_*+\gamma+i)}
      {\displaystyle\prod_{i=1}^{D}(p x_*+i)^3}.
\]
The three digits are distinct. All factors in \(U_*\) are units.
For any \(\alpha\in\mathcal A_a\) and integer \(m\ge1\) define
the positive rational number
\[
 Z_{a,\alpha}(m)=\sum_{k=0}^{m-1}
  \big(220(k+\alpha)-A_a\big)243^k
  \frac{(\alpha)_k^3}
       {\displaystyle\prod_{\gamma\in\mathcal A_a}(1+\alpha-\gamma)_k}.
\]
Indeed \(220\alpha>A_a\) for each permissible pair. For a fixed
row, parameter and distance \(m\), this number is independent of \(p\).

\begin{theorem}[Specialization before the next digit]\label{reciprocal}
For the \(m,\alpha,x_*\) of the given cut one has
\[
 F_L(x_*)=G(x_*)U_* Z_{a,\alpha}(m),\qquad
 v_p(F_L(x_*))=v_p(Z_{a,\alpha}(m)).
\]
In particular \(F_L(x_*)\ne0\), and \(p\mid F_L(0)\) if and only if
\(p\mid\operatorname{num}(Z_{a,\alpha}(m))\).
If \(s_L\) is the geometric zero count of Theorem~\ref{gap:zeros},
then
\[
 s_L\le 2v_p(Z_{a,\alpha}(m)).
\]
\end{theorem}
\begin{proof}
At \(X=x_*\) the first term of \eqref{stripped} is zero.
In the stripped tail every term of index \(j>D\) contains the
unremoved zero factor \(p x_*+\alpha+D\). The unweighted term
at \(D\) is \(U_*\) because all digits strictly below \(D\)
are already below \(L\). For \(j=D-k\), \(0\le k<m\), the weight is
\(A_a-220(k+\alpha)\). To move the unweighted term backwards
from \(D-i\) to \(D-i-1\), \(0\le i<k\), multiply it by
\[
 243\,\frac{(p x_*+D-i)^3}
 {\prod_{\gamma\in\mathcal A_a}(p x_*+D-i-1+\gamma)}
 =
 243\,\frac{(\alpha+i)^3}
 {\prod_{\gamma\in\mathcal A_a}(1+\alpha+i-\gamma)} .
\]
No removed factor is encountered and every denominator is a unit,
as \(L\le D-i-1<D\) contains no digit. The minus sign in
\eqref{stripped} reverses the weight. This proves the first identity,
and \(G(x_*)\equiv1\bmod p\) proves the second. The constant reduction
of \(F_L\) gives the claim about the first digit.

Put \(v=v_p(Z_{a,\alpha}(m))\). The minimum coefficient valuation
of \(F_L\) is at most \(v\), and occurs at index \(s_L\) by
Section~\ref{jets}. Hence
\[
 \wt(s_L+r)-r\le v,\qquad
 (p-2)s_L\le (p-1)v+r
\]
by Lemma~\ref{filtration}. For \(v=0\) this forces \(s_L=0\)
as \(r\le2\). For \(v\ge1\) use \(p\ge7\) and \(r\le2\)
to obtain the bound.
\end{proof}

For the half cut the two crossed parameters shift to \(b\)
and \(1/2\). The remaining digit is \(D=p(1-b)-\alpha\),
so \(x_*=b-1\) and \(m=n_e\), as in Theorem~\ref{window}.
The denominator in the reciprocal sum is
\(k!(2\alpha)_k(\alpha+1/2)_k\). The following
test distinguishes three possibilities using the two short sums
\(S_a(L)\) and \(Z_{a,\alpha}(m)\) and the rational product \(U_*\).

\begin{corollary}[Two values at the half cut]\label{recipslope}
Suppose \(p\ge11\) and \(p\mid F_H(0)\). Define residues
\[
 c_1=\frac{2(S_a(L)-p\eps_a A_b)}{p^3 b}\bmod p,\qquad
 w_1=\frac{U_* Z_{a,\alpha}(m)}p\bmod p .
\]
Then
\[
 F_H(X)/p\equiv c_1+\frac{w_1-c_1}{b-1}X\pmod p.
\]
If \(w_1\ne c_1\), the unique geometric zero \(\xi\) belongs to
\(\Z_p\), and
\[
 \xi\equiv\frac{(1-b)c_1}{w_1-c_1}\pmod p,\qquad
 v_p(\xi+1-b)=v_p(Z_{a,\alpha}(m))-1 .
\]
If \(w_1=c_1\ne0\), there is no geometric zero. If \(w_1=c_1=0\),
the entire series is divisible by \(p^2\). Thus a zero with
derivative divisible by \(p^2\), including any multiple zero,
requires both
\[
 p^4\mid S_a(L)-p\eps_a A_b,\qquad
 p^2\mid\operatorname{num}(Z_{a,\alpha}(m)).
\]
\end{corollary}
\begin{proof}
The reduction of \(F_H/p\) is affine by \eqref{cutformula}. Its
values at zero and \(b-1\) are \(c_1,w_1\) by Theorem~\ref{reciprocal}
and \(G(b-1)\equiv1\bmod p\). The two nodes are distinct modulo \(p\).
A nonconstant reduction has a unique simple lift by \eqref{rootvalue}
and geometric degree one by Section~\ref{jets}. Evaluating
\eqref{rootvalue} at \(b-1\) gives the distance formula. Both
constant cases follow coefficientwise.
\end{proof}

At \(p=31,\ a=3/10\) one has \(D=21,\ \alpha=7/10,\ m=6\).
The two residues are \(30\) and \(23\), giving slope \(10\)
and first digit \(28\) of the zero. At seven the two first-digit
tests already exclude a zero. When both divisibilities in
Corollary~\ref{recipslope} hold, this test calls for higher digits.

\begin{corollary}[Cuts within a fixed distance of a digit]\label{recipband}
Uniformly in \(p\) and the row, \(s_L=O(m/\log p)\) for \(r<3\).
For real \(X\ge7\) and integer \(H\ge1\), summed over both rows,
\[
 \sum_{\substack{p\ge X\\p\ {\rm prime}}}
 \ \sum_a\ \sum_{\substack{L:\ r<3\\D-L+1\le H}} s_L
 \ \ll\ \frac{H^2}{\log X}.
\]
The bound also holds with \(s_L\) replaced by the indicator of
\(p\mid F_L(0)\).
\end{corollary}
\begin{proof}
For each fixed \(a,\alpha,m\), a common denominator of the summands is
\[
 E_m=10^{6(m-1)}\operatorname{lcm}(1,\ldots,10m)^3 .
\]
Indeed, after clearing tenths, the factorial quotient has three
progressions in its numerator and three in its denominator, all of
step ten. Each entry lies between one and \(10m\). At a prime
\(\ell\nmid10\), counts of multiples of \(\ell^j\) in any two
progressions of equal length differ by at most one. The possible
denominator thus costs at most three factors \(\ell\) for each
\(\ell^j\le10m\). At \(\ell=2,5\) each denominator progression
of length \(k\) is either prime to \(\ell\) or divisible termwise
by \(\ell\). In the latter case division by \(\ell\) gives unit
step modulo \(\ell\), so the total valuation is at most
\[
 k+\sum_{1\le j\le\lfloor\log_\ell(10m)\rfloor}(k/\ell^j+1)
 \le 2k+\lfloor\log_\ell(10m)\rfloor .
\]
This proves the claim, since the weights are integers.
Each factorial quotient is at most one in the real absolute value,
as \(1+\alpha-\gamma>\alpha\). The sum is less than
\(220m(243^m-1)/242<m243^m\). Hence
\[
 1\le\operatorname{num}(Z_{a,\alpha}(m))< E_m m243^m,\qquad
 \log\operatorname{num}(Z_{a,\alpha}(m))=O(m)
\]
by the lcm estimate of Section~\ref{sec:binary}.
For a given \(a,\alpha,m,p\) at most one cut occurs. Summing the
valuations of this single numerator over primes above or equal to
\(X\) costs at most \(O(m/\log X)\), by its prime factorization.
Apply Theorem~\ref{reciprocal} and sum over the six choices of
\((a,\alpha)\) and the distances up to \(H\).
\end{proof}

The half cut has distance of order \(p\), so this fixed-distance
estimate leaves its global uniqueness question open.
The script \texttt{reciprocal.py} checks the specialization
modulo \(p^5\) by interpolation from the original rational sums
at all \(1818\) eligible cuts in both rows for \(7\le p\le101\).
It checks \(35\) affine reductions with nonunit constant and
distinct nodes, including two with singular slope.

\subsection{Eliminating the analytic unit at the half cut}\label{sec:elimunit}
The short block already contains the slope, even without the
reciprocal sum. Combined with that sum it recovers the quadratic
reduction of the error. We give the calculation because the
cancellation is sensitive to the normalization by the two crossed
factors.

Keep \(L=(p+1)/2\), \(x_*=b-1\) and \(c=F_H(0)\). Write
\[
 F_H(X)=\sum_{j\ge0} f_j X^j,\quad
 d_0=b/2,\quad d_1=b+1/2,\quad D_L^*(X)=d_0+d_1X+X^2 .
\]
Here the \(f_j\) are coefficients of the cut error. Put
\(H_i=[X^i]H_L(X)\) for \(0\le i\le2\), using the rational
short block of Section~\ref{cuts}. Define
\begin{align*}
 l&=p\eps_a B+p^2d_1c,\qquad
 P_b=A_b d_1-Bd_0,\qquad Q_b=A_b d_0,\\
 J_H&=\frac{2H_0H_2-H_1^2-2p^2H_0 c+l^2}{2\eps_a p^3}.
\end{align*}
In particular \(H_0=S_a(L)\), and the rational number \(c\)
comes from \(H_0\) alone by Section~\ref{tree}.

\begin{theorem}[Quadratic recovery by reflection]\label{reflectjet}
For every \(p\ge7\),
\[
 J_H\equiv P_b f_1+Q_b f_2\pmod{p^3},\qquad
 f_1\equiv J_H/P_b\pmod{p^2}.
\]
For \(p\notin\{7,13,223\}\) define
\[
 g=\frac{l+p^2d_0 J_H/P_b-H_1}{H_0},\qquad
 W_*=\big(1+x_*g+x_*^2g^2/2\big)U_*Z_{a,\alpha}(m).
\]
The two unknowns \(f_1,f_2\) are determined modulo \(p^3\) by
\[
 \begin{pmatrix}P_b&Q_b\\1&x_*\end{pmatrix}
 \begin{pmatrix}f_1\\f_2\end{pmatrix}
 \equiv
 \begin{pmatrix}J_H\\ (W_*-c)/x_*\end{pmatrix}\pmod{p^3}.
\]
In particular, at the half cut and for every \(p\ge7\),
\[
 F_H\in p^3\Z_p\langle X\rangle
 \ \Longleftrightarrow\
 \begin{cases}
  S_a(L)-p\eps_a A_b\in p^5\Z_p,\\
  Z_{a,\alpha}(m)\in p^3\Z_p,\\
  J_H\in p^3\Z_p.
 \end{cases}
\]
\end{theorem}
\begin{proof}
By self-duality of the upper list and the reflection in the proof
of Theorem~\ref{dualmain}, \(G(X)G(-X)=1\).
By \eqref{jetidentity} the first three coefficients of \(G H_L\)
are
\[
 H_0=p\eps_a A_b+p^2d_0c,\qquad
 l+p^2 d_0 f_1,\qquad p^2(c+d_1 f_1+d_0 f_2).
\]
Equate the coefficients of \(X^2\) in
\((G H_L)(X)(G H_L)(-X)=H_L(X)H_L(-X)\). This gives
\[
 2H_0H_2-H_1^2
 = 2H_0p^2(c+d_1 f_1+d_0 f_2)-(l+p^2 d_0 f_1)^2 .
\]
The terms involving \(c f_1\) cancel. Dividing as in the definition
of \(J_H\) yields the exact identity
\[
 J_H=P_b f_1+Q_b f_2+\eps_a p d_0^2(c f_2-f_1^2/2).
\]
The filtration gives \(p\mid f_1,\ p^2\mid f_2\) and
\(p^3\mid f_j\) for \(j\ge3\). Also
\[
 \begin{array}{c|cc}
 b&P_b&x_*P_b-Q_b\\ \hline
 1/10&-16/5&223/100\\
 3/10&-81/5&819/100
 \end{array}
\]
so \(P_b\) is always a unit. This proves the first two congruences.

Outside the three excluded primes, \(v_p(H_0)=1\) because \(A_b\)
is a unit. Comparing linear coefficients of \(G H_L\) yields
\[
 G'(0)=\frac{l+p^2d_0 f_1-H_1}{H_0}\equiv g\pmod{p^3}.
\]
The quadratic coefficient of \(G\) equals \(G'(0)^2/2\) by
reflection, and its higher coefficients are divisible by \(p^3\)
by Section~\ref{block}. Thus \(F_H(x_*)\equiv W_*\bmod p^3\)
by Theorem~\ref{reciprocal}. As \(x_*\) and the displayed determinant
are units, this proves the matrix assertion. The divisibility
criterion follows by testing \(c,f_1,f_2\) modulo \(p^3\).
At \(7,13,223\), direct evaluation of the finite sum in
Proposition~\ref{halfcriterion} gives a nonzero first digit
in both rows. Both sides of the criterion are then false.
\end{proof}

The script \texttt{reciprocal.py} compares the first congruence
with rational samples at \(46\) half cuts through \(101\) and
both cuts at \(223\). The \(42\) nonsingular matrix systems in
that range give both coefficients modulo \(p^3\).

\begin{corollary}[The first singular level]\label{criticalhalf}
Assume \(F_H\in p^2\Z_p\langle X\rangle\) and put \(T=F_H/p^2\).
If \(\overline T\ne0\), the geometric zero count equals
\(\deg\overline T\), where \(\overline T\) is the reduction of
the recovered polynomial divided by \(p^2\). If this degree is
two, \(T'\) has a unique zero \(z\) in \(\Z_p\). Put
\(A=T''(z)/2\). Then the two geometric zeros are rational over
\(\Q_p\) precisely when
\[
 -T(z)/A\in\{u^2:u\in\Z_p\}.
\]
They coincide precisely when \(T(z)=0\).
\end{corollary}
\begin{proof}
Section~\ref{jets} proves the count. In the quadratic case \(T'\)
has a nonconstant affine reduction, so it has exactly one geometric
zero, given by contraction in \(\Z_p\). Its derivative there is a
unit. Expanding around \(z\) gives
\[
 T(z+Y)=T(z)+A Y^2(1+pR(Y)),\qquad R\in\Z_p\langle Y\rangle .
\]
For odd \(p\), the binomial series for \((1+pR)^{1/2}\) belongs
to \(1+p\Z_p\langle Y\rangle\), since \(\binom{1/2}{j}\in\Z_p\).
The map \(Y\mapsto Y(1+pR(Y))^{1/2}\) is the identity plus
\(p\) times an integral restricted series. Subtracting this latter
term from any prescribed target gives a contraction on the closed
unit disk, both over \(\Q_p\) and over \(\C_p\). Its inverse
therefore preserves rationality. The derivative is a unit everywhere,
so this substitution preserves multiplicities as well. The resulting
equation is the stated square test.
\end{proof}

This last criterion uses the exact critical value. When that value
vanishes, finite precision alone does not certify the equality.
If \(\overline T=0\), Theorem~\ref{reflectjet} detects the need
for higher digits and Theorem~\ref{rootTree} applies.

\subsection{Pairing the specializations}\label{sec:pairedspecial}
Each pending digit gives an exact value. Pairing opposite digits
removes the analytic unit from their product. In the middle this
even gives a rational value with a prescribed sign.

For any parameter \(\alpha\in\mathcal A_a\) put \(x_\alpha=-\alpha'\).
Let \(U_\alpha\) denote the product \(U_*\) in
Section~\ref{sec:reciprocal} with \(D=d_\alpha,\ x_*=x_\alpha\),
whether or not this is the next digit, and set
\(K_\alpha=G(x_\alpha)U_\alpha\). This includes \(U_\alpha=1\)
when \(d_\alpha=0\). Write \(J_0=(p-1)/2\) and let \(\lambda\)
be the parameter with \(d_\lambda<J_0\).

\begin{theorem}[Opposite digits]\label{oppositedigits}
For every \(L\le d_\alpha\) one has
\[
 F_L(x_\alpha)
 =K_\alpha Z_{a,\alpha}(d_\alpha-L+1)
  \prod_{\substack{\gamma\in\mathcal A_a\\ L\le d_\gamma<d_\alpha}}
   p(\gamma'-\alpha').
\]
All these values are nonzero. The three units satisfy
\[
 K_aK_{1-a}=\frac{1}{2(1/2-a)^2},
 \qquad K_{1/2}=-\frac{\leg{-3}}{1/2-\lambda}.
\]
In particular \(F_L(-1/2)\in\Q^\times\) for every \(1\le L\le J_0\).
\end{theorem}
\begin{proof}
Repeat the reversal in Theorem~\ref{reciprocal} at \(D=d_\alpha\).
At term \(D\), each earlier digit at or above \(L\) now contributes
its unstripped factor \(p x_\alpha+\gamma+d_\gamma\).
The backward ratios are taken in \(\Q_p\). Their denominators
are nonzero since \(1+\alpha+i-\gamma>0\) for \(i\ge0\).
This proves the formula even when these denominators are nonunits.
The shifted parameters are distinct and the reciprocal sums positive.

Put \(D'=p-1-D=d_{1-\alpha}\) and \(x=x_\alpha\), so that
\(x_{1-\alpha}=-1-x\). Reflection and translation give
\[
 G(x)G(-1-x)=\frac{1}{qQ(x)},\qquad q=z_0^{p-1},
\]
where \(Q\) is the unit quotient of Section~\ref{block}.
To multiply \(U_\alpha U_{1-\alpha}\), change the numerator
indices of the second product by \(i\mapsto p-1-i\) and
\(\gamma\mapsto1-\gamma\), and the denominator indices by
\(i\mapsto p-i\). Every factor changes sign. In both products
the reflected indices now run from \(D+1\) to \(p-1\).
Each missing digit maps to the corresponding missing digit.
Relative to \(3D'\) denominator factors, the second numerator
omits \(r'=\#\{\gamma:d_\gamma<D'\}\) factors. The remaining
sign is \((-1)^{r'}\). In comparison with \(Q(x)\), the two
numerators together still omit precisely the factors at index \(D\)
for \(\gamma\ne\alpha\), while the denominators are complete.
The powers of \(z_0\) multiply to \(q\). Therefore
\[
 K_\alpha K_{1-\alpha}
 = \frac{(-1)^{r'}}{\displaystyle\prod_{\gamma\ne\alpha}(\gamma-\alpha)} .
\]
For the outer digits \(r'\) is even. For the central digit it is
one, and \(K_{1/2}^2=(1/2-a)^{-2}\).

To fix its sign put \(d=d_\lambda\). Modulo \(p\) the upper
digits are \(d,J_0,p-1-d\). The corresponding three numerator
products at the middle digit reduce respectively to
\[
 (-1)^d d!(J_0-1-d)!,\qquad (-1)^{J_0}J_0!,\qquad
 (J_0+d)!/d! .
\]
As \(G(-1/2)\equiv1\bmod p\), it follows that
\[
 K_{1/2}\equiv
 z_0^{J_0}(-1)^{J_0+d}\frac{(J_0-1-d)!(J_0+d)!}{(J_0!)^2}
 \equiv -\frac{\leg{-3}}{1/2-\lambda}\pmod p .
\]
Indeed Wilson's theorem gives
\((J_0-1-d)!(J_0+d+1)!\equiv(-1)^{J_0-d}\)
and \((J_0!)^2\equiv(-1)^{J_0+1}\).
Here \(J_0+d+1\equiv1/2-\lambda\) and
\((-z_0)^{J_0}\equiv\leg{-3}\). The two square roots are distinct
modulo \(p\), which proves the exact sign.
\end{proof}

At the half cut this removes the product extending beyond the
midpoint from Theorem~\ref{reflectjet}. Indeed
\(\lambda'=b\) and \(\alpha=1-\lambda\). In that theorem one may
replace \(W_*\) modulo \(p^3\) by
\[
 \frac{Z_{a,\alpha}(m)}
 {2(1/2-a)^2 U_\lambda(1-bg+b^2g^2/2)}.
\]
This follows by replacing \(K_\alpha\) by the inverse of
\(2(1/2-a)^2K_\lambda\) and using the expansion of \(G(-b)\).
Now the short block uses \(L\) terms, the product \(U_\lambda\)
has length \(d_\lambda\), and the reciprocal sum has
\(m=J_0-d_\lambda\) terms. Thus the entire quadratic recovery
uses only indices below \(L\).

There is also a uniform recovery, including the three excluded
primes. Put
\[
 M(X)=z_0^{J_0}
 \frac{\displaystyle\prod_{\gamma\in\mathcal A_a}
        \prod_{\substack{0\le i<J_0\\i\ne d_\gamma}}(pX+\gamma+i)}
      {\displaystyle\prod_{i=1}^{J_0}(pX+i)^3}.
\]
\begin{corollary}[Three products of length \(J_0\)]\label{threeproducts}
For \(p\ge7\), put
\begin{align*}
 u&=-\frac{\leg{-3}}{(1/2-\lambda)M(-1/2)},&
 v&=-M(0)M(-1)(J_0+a)(J_0+1-a),\\
 g_0&=\frac{8(u^{-1}-u)-(v-v^{-1})}{6}.
\end{align*}
Then \(g_0\equiv G'(0)\bmod p^5\). In the notation of
Theorem~\ref{reflectjet}, both rows satisfy
\begin{align*}
 p^2d_0 f_1&\equiv H_1+g_0H_0-l\pmod{p^5},\\
 p^2d_0 f_2&\equiv H_2+g_0H_1+g_0^2H_0/2-p^2(c+d_1 f_1)\pmod{p^5}.
\end{align*}
\end{corollary}
\begin{proof}
The central sign gives \(u=G(-1/2)\). Pairing the two halves in
the proof of Theorem~\ref{oppositedigits} at a variable \(X\)
gives
\[
 qQ(X)=-M(X)M(-1-X)(pX+J_0+a)(pX+J_0+1-a).
\]
The two linear factors are the missing middle factors. Hence
\(v=G(1)\). By reflection, \(u^{-1}=G(1/2)\) and \(v^{-1}=G(-1)\).
The odd part \(O(X)=(G(X)-G(-X))/2\) is congruent to
\(G'(0)X+([X^3]G)X^3\bmod p^5\) since \(\wt(5)=5\).
Consequently \((8O(1/2)-O(1))/3\) cancels the cubic term.
This gives \(g_0\), and comparison of the first two positive
degrees in \eqref{jetidentity} proves both formulas since \(d_0\)
is a unit. Higher degrees of \(F_H\) vanish modulo \(p^3\).
\end{proof}

The additional tests in \texttt{reciprocal.py} verify \(1566\)
specializations at later digits for primes through \(101\) and
\(310\) more at \(223\), all modulo \(p^5\). At all \(48\) half
cuts they verify the paired units, the central sign and both
recovered coefficients, including the three primes omitted from
the matrix inversion.

\section{Examples and limits of the assertions}\label{examples}
The following table gives the three coefficients of $F_L(X)\bmod p^3$ in increasing order. It includes an example where a nonunit pivot occurs and one where a nonunit constant does not give a root.
\begin{center}
\begin{tabular}{rrrrrrrl}
\toprule
$p$&$a$&$L$&$r$&$[1]$&$[X]$&$[X^2]$&Zero in $\Z_p$\\
\midrule
7&$1/10$&7&3&228&112&49&none\\
7&$3/10$&2&1&273&84&49&$2\bmod 7$\\
11&$3/10$&9&3&792&1232&1089&$8\bmod 11$\\
13&$1/10$&1&0&1937&169&2028&none\\
31&$3/10$&16&2&15345&23374&12493&$28\bmod 31$\\
\bottomrule
\end{tabular}
\end{center}
The rows follow from Proposition~\ref{jetprop}, or by interpolating $n=0,1,2$ modulo $p^3$ using \eqref{cutformula}. For example, at 13 the quotient divided by 13 is $6\bmod13$ everywhere. At 11 the corresponding reduction is $6+2X$. At 31 we recover $30+10X$ for $F_{16}/31$. Thus the unique root has $\xi\equiv28\bmod31$. The original length parameter $m=n+1$ is one larger. For every $j\ge1$ exactly one class of $n\bmod31^j$ gives excess at least $j+1$. In particular $\xi\equiv772\bmod961$.

For a concrete use of Corollary~\ref{choose}, at this same triple take $Y=1$ and $\Lambda(X)=X^3-11X-30\bmod31$, with zero prescriptions elsewhere, or any other compatible choices. After cancellation and division by 31 the reduced equation is $X^3-X$. The deformed error has three simple roots reducing to $0,1,-1$. The original error has only one. Thus any interpretation of the variation as an intrinsic prediction would require additional constraints on the weights.

A longer calculation for the original error gives the digits of $\xi\bmod31^{48}$ in base 31, least significant first,
\[
\begin{array}{rrrrrrrrrrrrrrrr}
28&24&8&12&0&20&1&4&14&18&24&28&22&27&3&29\\
6&6&8&23&26&26&7&25&2&10&23&3&0&21&23&24\\
12&25&14&24&20&14&3&1&17&10&27&11&28&14&18&19 .
\end{array}
\]
For the precision certificate use
\begin{equation}\label{difference}
 v_p(\Delta^j F_L(c_0))\ge v_p(j!)+\wt(j+r)-r,\qquad c_0\in\Z_p .
\end{equation}
Translate by $c_0$, then apply $\Delta^j$ at zero. Monomials of lower degree vanish, and every remaining image is a multiple of $j!$ by the falling-factorial expansion. For $p=31$, $r=2$, $j\ge51$ the bound exceeds or equals $49$. Consequently $51$ consecutive samples from $c_0=0$ determine all values modulo $31^{49}$ by Newton interpolation, since binomial polynomials are integer-valued on $\Z_{31}$. The same argument with $c_0=5$ gives a second window. Starting at zero, a lift from $x\bmod31^j$ to $x+31^j t$ requires $t\equiv-(F_{16}(x)/31^{j+1})/10\bmod31$, by \eqref{rootvalue} and the Lipschitz remainder. This certifies the reported digits. The first 24 are checked separately in Proposition~\ref{range}.

\subsection{Finite checks and scope}
For primes $11\le p\le97$, both rows and every $1\le L\le p$, all $43\,806$ inequalities \eqref{difference} at $c_0=0$, $0\le j\le20$, hold. In $184$ instances the tested bound improves on the rounded estimate with $\lceil\beta_0(j+r)\rceil$ in place of $\wt(j+r)$, with equality at the stronger bound in $137$. All nonunit constants in this range have valuation one.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$r$ & Cuts & $p\mid c$ & One simple zero & $p\mid c$, no zero\\
\midrule
0&396&7&6&1\\
1&626&11&10&1\\
2&626&14&14&0\\
3&438&11&11&0\\
\midrule
Total&2086&43&41&2\\
\bottomrule
\end{tabular}
\end{center}
At $p=7$ there are 14 further cuts, with 322 tests through $j=22$. Only $(a,L)=(3/10,2)$ has a nonunit constant. Independently the one-block quadratic calculation was compared with direct rational sums for $0\le n\le5$ on all 2100 cuts, giving 12600 agreements. These checks do not establish any infinite-prime classification. The occurrence of multiple geometric zeros, the distribution of exceptional primes and a natural hypergeometric deformation with constrained coefficients remain separate questions. The arbitrary-rank cut result does not assert a CM sign for other systems or remove the unit condition of \cite{bounds} in general.

\subsection{A finite classification for the half cut}\label{finite}
Here $L=(p+1)/2$, $d=10a$, and $F=F_H$. We repeated the two original independent tests for $p\le10^6$ and extended the short test to $6\cdot10^6$.
\begin{proposition}[Computer-assisted finite check]\label{range}
For $7\le p\le6\cdot10^6$ prime, among both rows the sole pair admitting a
zero at $Y=0$ is $(p,a)=(31,3/10)$. Its unique zero in the variable
$n=m-1$ satisfies
\[
 \xi\equiv505411359866584149023808495246072929\pmod{31^{24}} .
\]
\end{proposition}
\begin{proof}
For this proof take $D,B_i,C_i,H_{a,p}$ as in Section~\ref{tree}. The original range $7<p\le10^6$ contains $78494$ primes, giving $156988$ pairs.
The sieve and backward recurrence in \texttt{tail9.cpp} evaluate
$H_{a,p}$ by starting with $A_a+220D$ and replacing the running value
$V$ by $A_a+220i+(B_i/C_i)V$ down to $i=L$, keeping a common
denominator. All denominators are units. Independently,
\texttt{direct9.cpp} generates primes by trial division and evaluates
the original first half difference modulo $p^3$. Start with
$T=1$, $S=A_a-p\eps_a A_b$. For $0\le i<L-1$ replace
\[
 T\gets B_i T,\qquad S\gets C_i S+(A_a+220(i+1))T
\]
using the new $T$. Thus $S$ is the difference multiplied by the unit
$\prod_{i=0}^{L-2}C_i$. Both enumerations return only the indicated
pair. The first uses reduced products below $10^{15}$.
The second uses Montgomery multiplication with radix $2^{64}$,
odd modulus below $10^{18}$ and unsigned 128-bit intermediates.
The reduction numerator is less than $2^{128}$ since it is below
$10^{36}+2^{64}10^{18}$. Addition of reduced residues fits in 64 bits.
The slope check in Section~\ref{examples} proves existence and uniqueness.

For the enlarged range \texttt{backward\_cpu.cpp} separately sieves the integers from 11 through $2\cdot10^6$, obtaining $148929$ primes and $297858$ pairs. It evaluates the denominator-cleared $H_{a,p}$ by the same backwards recurrence, deriving the two exceptional digits by inversion of 10. To reduce an unsigned integer $x<2^{64}$ it subtracts $p\lfloor x\lfloor(2^{64}-1)/p\rfloor/2^{64}\rfloor$ and subtracts $p$ once more if needed. The reciprocal estimate underestimates $1/p$ by at most $2^{-64}$, so this is exact. Prior to each reduction the largest product is bounded by $48600(2\cdot10^6)^2+500(2\cdot10^6)^2<2^{64}$, and the high half uses an unsigned 128-bit product. Again only the same pair occurs. At 7 the two residues $H_{a,7}$ are nonzero by direct summation or the exact 14-cut computation. Proposition~\ref{halfcriterion} rules out even singular zeros for every other pair.

For $11\le p\le6\cdot10^6$ we used two ordered product
calculations in \texttt{segments.cu}. The interval $[L,D)$ is
partitioned successively at $L+\lfloor (D-L)j/128\rfloor$,
$0\le j\le128$. The matrix for step $i$ is
\[
 \begin{pmatrix}B_i&C_i(A_a+220i)\\0&C_i\end{pmatrix}.
\]
Their increasing product applied to $(A_a+220D,1)^{\mathsf T}$
has first coordinate $H_{a,p}\prod_{i=L}^{D-1} C_i$. One computation
appends factors on the right, the other prepends them in descending
order. Both combine the consecutive partial products by the same
ordered binary tree. In particular the empty segment contributes
the identity. With reduction after the first two factors of $B_i$
and after $(i+1)^2$ in $C_i$, all unsigned intermediates are below
$50000(6\cdot10^6)^2<2^{64}$. The prime list agreed entry by entry
with the ordinary sieve of Eratosthenes. The two evaluations gave
the same $825690$ residues at $412845$ primes. Their first $297858$
residues, taken over the two rows through two million, reproduce the
CPU checksum for that range, and a separate forward CPU calculation checked
both residues at 81 indices spaced across the whole prime list.
The sole zero was again the second row at 31. Thus the half-cut
claim extends to the stated range. There is no claim about higher
primes from this enumeration.

Use the polynomials $P_h$ of Theorem~\ref{rootTree}. At $h=25$ use the larger rounded cutoff $26$ of Section~\ref{tree}. The script \texttt{root9.py} uses
$F(0),\ldots,F(25)$ modulo $31^{25}$, reducing exact rational
quotients after cancellation. Starting at $x_0=0$, take
\[
 d_j\equiv-10^{-1}P_{25}(x_j)/31^{j+1}\pmod{31},\qquad
 x_{j+1}=x_j+31^j d_j,\qquad 0\le j<24,
\]
with least nonnegative digits. The division is of an integer residue,
and the affine expansion gives the update even for $j=0$.
In increasing order of the powers of $31$ the digits are
\[
\begin{array}{c|rrrrrrrrrrrr}
 j=0,\ldots,11&28&24&8&12&0&20&1&4&14&18&24&28\\
 j=12,\ldots,23&22&27&3&29&6&6&8&23&26&26&7&25 .
\end{array}
\]
As $v_{31}(F(x))=1+v_{31}(x-\xi)$, the last congruence modulo
$31^{25}$ certifies exactly the stated precision for $\xi$.
The script \texttt{lagrange9.py} uses explicit binomial products and
the shifted nodes $1,\ldots,26$. All pairwise differences are units.
It checks all 31 choices at every step and agrees on all 24 digits.
Direct unit-part summation in \texttt{rootcheck9.cpp} gives
$v_{31}(F(8460))=4$ and $v_{31}(F(365952))=6$.
\end{proof}

\subsection{Simultaneous independent test through forty-eight million}
\begin{proposition}[Computer-assisted interval test]\label{windowrange}
Among both rows and all primes $7\le p\le48\,000\,000$, the only
first-digit exception at the half cut is $(a,p)=(3/10,31)$.
It is also the only pair admitting a zero of $F_H$ on the closed
unit disk in $\C_p$, and this zero is simple and belongs to $\Z_p$.
\end{proposition}
\begin{proof}
For each $e$ independently the code \texttt{window.cpp} uses
the descending endpoints of Section~\ref{sec:binary} starting at
$48\,000\,000$, records the intervals in reverse order, and then
computes the gcds of Theorem~\ref{window}. A sieve of Eratosthenes
provides the primes of each interval. No summand of the original
test indexed by $L,\ldots,D$ is used. For each successive segment
of the new product take the longest initial block of power-of-two
length, then repeat on what remains. On each block of length at
most $32$ the program uses the integer recurrence for the three
entries directly and divides by $d_m$ at the end. Higher nodes
multiply their two children and divide by $d_{2m}/d_m^2$ when
the children have length $m$. Each division is checked for
exactness. The resulting blocks are multiplied onto the previous
prefix. The program also checks that the denominator in each
interval is coprime to the interval modulus. Integer products use
GMP. The auxiliary signed 64-bit operations are on indices, small
individual factors and powers for the floor sums. In particular,
the final power tested in such a sum is at most $(48\,000\,000)^2$,
and all cubic coefficient products are formed in multiple precision.

There are \(71\) intervals for each row and \(2\,888\,141\) primes
starting at seven. The outcomes for the \(5\,776\,282\) pairs are
\[
\begin{array}{c|r|r|c}
 e & \text{gcd equal to one} & \text{other gcds}
 & (M,u,v,\text{gcd})\text{ when nontrivial}\\ \hline
 1&70&1&(15,30,38,31)\\
 2&71&0&\text{none}
\end{array}
\]
The largest common length is \(19\,200\,000\).
A separate run starting at \(24\,000\,000\) uses \(68\) intervals
per row. It tests \(1\,507\,119\) primes with largest length
\(9\,600\,000\). In this partition the sole nontrivial gcd is
again \(31\) in row \(e=1\), now on \((28,36]\) with \(M=14\).
Thus different rational prefixes recover the same exception.
Theorem~\ref{window}
therefore proves the first assertion. A nonexceptional pair has
unit constant and $p$-divisible higher coefficients. At the
exception, the linear coefficient has valuation one, while the
higher coefficients have valuations at least two. The contraction
in Section~\ref{jets} works on the entire closed disk of $\C_p$
and maps $\Z_p$ to itself. This also proves that the zero in
Proposition~\ref{range} exhausts the geometric zeros there.
\end{proof}

The program \texttt{window\_checks.py} independently reconstructs
the coverage of the recorded intervals with a second sieve.
It checks the factorial identity at all lower endpoints from
two to $300$ and every permitted upper endpoint through $3u/2$.
It compares the affine recurrence with $400$ direct exact
polynomial evaluations including the first two shifted moments.
For both rows through $4000$ it compares the original backward
test to $C(n_e)/3$ in $1094$ instances, and to $3276$ prefixes
at the first, middle and last admissible lengths, counting a
coincident length once. The recorded lists of gcds require the
integer products for full replication. None of these computations
bounds a possible next exceptional prime.

\paragraph{An independent test of the same zero set.}
For \(11\le p\le24\,000\,000\) we recomputed the original
half-cut test on a GPU, with a third traversal in
\texttt{differences.cu}. In each prime the two rows are evaluated
in succession. Use \(256\) subintervals in the ordered product of
Proposition~\ref{range}, with endpoints
\(L+\lfloor(D-L)i/256\rfloor\), \(0\le i\le256\).
Inside a nonempty subinterval \([l,h)\) put \(b=c=1,t=0\).
For \(i=h-1,\ldots,l\) replace, in this order,
\[
 c\gets C_i c,\qquad t\gets B_i t+(A_a+220i)c,\qquad b\gets B_i b .
\]
Thus \((b,t,c)\) are the three entries of the product after
prepending the step at \(i\). An empty subinterval has the initial
triple. Pairwise joins multiply consecutive triangular matrices,
keeping their order. The answer is \(t+b(A_a+220D)\), including
when \(D=L\). Both \(B_i,C_i\) are cubics. Their values at
\(h-1,\ldots,h-4\) give the first value and the first three
descending differences. Add the next difference successively to
each of orders zero, one and two after each use. The third
difference is constant, so this reproduces the two cubics exactly.

For clarity, products in the loop use residues scaled by
\(R=2^{32}\). Starting at \(v=1\), five iterations
\(v\gets v(2-pv)\bmod R\) square the error \(1-pv\) each time,
so \(v=p^{-1}\bmod R\).
For residues \(a,b<p\), set \(m=-abv\bmod R\), \(0\le m<R\).
Then \((ab+mp)/R\) is integral, congruent to \(ab/R\bmod p\)
and below \(2p\). Add the high words of the two products and
the carry \([m\ne0]\), then subtract \(p\) if necessary.
The carry follows because the low words sum to zero modulo \(R\)
and \(p\) is odd. Initial values use unsigned 64-bit products
with modular reduction before the third factor. The largest
two linear factors of \(B_i\) are bounded by \(10p+10\) and
\(48600(i+1)\) is reduced separately in \(C_i\). All such products,
the initial scaled residues and the linear weights fit in 64 bits.

An independent sieve checked all four prime lists entry by entry.
In successive intervals ending at \(6,12,18,24\) million, the
counts were \(412845,375211,363307,355755\). The first interval
reproduced both earlier traversals. The complete calculation
returned one zero in \(3\,014\,236\) entries, in the second
parameter \(3/10\) at \(31\). Here the GPU orders the parameters
as \(1/10,3/10\). The forward integer recurrence in
\texttt{probes24.cpp} also checked both entries at \(85\)
primes, including \(31\). The interval gcds test the complete
zero set independently, without using any of the GPU residues.

\subsection{Extension by four overlapping product windows}
\begin{corollary}\label{cor:range100}
Both conclusions of Proposition~\ref{windowrange} hold through
$10^8$. In particular, there is exactly one exceptional pair
among $11\,522\,904$ prime and row pairs.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{window} to four more windows, using the
indicated common prefix length $M$ for each row. The two rightmost
columns are the gcds with the product of the primes in $(u,v]$.
\[
\begin{array}{r|rr|r|cc}
 M&u&v&\pi(v)-\pi(u)&e=1&e=2\\ \hline
 20480000&40960000&51200000&580247&1&1\\
 25600000&51200000&64000000&716374&1&1\\
 32000000&64000000&80000000&884296&1&1\\
 40000000&80000000&100000000&1092073&1&1
\end{array}
\]
Here $\pi(x)$ counts primes through $x$. In all four cases $u=2M$
and $v=5M/2$. The program \texttt{parallel.cpp} uses the same
exact integer operations as in Proposition~\ref{windowrange},
computing disjoint subproducts in parallel before combining them
in their original order. The corresponding upper bound on the
powers in the floor sums is now $10^{16}<2^{63}$. At each stage
the denominator is checked to be a unit at every prime in the
window by taking its gcd with the prime product. The first
window overlaps the earlier interval in $399679$ primes, so
the union contains $5761452$ primes per row. Thus every added
pair has nonzero first digit. The coefficient bounds then
exclude a zero anywhere in the closed disk for every such pair.
The earlier exceptional pair is unchanged.
\end{proof}

\subsection{Open questions at the half cut}\label{openhalf}
For \(a\in\{1/10,3/10\}\) and a prime \(p\ge7\), put
\(L=(p+1)/2\) and let \(F_H\) be the normalized error at that cut.
Call \((a,p)\) exceptional at the first digit if \(p\mid F_H(0)\).
Corollary~\ref{cor:range100} finds precisely \((3/10,31)\)
through \(10^8\). Can one exclude every further prime on the
two affine lines in \eqref{eq:twoquadratic}? The coefficients
depend on the digit and hence on the prime.
By Theorem~\ref{window} this is equivalent to asking whether every
remaining interval in the covering sequence of Section~\ref{sec:windows}
has gcd one in both rows.

There is a second question even if another first-digit exception
exists. Is the zero at \(31\) the only geometric zero at the half
cut, over all primes and both rows? For an additional exception,
Proposition~\ref{halfcriterion} tests whether a simple zero with
derivative of valuation one lies in \(\mathbb Z_p\).
When that slope test is singular, Corollary~\ref{threeproducts}
gives the complete quadratic test and Corollary~\ref{criticalhalf}
handles a nonzero quadratic reduction with a repeated root.
The zero count of Section~\ref{jets} and the lifting tests of
Theorem~\ref{rootTree} distinguish roots in the closed disk over
\(\mathbb C_p\) from those defined over \(\mathbb Q_p\).

\section{The golden ratio in the two unit factors}\label{sec:goldunit}
The two unit factors recover the logarithm of the fundamental
unit and a cubic period at the algebraic period ratios of
\cite{periods}. The unit factors depend only on the parameter
lists. Their identification with values at the marked point
$z_0$ uses the real period calculation of that paper.

Write $U_-,U_+$ for the functions denoted by $U$ in
Section~\ref{block}, with $a=1/10,3/10$, respectively. They are
distinct from the partial sums of Section~\ref{branch}. Put
\[
 D(X)=\log_p(U_-(X)/U_+(X)),\qquad
 R(X)=\log_p(U_-(X)U_+(X)).
\]
All logarithms are Iwasawa logarithms. For a nontrivial root of
unity $q$ of order prime to $p$, write
\[
 \mu_q(b+P\Z_p)=\frac{q^b}{1-q^P},\qquad
 0\le b<P=p^l,\qquad
 L_j(q)=\int_{\Z_p^\times}x^{-j}\,d\mu_q(x).
\]
These are bounded measures in an unramified extension, since the
denominators are units and summing over the $p$ children restores
the parent. Choose a primitive fifth root $\zeta$ and put
\[
 s=\zeta+\zeta^{-1},\quad r=1+2s,\quad
 \varphi=1+s,\quad \eta=\leg5,\quad \psi(n)=\left(\frac n5\right).
\]
Thus $r^2=5$, $\varphi^2=1+\varphi$ and $s=1/\varphi$.
For $j\ge1$ and for odd $j\ge3$, respectively, define
\[
 L_j=\frac1r\sum_{a=1}^4\psi(a)L_j(\zeta^a),\qquad
 Z_j=\frac{L_j(-1)}{2^{1-j}-1}.
\]
The first expression is independent of the choice of primitive root
because its numerator transforms like $r$. These definitions fix the
Euler factors without a convention about naming weight branches.

\subsection{The character calculation}
The logarithmic method of \cite[Theorems 5.2 and 6.1]{recover}
computes normalized character differences and sums of complete
orbits. Here the two complementary pairs have imprimitive modulus
ten, and there is an extra shared parameter $1/2$. We give a direct
measure proof retaining the uncentred linear term.

\begin{theorem}\label{thm:measure}
Both logarithms are odd. For every prime $p\ge7$, we have
$[X]R=-(p-1)\log_p(2^{12}5^5)$ and
\begin{align}
 [X]D&=-6r(p-\eta)\log_p\varphi,\label{eq:firstgold}\\
 [X^j]D&=-\frac{(10^j+5^j)p^j}{j}\,L_j
      &&(j\ge1\text{ odd}),\label{eq:diffgold}\\
 [X^j]R&=-\frac{(10^j-5^j+2^j-7)p^j}{j}\,Z_j
      &&(j\ge3\text{ odd}).\label{eq:sumgold}
\end{align}
In particular the two cubic coefficients divided by $p^3$ are
$-375 L_3$ and $-292 Z_3$, respectively.
\end{theorem}
\begin{proof}
For any periodic function $w$ of period $d$ prime to $p$, with
values in a finite extension and mean zero, write
$w(n)=\sum_{q^d=1,\ q\ne1}c_q q^n$ by finite Fourier inversion.
Suppose a locally analytic $B$ satisfies
\[
 B(n)=\sum_{1\le k\le dpn,\ p\nmid k}w(k)\log_p k
 \quad(n=0,1,\ldots).
\]
Then for $X\in\Z_p$
\begin{equation}\label{eq:characterder}
 B'(X)=-dp\sum_q c_q\int_{\Z_p^\times}\frac{d\mu_q(x)}{x+dpX}.
\end{equation}
Indeed take $X=n$ and difference step $P/p$, $P=p^l$. Divide
the new terms into $k=dpn+b+iP$, $1\le b<P$, $p\nmid b$,
$0\le i<d$. Put $u=q^P$. The constant in the expansion of the
logarithm cancels since $\sum_i u^i=0$. Its linear term uses
$\sum_i i u^i=-d/(1-u)$. The remaining terms have valuation
at least $2l$ before summation, up to a fixed loss for the
coefficients $c_q$. Dividing by $P/p$ makes the error tend to zero.
Continuity of both derivatives and density give the formula
on $\Z_p$. When $B$ is a restricted series, as in our two
applications, uniqueness of power series extends the identity
to the closed geometric disk.

In the quotient of the two hypergeometric units the shared factors
cancel. On clearing tenths the remaining numerators have residues
$1,9$ with sign $+$, and $3,7$ with sign $-$ modulo ten.
Every complete period of $10p$ has total weight zero after the
multiples of $p$ are removed. Thus the factors of ten cancel and
$D$ is the function $B$ for $w(k)=\psi(k)\mathbf1_{2\nmid k}$.
The measure attached to $\psi$ is
$\nu=r^{-1}\sum_a\psi(a)\mu_{\zeta^a}$ by the quadratic Gauss
sum $\sum_a\psi(a)\zeta^a=r$. The measure attached to $w$ is
$\nu+[2]_*\nu$, with $[2](x)=2x$. To verify this, the generating
function of the weights for $k\ge0$ is the sum of the generating
functions for $\psi$ at $t$ and $t^2$, since $\psi(2)=-1$.
For a term $q^k$ the generating function is $1/(1-qt)$.
Taking the terms of index $b\bmod P$ and evaluating at $t=1$
gives exactly the mass above. Replacing $t$ by $t^2$ pushes
these masses forward by two. This proves the measure assertion.
Expanding \eqref{eq:characterder} gives \eqref{eq:diffgold}.
Reflection of each unit residue sends $\mu_q$ to $-\mu_{q^{-1}}$,
so the even powers disappear.

For the product, put $V(n)=\sum_{1\le k\le pn,\ p\nmid k}\log_p k$.
It has an analytic interpolation. In fact its first finite
difference is the sum of $\log_p(pX+i)$ for $1\le i<p$.
For degree $j\ge1$ its coefficient has valuation at least
$j-v_p(j)$. The $k$th difference of this series at zero has
valuation at least $v_p(k!)+\min_{j\ge k}(j-v_p(j))$ for
$k\ge1$, by the Stirling number expansion. Hence the Newton
series for $V$, with these differences multiplying
$\binom X{k+1}$, converges on a disk larger than one.
Clearing denominators gives
\[
 R(X)=V(10X)-V(5X)+V(2X)-7V(X)
       -(p-1)X\log_p(2^{12}5^5).
\]
There are all five odd tenths and one further half, with six
factorials below. Removing even indices contributes
$-6(p-1)X\log_p 2$. The five tenths and one half contribute
$-(p-1)X(5\log_p 10+\log_p 2)$.
The linear terms of the four $V$ expressions cancel.
The difference $V(2X)-2V(X)$ is
the log sum over odd indices minus that over even indices,
up to the linear contribution from $\log_p 2$.
Use \eqref{eq:characterder} with $d=2$, $w(k)=-(-1)^k$.
For odd $j\ge3$ this yields
$(2^j-2)[X^j]V=(2p)^jL_j(-1)/j$.
This gives \eqref{eq:sumgold}. The even coefficients vanish
by reflection, as do both constant terms.

For $j=1$ use $L_1(q)=-\log_p(1-q)+p^{-1}\log_p(1-q^p)$.
Indeed the measure sums extend to $|q|\le1$, $|1-q|=1$ by the
same refinement argument, uniformly since inversion on the units
is Lipschitz. The logarithmic expression is $p^{-1}$ times
the logarithm of the principal unit $(1-q^p)/(1-q)^p$.
On $|q|<1$ both equal the power series omitting multiples of $p$,
so rigid uniqueness gives the formula. The product
$(1-\zeta)(1-\zeta^{-1})/((1-\zeta^2)(1-\zeta^{-2}))$
is $\varphi^{-2}$. Hence $L_1=2(1-\eta/p)\log_p\varphi/r$.
Substitution gives \eqref{eq:firstgold}.
\end{proof}

\subsection{The cubic coefficient as a period of the marked fibre}
Choose the embedding with $r=\sqrt5>0$ for real comparisons and
a compatible embedding at $p$. For the real period ratios of
\cite[Section 10, golden-ratio computation]{periods} at $t_0=11\sqrt6/27$,
put
\[
 w_1=\frac{g_-^2}{g_-^2+g_+^2}=\frac{5-r}{10}=\frac{s}{r},
 \qquad w_2=3w_1-1=-\frac{s^2}{r}.
\]
These are algebraic arguments. In particular the formula below
does not involve embedding a transcendental period into a local field.
Use the Coleman polylogarithms with $\log_p p=0$, and set
\[
 \mathcal D(u)=\operatorname{Li}_3(u)-\log_p u\operatorname{Li}_2(u)
 -\tfrac13\log_p^2 u\log_p(1-u),\quad
 \mathcal A(u)=\mathcal D(u)-\mathcal D(1-u).
\]
The functions are used where $u$ and $1-u$ are units.
We use the four specializations of the Spence--Kummer relation
from the earlier calculation of cubic periods \cite[\S8]{digital}. We include the algebra to
specify the projector, the Frobenius sign and the normalization
for the actual two unit factors.

\begin{proposition}\label{prop:ladder}
For $p\ge7$,
\begin{equation}\label{eq:ladder}
 [X^3]D=30r(p^3-\eta)\big(4\mathcal A(w_2)-8\mathcal A(w_1)\big).
\end{equation}
\end{proposition}
\begin{proof}
We use the Coleman differential rule
$d\operatorname{Li}_j(u)=\operatorname{Li}_{j-1}(u)d\log u$
and constancy for zero differential on a connected punctured
rational curve \cite[Corollary 4.14 and Theorem 5.7]{tannaka}.
The measure formula in \cite[proof of Proposition 2.1]{BesserMom}
identifies the unit moments on $|u|\le1$, $|1-u|=1$ with
\[
 L_j(u)=\operatorname{Li}_j(u)-p^{-j}\operatorname{Li}_j(u^p).
\]
Our residue convention uses $u^b/(1-u^{p^l})$ on a unit class,
so on $|u|<1$ this is the sum of $u^n/n^j$ over $p\nmid n$.
In particular
\[
 L_3=\frac{2}{r}(1-\eta p^{-3})
       (\operatorname{Li}_3(\zeta)-\operatorname{Li}_3(\zeta^2)).
\]
Here inversion at roots of unity follows either by reflection of
the measure and iteration around the finite Frobenius orbit or
by the inversion identities below.

We record the functional equations in the precise convention used
here. Inversion of $u$ gives
\[
 \operatorname{Li}_2(1/u)+\operatorname{Li}_2(u)=-\tfrac12\log_p^2u,
 \qquad
 \operatorname{Li}_3(1/u)-\operatorname{Li}_3(u)=\tfrac16\log_p^3u.
\]
In weight one the formula is immediate from $1-1/u$.
In each higher weight the differential rule makes the error
constant. The depletion of this error is zero by reflection of
the measure, since the logarithm powers cancel under depletion.
Thus the constant is killed by $1-p^{-j}$ and vanishes.
Duplication follows by the power series and uniqueness on deleting
also $-1$. It follows that
\[
 \mathcal D(1/u)=\mathcal D(u),\qquad
 \mathcal D(u^2)=4(\mathcal D(u)+\mathcal D(-u)),\qquad
 3d\mathcal D(u)=A B\,dA-A^2\,dB,
\]
with $A=\log_p u$, $B=\log_p(1-u)$.

Fix $x=\zeta$, and write $u=1-x$, $v=1-y$, $d=x-y$, $e=1-xy$.
In the following table use $c_i=2$ on the first six columns and
$c_i=-1$ on the last three.
\[
\begin{array}{c|ccccccccc}
 i&1&2&3&4&5&6&7&8&9\\ \hline
 f_i&x&y&-xv/u&-yu/v&u/v&xv/(yu)&xy&x/y&xv^2/(yu^2)\\
 1-f_i&u&v&e/u&e/v&d/v&-d/(yu)&e&-d/y&-de/(yu^2)
\end{array}
\]
The sum $\sum_i c_i\mathcal D(f_i)$ is independent of $y$ on
the tube with $0,1,\infty,x,x^{-1}$ removed from the reduction.
Indeed write $a_i,b_i$ for the exponent vectors of the two rows
in $x,y,u,v,d,e$ ignoring signs. For each of the six coordinate
indices $k$ the symmetric matrix
\[
 \sum_i c_i\big((a_i b_i^t+b_i a_i^t)a_{ik}
                         -2a_i a_i^t b_{ik}\big)
\]
is zero. This finite identity follows by taking the nine outer
products in the table, also checked entrywise by
\texttt{ladder.py}. Evaluating the two slots on logarithms
and the index $k$ on logarithmic differentials gives zero
differential. The arguments and complements are units on the
specified connected tube, so constancy applies.

Write $\sigma(\zeta)=\zeta^2$ and
$P(z)=\tfrac12\sum_{j=0}^3(-1)^j\mathcal D(\sigma^j z)$,
acting on the arguments before evaluation. Use the abbreviations
\[
\begin{gathered}
 (Z,M,T,H,F)=(P(x),P(-x),P(u),P(-s/u),P(u/s^2)),\\
 (C,E,J,W,V)=(P(-xs^2),P(xs),P(s),P(w_1),P(w_2)).
\end{gathered}
\]
Apply constancy for each conjugate of $x$. The projected arguments are
\[
 \begin{array}{c|rrrrrrrrr}
 y&1&2&3&4&5&6&7&8&9\\ \hline
 -x^2&Z&-M&-T&-T&H&H&-M&M&W\\
 -s^2&Z&0&T&F&T&F&C&C&W\\
 -x^2s^2&Z&-C&-E&E&E&-J&-C&C&M\\
 s&Z&J&F&H&F&H&E&E&V
 \end{array}
\]
To verify the reductions use $1+x^2=xs$, $u^2=-x(2-s)$,
$P(z^{-1})=P(z)$ and $P(\sigma z)=-P(z)$. For instance
$-x^2s/u=1/(1-x^2)$ gives $-T$ in row one, and
$\sigma(-s^2)=(-s^2)^{-1}$ gives zero. For a full check of the
four rows the following signed entries $\pm(k+1)$ mean the
$k$th conjugate of the indicated unsigned argument or its inverse
for the minus sign, respectively. The star denotes $-s^2$.
\[
\begin{array}{rrrrrrrrr}
1&2&-2&4&-3&1&-2&-1&1\\
1&*&1&-3&-3&1&1&-3&-1\\
1&-4&-4&1&-1&2&-2&-1&1\\
1&1&-3&-1&1&3&1&-3&1
\end{array}
\]
Cross multiplication and reduction by $1+x+x^2+x^3+x^4$
give all entries. The absolute norms of $(y,v,d,e)$ in these
rows are $(1,1,1,1),(1,25,5,5),(1,5,5,5),(1,1,1,1)$.
This justifies every specialization.

Multiply columns by $c_i$ and take the first two rows minus
the last two. The sum is $V-2W-M=0$. Duplication gives
$4(Z+M)=-Z$. As $\sigma(w_i)=1-w_i$, the resulting identity is
\[
 4\mathcal A(w_2)-8\mathcal A(w_1)
       =-5(\operatorname{Li}_3(\zeta)-\operatorname{Li}_3(\zeta^2)).
\]
Substitution in Theorem~\ref{thm:measure} proves \eqref{eq:ladder}.
\end{proof}

\subsection{Recovering the cubic period from the midpoint}
For $P=U_-,U_+,U_-/U_+$ or $U_-U_+$ put
\[
 c(P)=p^{-3}[X^3]\log_p P(X),\quad
 E_P(X)=P(X)P(1)^{-X},\quad
 A_P(X)=P(X)/P(X/2)^2.
\]
All powers use the analytic branch at one. In particular
$A_P(p^k)$ is a rational number. To see this, replace each
$U$ by $G(X)=q^X U(X)$ in $A_P$, as the linear exponents cancel.
For $n=p^k$, $k\ge0$, in either row use
\[
 G(n)=\prod_{i=0}^{n-1}qQ(i),\quad
 G(n/2)=u\prod_{i=0}^{(n-1)/2}qQ(i-1/2).
\]
Here $Q$ is the unit quotient of Section~\ref{block} and $u$
is the rational signed product of Corollary~\ref{threeproducts}.
At $k=0$ one can use $G(1)=v$ and $G(1/2)=u^{-1}$ from that
corollary, so $A_U(1)=vu^2$ uses only the three half products.

\begin{theorem}\label{thm:goldrecovery}
At every $p\ge7$ the four $c(P)$ are integral. For $k\ge0$,
\begin{equation}\label{eq:midrecovery}
 \frac{4(A_P(p^k)-1)}{3p^{3k+3}}
                 \equiv c(P)\pmod {p^{2k+2}} .
\end{equation}
If $v_p(c(P))=e<2$, then on the entire closed integral disk over
$\C_p$,
\begin{align*}
 v_p(E_P(X)-1)&=3+e+v_p(X(X^2-1)),\\
 v_p(A_P(X)-1)&=3+e+3v_p(X).
\end{align*}
Thus the first function minus one has exactly three simple zeros
and the second minus one has a triple zero at the origin.
\end{theorem}
\begin{proof}
Integrality follows from Theorem~\ref{thm:measure}, since
$2^{-2}-1=-3/4$ is a unit. The logarithms of the four units are
odd. Every coefficient of degree $j\ge5$ has valuation at least
five. Indeed a contribution to $\log_p U$ from $(U-1)^d/d$
has valuation at least $\wt(j)-v_p(d)$ by subadditivity,
and $1\le d\le j$. For $5\le j<p$ use $\wt(j)=j$. For $j\ge p$
use $\wt(j)\ge\lceil5j/6\rceil$ and
$\lfloor\log_p j\rfloor\le j/7$.
Now $X^j-X$ for odd $j\ge3$ is divisible over $\Z$ by
$X(X^2-1)$ with a quotient of Gauss norm one. The analogous
polynomial for $A_P$ is $(1-2^{1-j})X^j$.
Consequently
\[
 \frac{\log_p E_P(X)}{X(X^2-1)}\in p^3c(P)+p^5\Z_p\langle X\rangle,
 \quad
 \frac{\log_p A_P(X)}{X^3}\in
 \tfrac34p^3c(P)+p^5X^2\Z_p\langle X\rangle .
\]
These inclusions give the valuations, since exponentiation on
$p\mathcal O_{\C_p}$ preserves distance from zero to one.
At $X=p^k$ the second logarithm has valuation at least $3k+3$.
Replacing it by $A_P(p^k)-1$ costs an error of valuation at least
$6k+6$. This proves \eqref{eq:midrecovery}.
\end{proof}

\begin{corollary}[All finite cubic valuations]\label{cor:allcubic}
Let $e=v_p(c(P))<\infty$. For every integer $k\ge0$ with
$2k+2>e$ and every $X$ on the closed integral disk,
\begin{align*}
 v_p(P(p^kX)P(p^k)^{-X}-1)&=3k+3+e+v_p(X(X^2-1)),\\
 v_p(A_P(p^kX)-1)&=3k+3+e+3v_p(X).
\end{align*}
\end{corollary}
\begin{proof}
Apply the two logarithmic divisions in the theorem to
$P(p^kX)$. The cubic contribution has valuation $3k+3+e$
after division. All terms of degree at least five before
division contribute to $p^{5k+5}\Z_p\langle X\rangle$ after
division. Strict dominance is precisely $2k+2>e$.
\end{proof}

There is also an unconditional eventual law for the midpoint.
Put $b_i=[X^i]\log_p P(X)$. There is a least odd $j\ge3$
with $b_j\ne0$. Indeed a purely linear logarithm would give
a constant quotient $P(X+1)/P(X)$. For each individual row
the formula of Section~\ref{block} has uncancelled fractional
zeros, as does the product. For the ratio, the two half lists
cancel and the remaining tenths have distinct fractional parts.
Thus none of the four quotients is constant.
Let $a=v_p((1-2^{1-j})b_j)$. If $2k>a$, then
\[
 v_p(A_P(p^kX)-1)=jk+a+jv_p(X)\qquad(|X|_p\le1).
\]
In fact the higher odd terms of its logarithm after division
by $X^j$ have valuation at least $(j+2)k$, since the $b_i$
are integral. This argument allows $c(P)=0$ without asserting
whether that case occurs.

In particular for $P=U_-/U_+$, the rational products in
\eqref{eq:midrecovery} recover the right side of
\eqref{eq:ladder} divided by $p^3$ to unbounded precision. For
$p=73$ there is an extra digit in both separate units. More
generally for $p\ne73$ a simultaneous extra digit in both rows
requires and suffices for $Z_3\equiv L_3\equiv0\bmod p$, by
the two independent cubic combinations. At $73$ only $L_3$ must
vanish modulo $73$ because $292=4\cdot73$.

\begin{proposition}[A finite classification with unrestricted index]
\label{prop:unitcensus}
For the $78\,495$ primes $7\le p\le10^6$, each of the four
valuation laws in Theorem~\ref{thm:goldrecovery} holds for every
integral $X$, with $e=0$ except as follows. In each displayed
case $e=1$. The third column is ordered as the primes in the second.
\[
\begin{array}{c|c|c}
 P&p&c(P)/p\bmod p\\ \hline
 U_-&73&10\\
 U_+&73&41\\
 U_-/U_+&17,73,55829&2,42,43631\\
 U_-U_+&73,16843&51,13554
\end{array}
\]
\end{proposition}
\begin{proof}
We give the entire finite test. For $1\le b<p$ set
$w(b)=-\sum_{k=0}^4 k\psi(b+kp)/5$. The first level of the measures
gives
\[
 L_j\equiv\sum_{b=1}^{p-1}w(b)b^{-j},\qquad
 Z_3\equiv-\tfrac23\sum_{b=1}^{p-1}(-1)^b b^{-3}\pmod p.
\]
Indeed $1/(1-y)=-\sum_{k=0}^4 ky^k/5$ at a nontrivial fifth
root $y$, and the mass at $-1$ is $(-1)^b/2$. The CPU calculation
uses $w(0)=0$, $w(b+p)=w(b)-\psi(b)$ on the five residue classes
and the inverse recurrence
$b^{-1}=-\lfloor p/b\rfloor(p\bmod b)^{-1}\bmod p$ for $b>1$.
For each prime test $L_3,Z_3,876 Z_3\pm1125 L_3$ for zero.
The zero sets are $\{17,73,55829\}$, $\{16843\}$ and
$\{73\}$ for either sign. Retain also $73$ for the factor $292$.
For any of the indicated primes compute directly
\[
 c(P)\equiv\frac{P(2)/P(1)^2-1}{6p^3}\pmod {p^2}.
\]
This follows from the first logarithmic inclusion with $X=2$.
The products are evaluated modulo $p^5$ with the multiples of
$p$ stripped before division. For example at $73$ the two row
residues modulo $73^2$ are $730,2993$. This gives the table.
The tests are implemented in \texttt{moments.cpp} and
\texttt{cubic.py}. The conclusion for arbitrary $X$ uses the
analytic estimate, independently of how many indices are sampled.
\end{proof}

The midpoint product concerns the unit part before summation.
For example, both its cubic row coefficients are units after
division by $31^3$, although the weighted half cut has an
exception at $31$. A test for the latter must retain the weight
and the boundary terms of Section~\ref{sec:reciprocal}.

\subsection{Rational extraction at every odd weight}
The same two sequences of rational midpoint products determine
the full odd part beyond the linear term, even when a normalizing
factor is divisible by $p$.

\begin{theorem}\label{thm:oddrecovery}
Let $P$ be one of the four functions above, $j=2h+1$ with
$h\ge1$, and $k\ge0$. Set
\[
 C_h(Y)=\prod_{i=1}^{h-1}(Y-p^{2i+1})
       =\sum_{\ell=0}^{h-1}c_\ell Y^\ell,\qquad
 B_{h,k}=\prod_{\ell=0}^{h-1} A_P(p^{k+\ell})^{c_\ell}.
\]
Put $s_i=\lceil29i/42\rceil$. With $b_j=[X^j]\log_p P(X)$,
\begin{equation}\label{eq:oddextract}
 \frac{B_{h,k}-1}{p^{kj} C_h(p^j)}
 \equiv (1-2^{1-j})b_j \pmod {p^{2k+s_{j+2}}}.
\end{equation}
Consequently, for each $p\ge7$ and each odd $j\ge3$ the two
rational sequences for $U_-,U_+$ determine both $L_j$ and $Z_j$
to arbitrary precision.
\end{theorem}
\begin{proof}
The coefficient estimate of Theorem~\ref{thm:goldrecovery}
gives $v_p(b_i)\ge s_i$ for all $i\ge1$, since
$5/6-1/7=29/42$. Take the logarithm of the finite product.
In degree $i$ shifting the sampling exponent by $\ell$
multiplies the term by $p^{\ell i}$. The linear term disappears
already in $A_P$. Thus
\[
 \log_p B_{h,k}
 =\sum_{\substack{i\ge j\\ i\ {\rm odd}}}
       (1-2^{1-i})b_i p^{ki} C_h(p^i).
\]
For $i\ge j$, $v_p(C_h(p^i))=\sum_{d=1}^{h-1}(2d+1)=h^2-1$.
After division the terms with $i\ge j+2$ have valuation at
least $2k+s_{j+2}$. Put $v=kj+h^2-1$. The logarithm has
valuation at least $v+s_j$. Replacing it by $B_{h,k}-1$
therefore gives an error after division of valuation at least
$v+2s_j\ge2k+s_{j+2}$. This proves the congruence.

Apply it to the quotient and product, respectively. To recover
$L_j$ multiply the left side by
\[
 \frac{-j}{(1-2^{1-j})(10^j+5^j)p^j}.
\]
For $Z_j$ replace $10^j+5^j$ by $10^j-5^j+2^j-7$.
These multipliers are nonzero rational numbers by $j\ge3$.
The precision exponent changes by their respective valuations,
fixed at a given weight. This proves the last assertion even if
the recovered moment is zero.
\end{proof}

For example, in weight five one takes
$B_{2,k}=A_P(p^{k+1})/A_P(p^k)^{p^3}$. The two coefficients
$p^{-5}[X^5]D$ and $p^{-5}[X^5]R$ are
$-20625L_5$ and $-19380Z_5$.
No evaluation of a $p$-adic logarithm enters the left side of
\eqref{eq:oddextract}.

\section{The simultaneous cubic gain and odd class groups}
\label{sec:classsix}

The prime $73$ enters through the coefficient $292=4\cdot73$.
Any further simultaneous gain must have a different cause. We
show first that it would require two Bernoulli congruences, one
ordinary and one quadratic. We then identify the two specific
components of a class group that would have to be nonzero. The
same calculation recovers the orders of all the odd components
from the two sequences of hypergeometric units.

\subsection{The ordinary and quadratic components}
Write $B_m(x)$ for the Bernoulli polynomials given by
$T e^{xT}/(e^T-1)$ as exponential generating function,
$B_m=B_m(0)$, and
\[
 B_{m,\theta}=f^{m-1}\sum_{a=1}^{f}\theta(a) B_m(a/f)
\]
for a nontrivial Dirichlet character $\theta$ of conductor $f$.
Use $\psi=(\cdot/5)$ and $\eta=\psi(p)$ as in
Section~\ref{sec:goldunit}. Put $H_r(p)=\sum_{1\le b\le
\lfloor rp\rfloor} b^{-3}$ for $0<r<1$.

\begin{theorem}\label{thm:twobern}
For $p\ge7$ we have
\begin{align*}
 3Z_3&\equiv B_{p-3}\equiv-\tfrac12 H_{1/2}(p)\pmod p,\\
 3L_3&\equiv B_{p-3,\psi}
   \equiv \tfrac{6\eta}{125}\big(H_{2/5}(p)-H_{1/5}(p)\big)\pmod p.
\end{align*}
For $p\ne73$ the two cubic gains occur simultaneously if and
only if both Bernoulli numbers vanish modulo $p$. At $73$
only the second vanishing is needed, and both gains are exactly one.
\end{theorem}
\begin{proof}
Take $m=p-3$. For $0\le i\le m$ the Bernoulli numbers are
$p$-integral, by the recursion obtained from the generating
function, which divides only by $i+1$. The power sum identity
and Fermat's theorem give
\[
 H_r(p)\equiv
 \frac{B_m(\lfloor rp\rfloor+1)-B_m}{m}\pmod p .
\]
At $r=1/2$ use $B_m(1/2)=(2^{1-m}-1)B_m$ and
$2^{1-m}\equiv8\bmod p$. Hence $H_{1/2}(p)\equiv-2B_m$.
In the alternating sum of Proposition~\ref{prop:unitcensus}
the full sum of inverse cubes is zero by pairing $b,p-b$.
Twice the even part is $H_{1/2}(p)/4$. This proves the first line.

Let $\nu$ denote the measure attached to $\psi$ in the proof
of Theorem~\ref{thm:measure}. Its moment of degree $m-1$ on
$\Z_p$ is $-B_{m,\psi}/m$. Indeed the generating function
of the moments of $\mu_q$ is $1/(1-qe^T)$. This follows from
the finite geometric sum on classes modulo $p^a$ by letting
$a$ tend to infinity coefficientwise. The factor
$(1-q^{p^a}e^{p^aT})/(1-q^{p^a})$ tends to one because the
denominator is a unit. Finite Fourier inversion gives the moment
series of $\nu$ as
\[
 \frac{\sum_{a=1}^5\psi(a)e^{aT}}{1-e^{5T}}
       =-\sum_{i\ge1} B_{i,\psi}T^{i-1}/i! .
\]
Since $m-1>0$ the nonunits contribute zero modulo $p$ and
$x^{m-1}\equiv x^{-3}$ on units. This gives $3L_3\equiv B_{m,\psi}$.
Finally reflection about $1/2$ gives
$B_{m,\psi}=2\cdot5^{m-1}(B_m(1/5)-B_m(2/5))$.
In the two power sums the final arguments modulo $p$ are
$1-(p\bmod5)/5$ and $1-(2p\bmod5)/5$. After reflection they
occur in the indicated order when $\eta=1$ and in reverse order
when $\eta=-1$. Now $5^{m-1}\equiv 1/125$ and $m\equiv-3$.
For the gain criterion take the sum and difference of the two
coefficients $c(U_\pm)$. The factors are $-292,-375$ by
Theorem~\ref{thm:measure}. The extra digits at 73 were computed
in Proposition~\ref{prop:unitcensus}.
\end{proof}

\begin{corollary}[A larger range for the simultaneous gain]
\label{cor:hundredb}
For $7\le p<10^{11}$ the only simultaneous gain is at $73$.
\end{corollary}
\begin{proof}
We use the published finite search of Booker, Hathi, Mossinghoff
and Trudgian \cite[Theorem 1.1]{BHMT}. In this range the only
primes with $B_{p-3}\equiv0\bmod p$, called Wolstenholme primes,
are $16843$ and $2124679$. The additional computation is
\[
\begin{array}{r|rrrr}
 p&H_{1/2}(p)&H_{1/5}(p)&H_{2/5}(p)&L_3\bmod p\\ \hline
 73&40&54&54&0\\
 16843&0&233&16610&10248\\
 2124679&0&1081962&1042717&1019218
\end{array}
\]
All columns use least nonnegative residues. Starting with
$I_1=1$, compute $I_b=-\lfloor p/b\rfloor I_{p\bmod b}\bmod p$
for $2\le b<p$. In each column add $I_b^3$ up to its indicated
cut. Independently sum $w(b) I_b^3$ over all $b$ for the last
column, using $w$ of Proposition~\ref{prop:unitcensus}.
The program \texttt{wolsten.cpp} implements both evaluations
and checks the identities. Neither Wolstenholme prime survives
the second test. The special row follows from Theorem~\ref{thm:twobern}.
\end{proof}

\subsection{Passage to finite characters}
Let $\omega$ be the Teichm\"uller character on $\Z_p^\times$,
so $\omega(x)\equiv x\bmod p$ and $\omega(x)^{p-1}=1$.
Write $\mu_q$ as in Section~\ref{sec:goldunit}. For an integer
$d\ge2$ prime to $p$ let $\lambda_d=\sum_{q^d=1,\ q\ne1}\mu_q$.
For any nontrivial Dirichlet character $\theta$ of conductor $f$
prime to $p$, let $\nu_\theta$ be the measure obtained by finite
Fourier expansion of $\theta$ as in \eqref{eq:characterder}.
All these measures are integral over an unramified coefficient
ring whenever the character has order prime to $p$. Indeed the
Fourier denominator $f$ and all geometric denominators are units.
Below the domain of a moment is $\Z_p^\times$ unless otherwise
indicated.

\begin{lemma}\label{lem:teichmeasure}
For odd $j$ with $1\le j\le p-2$ one has
\begin{align*}
 \int\omega^{-j}\,d\nu_\theta&=-B_{1,\theta\omega^{-j}},\\
 \int\omega^{-j}\,d\lambda_d
   &=(1-d\omega(d)^{-j})B_{1,\omega^{-j}} .
\end{align*}
For every odd $n\ge3$,
$\int x^{-n}\,d\lambda_d=(d^{1-n}-1)Z_n$.
\end{lemma}
\begin{proof}
For $1\le b<p$ the mass of $\nu_\theta$ on $b+p\Z_p$ is
$-f^{-1}\sum_{a=0}^{f-1}a\theta(b+ap)$ by the finite geometric
derivative. The weights $\theta(b+ap)$ sum to zero for fixed $b$.
Inserting $b+ap$ in the definition of $B_{1,\theta\omega^{-j}}$
therefore gives the first equality, since the conductor is $fp$.
For $\lambda_d$ the periodic weight is
$d\mathbf1_{d\mid b}-1$. Its mass on $b+p\Z_p$ is
$(d-1)/2-a_b$, where $0\le a_b<d$ and $b+pa_b=d r_b$.
The numbers $r_b$ permute $1,\dots,p-1$ and
$\omega(b)=\omega(d)\omega(r_b)$. Summing and using the
vanishing character sum gives the second equality.

For the last assertion use the analytic $V$ of
Theorem~\ref{thm:measure}. The weighted logarithmic sum for
$d\mathbf1_{d\mid b}-1$ at a nonnegative integer $X$ is
$dV(X)-V(dX)+d(p-1)X\log_p d$. By \eqref{eq:characterder}
the coefficient of degree $n$ is $-(dp)^n\int x^{-n}
d\lambda_d/n$. Taking $d=2$ gives $[X^n]V=-p^n Z_n/n$.
Substitution for arbitrary $d$ proves the assertion.
\end{proof}

Put $E=\Q(\sqrt5,\zeta_p)$, where $\zeta_p$ is a primitive
$p$th root of unity, and $G=\operatorname{Gal}(E/\Q)$.
We identify $\psi$ and $\omega$ with characters of $G$ by
the action on roots of unity and restriction. Put
$A_E=\operatorname{Cl}(E)\otimes_\Z\Z_p$, and for a character
$\xi$ let $A_E^{(\xi)}$ be the image of
$|G|^{-1}\sum_{g\in G}\xi(g)^{-1}g$ on $A_E$.
The order $2(p-1)$ of $G$ is prime to $p$ and all characters
have values in $\Z_p^\times$. The minus part $A_E^-$ is the
subgroup on which complex conjugation acts by $-1$.

\begin{theorem}[The two specified class group components]
\label{thm:classcriterion}
For every prime $p\ge7$,
\[
 \begin{array}{rcl}
 Z_3\equiv0\bmod p &\Longleftrightarrow&
       A_E^{(\omega^3)}\ne0,\\
 L_3\equiv0\bmod p &\Longleftrightarrow&
       A_E^{(\psi\omega^3)}\ne0 .
 \end{array}
\]
Thus, away from $73$, a simultaneous gain is equivalent to the
occurrence of \emph{both specified characters} in $A_E/pA_E$.
In particular it requires two independent classes in the minus
part modulo $p$. At $73$ precisely the second of these components
is nonzero.
\end{theorem}
\begin{proof}
For the odd characters $\xi=\omega^3,\psi\omega^3$ we use
the following characterwise class number formula of Mazur and
Wiles \cite[\S1.10]{MW}, in the form of
\cite[Corollary 3.4.7 and Remarks 3.4.8]{RubinES},
\begin{equation}\label{eq:mw6}
     |A_E^{(\xi)}|=p^{v_p(B_{1,\xi^{-1}})} .
\end{equation}
Both characters have prime-to-$p$ order. Neither is $\omega$,
and both $\xi$ and $\xi^{-1}\omega$ are ramified at $p$.
To pass from a field cut out by $\xi$ to $E$, extension and
norm identify the smaller class group on its $p$-part with the
invariants, since the degree is prime to $p$. Indeed the two
composites are the degree and the sum over the relative Galois
group. Projection then gives the same component.

Modulo $p$, $x^{-3}$ equals $\omega^{-3}(x)$ on the units.
Use Lemma~\ref{lem:teichmeasure} with $\theta=\psi$ and $d=2$,
noting $2^{1-3}-1$ is a unit. The results are $L_3\equiv
-B_{1,\psi\omega^{-3}}$ and $Z_3\equiv -B_{1,\omega^{-3}}$.
This proves both assertions by \eqref{eq:mw6}. The idempotents
are distinct and orthogonal, and a finite $p$-group is zero if
its quotient by $p$ is zero. The table in Corollary~\ref{cor:hundredb}
treats the final prime.
\end{proof}

\subsection{Recovery of the entire minus class number}
There is a short way of passing from the two infinite sequences
of moments to all odd characters at once. At precision $p^s$
it needs only $s$ weights per character. We give both the
rational input bound and the losses in taking logarithms and
interpolating. The measure construction is related to the
character method in \cite[Sections 5--8]{recover}. The input
here consists of the two unweighted Family 10 rows.

Let $s\ge1$, $J=s(p-1)-1$. For odd $1\le j\le p-2$ define
$h_{jt}\in\Z_p$ by the polynomial identity
\begin{equation}\label{eq:hjt}
 \sum_{t=0}^{s-1}h_{jt}Y^t=
 \sum_{a=0}^{s-1}\binom{-j/(p-1)}a(Y-1)^a .
\end{equation}
Choose $d$ generating $\mathbb F_p^\times$. For $n=j+t(p-1)$
write $M_{\theta,n}=\int x^{-n}\,d\nu_\theta$.
The following congruences specify the whole computation:
\begin{align}
 -B_{1,\theta\omega^{-j}}
    &\equiv \sum_{t=0}^{s-1}h_{jt}M_{\theta,n}
                       \pmod {p^s},\label{eq:finitechar}\\
 (1-d\omega(d)^{-j}) B_{1,\omega^{-j}}
    &\equiv\sum_{t=0}^{s-1} h_{jt}(d^{1-n}-1)Z_n
                 \pmod {p^s}\qquad (j>1).\label{eq:finitez}
\end{align}
Indeed for $Y=x^{-(p-1)}$ the left polynomial in \eqref{eq:hjt},
multiplied by $x^{-j}$, agrees with $\omega(x)^{-j}$ modulo
$p^s$. The omitted powers of $Y-1$ are divisible by $p^s$ and
the binomial coefficients are integral by continuity from
nonnegative integers. The full binomial series equals
$(x/\omega(x))^j$ before multiplication. Integrate this
uniform congruence and use Lemma~\ref{lem:teichmeasure}.
The factor on the left of \eqref{eq:finitez} is a unit since
$1<j\le p-2$. This choice avoids division by a possibly
nonunit factor $2^{1-j}-1$.

\begin{theorem}[Two lists of rational numbers]\label{thm:minus6}
The orders of all odd components of $A_E$, truncated at valuation
$s$, can be recovered from
\[
  U_-(i),\ U_+(i)\qquad(0\le i\le N)
\]
with the following explicit choice. Put
\begin{align*}
 a_n&=10^n+5^n,\qquad b_n=10^n-5^n+2^n-7,\\
 C&=\max\big(\{v_p(a_n):1\le n\le J,\ n\ {\rm odd}\}\\
 &\hspace{26mm}{}\cup\{v_p(b_n):3\le n\le J,\ n\ {\rm odd}\}\big),\\
 L&=J+s+C,\qquad N=2L.
\end{align*}
Here truncation means $\min(s,v_p(|A_E^{(\xi)}|))$.
The logarithms of the inputs need only be known modulo
$p^{L+v_p(N!)}$. For a fixed prime the input length is $O_p(s)$.
Increasing $s$ until every order is determined gives a terminating
procedure for $|A_E^-|$.
\end{theorem}
\begin{proof}
For $\xi=\psi\omega^j$ take $\theta=\psi$ in
\eqref{eq:finitechar}, so $M_{\theta,n}=L_n$.
For $\xi=\omega^j$, $j>1$, use \eqref{eq:finitez}.
These are all odd characters except $\omega$. Formula
\eqref{eq:mw6} applies to all of them. For $j=1$ in the twisted
case, $\xi^{-1}\omega=\psi$ may take value one at $p$.
Here we use precisely the extension of the formula in
\cite[Remarks 3.4.8]{RubinES}. The same reference gives
$A_E^{(\omega)}=0$, after the prime-to-$p$ passage already
described. The finiteness of each component and
\eqref{eq:mw6} imply that its Bernoulli number is nonzero. Precision $s$ therefore gives
the claimed truncated orders, and eventually no truncation
remains. The orthogonal idempotents sum to the identity on the
minus part, so we multiply the resulting orders.

We explain how to recover the required moments from the stated
rational data. The proof of Theorem~\ref{thm:goldrecovery} gives
$v_p([X^i]\log_p U_\pm)\ge\lceil29i/42\rceil$ for $i\ge1$.
Consequently terms of degree $>N$ disappear modulo $p^L$.
Interpolate the values of $D$ and $R$ at $0,\ldots,N$ by
polynomials of degree at most $N$. The interpolant of any monomial
is its remainder on division by the monic polynomial
$\prod_{i=0}^{N}(X-i)$. All these remainders are integral, so
even after interpolation the exact tail contributes zero modulo
$p^L$. For approximate data the denominator of the $i$th
Lagrange basis polynomial is $\pm i!(N-i)!$, of valuation at
most $v_p(N!)$. This explains the extra precision in the input.
The logarithm of a rational principal unit $u$ can be computed
by summing $(-1)^{a+1}(u-1)^a/a$ until the lower bound
$a-\lfloor\log_p a\rfloor$ for every subsequent term reaches
the required precision.

By Theorem~\ref{thm:measure} the multipliers converting the
coefficients to moments are $-n/(a_np^n)$ and $-n/(b_np^n)$,
the latter only for $n>1$. We lose at most $J+C$ digits.
The remaining $s$ digits suffice. Finally $C=O_p(J)$ already
by the ordinary sizes of the positive integers in its definition.
\end{proof}

For an odd $3\le j\le p-2$ the vanishing of $L_j$ or $Z_j$ modulo $p$
therefore detects an individual odd component. A higher valuation
of that single moment does not by itself give its exact order.
Equations~\eqref{eq:finitechar} and \eqref{eq:finitez} give the
additional weighted moments that are needed. No conclusion about
cyclicity of a component is implicit in its order.

\begin{corollary}[Real abelian base fields]\label{cor:abelian6}
Let $K$ be a totally real abelian extension of $\Q$ of conductor
$f$, with $p\ge7$ and $p\nmid f[K:\Q]$. For each nontrivial
character $\theta$ of $K$ of primitive conductor $c$ take the lists
\[
 P_{c,b}(i)=\prod_{\substack{1\le k\le cpi,\ k\equiv b\bmod c\\p\nmid k}}k
       \qquad(1\le b\le c).
\]
Add the same lists with $c=d$, where $d$ generates
$\mathbb F_p^\times$. For the odd characters of $K(\zeta_p)$
other than $\omega$, these rational inputs at $0\le i\le N'=2(J+s)$
determine the Bernoulli valuations truncated at $s$.
The logarithms need precision $p^{J+s+v_p(N'!)}$.
\end{corollary}
\begin{proof}
The fields $K$ and $\Q(\zeta_p)$ have trivial intersection by
coprimality of conductors. Thus every odd character is
$\xi=\theta^{-1}\omega^j$ with $\theta$ even and odd $1\le j\le p-2$.
For each orbit under the local Galois group use one representative.
The ring $\mathcal O_\xi$ generated by its values over $\Z_p$ is
unramified. Formula~\eqref{eq:mw6} in the general form of \cite{RubinES}
gives the order of the orbit component as
$|\mathcal O_\xi/p|^{v_p(B_{1,\xi^{-1}})}$ for $\xi\ne\omega$.
Indeed the length over $\mathcal O_\xi$ is the Bernoulli valuation,
and each simple quotient has the indicated cardinality. The
component of $\omega$ is trivial. Passage to the field of the
character uses extension and norm as before.

Weight the logarithms of the lists by $\theta(b)$ when $\theta$
is nontrivial. For the trivial character use instead the list at
$d$ with weights $d\mathbf1_{d\mid b}-1$. Call the resulting
weighted sum $B(i)$ and the weight $w$. To justify interpolation
directly, its forward difference at $X$ is
\[
 G(X)=\sum_{1\le k\le cp,\ p\nmid k}w(k)
        \left(\log_p k+\log_p(1+cpX/k)\right).
\]
The coefficient of degree $i\ge1$ has valuation at least
$i-v_p(i)$. Each $X^i$ has a polynomial indefinite sum vanishing
at zero, obtained by expanding it in falling factorials
$X^{\underline a}=X(X-1)\cdots(X-a+1)$ with integral coefficients and
replacing each $X^{\underline a}$ by $X^{\underline{a+1}}/(a+1)$.
The extra loss is at most $\lfloor\log_p(i+1)\rfloor$.
The series of these polynomials therefore converges in the
restricted power series ring and agrees with $B$ at the integers.
Equation~\eqref{eq:characterder} now shows that its coefficient of
degree $i\ge1$ is $(-cp)^i/i$ times the corresponding inverse
moment. The moment is integral. In particular all terms above $N'$ vanish
modulo $p^{J+s}$. The interpolation argument of
Theorem~\ref{thm:minus6} recovers the odd moments through $J$
modulo $p^s$. For nontrivial $\theta$ use \eqref{eq:finitechar}.
For the untwisted components the moments of $\lambda_d$ just
computed are the full products $(d^{1-n}-1)Z_n$ in
\eqref{eq:finitez}. Thus no division by $d^{1-n}-1$ is needed.
\end{proof}

The general lists use many residue classes. For the real quadratic
field of conductor five, Theorem~\ref{thm:minus6} uses only two
sequences with the parameters already present in the transfer.

\subsection{Checks and remaining questions}
For $p=7,11,13,17,31,37,73,101$ we ran the rational reconstruction
at $s=1,2$. As an independent check we used
$\omega(a)\equiv a^{p^s}\bmod p^{s+1}$ for $p\nmid a$ in the
defining sum for $B_{1,\xi^{-1}}$. Indeed the principal unit part
raised to $p^s$ is one to this precision. The division by the
conductor loses one digit. All 548 comparisons of residues agreed.
The complete list of nonzero odd components for these primes is
\[
\begin{array}{c|cccc}
p&17&37&73&101\\ \hline
\xi&\psi\omega^3&\omega^5&\psi\omega^3&\omega^{33}\\
v_p(|A_E^{(\xi)}|)&1&1&1&1
\end{array}
\]
For example, at $73$ the two sequences through $N=292$ at
absolute logarithmic precision $73^{150}$ give a minus part
of order $73$. The check in \texttt{classes.py} uses consecutive
differences to interpolate and compares the residues before
taking their valuations.

A supplementary direct computation of five moments at the
$664576$ primes in $[7,10^7]$ gave the following zero sets modulo $p$.
The table concerns cubic and quintic expressions. The linear
moment $L_1$ served as a separate control using the Fibonacci congruence of
Section~\ref{sec:goldunit}.
\[
\begin{array}{c|l}
\text{expression}&\text{primes}\\ \hline
L_3&17,\ 73,\ 55829\\
Z_3&16843,\ 2124679\\
876Z_3+1125L_3,\quad876Z_3-1125L_3\ \text{(each)}&73\\
L_5&1896593\\
Z_5&37\\
96900Z_5+103125L_5&\varnothing\\
96900Z_5-103125L_5&43,\ 8101
\end{array}
\]
The last two rows concern the displayed expressions themselves.
The computation used GPU arithmetic and was checked on the CPU
at every listed prime and at additional control primes. It is
separate from the proof of Corollary~\ref{cor:hundredb}.

\paragraph{A simultaneous vanishing problem.}
Does a prime $p\ge10^{11}$ realize both components in
Theorem~\ref{thm:classcriterion}? Excluding their simultaneous
occurrence is precisely the remaining global uniqueness problem
for $73$. The order of the full minus part alone cannot
distinguish this pair of characters. It is also open here whether
the cubic coefficient can vanish exactly in $\Q_p$ for any of
the four unit expressions. The zero of a half-cut error involves
different data, as seen in Theorem~\ref{thm:twoquadratic}.

\section{Code and reproducibility}\label{repro}
For the new half-cut results \texttt{half6.py} compares
\eqref{eq:twoquadratic} with the direct sum on 330 rows through
997. Of these, 169 have positive sign and 161 negative sign.
The program \texttt{range100.py} checks the coverage, counts
and gcd columns of the two interval computations from the
logs. To recompute the gcds, run the two C++ programs themselves.
For Section~\ref{sec:classsix}, the directory
\texttt{support/golden} contains \texttt{wolsten.cpp},
\texttt{classes.py} and the separate record \texttt{record10.json}.
The program \texttt{controls.py} reproduces the 29 independent
checks of this record using \texttt{controls.cpp}.

The accompanying directory \texttt{support} contains exact scripts and recorded outputs. The correspondence certificate and the historical coefficient comparison are reproduced in that directory. The program \texttt{B\_geometry.py} verifies the connection, gauge, scalar identities and sign table independently. The finite differences, zero counts and short slope test use \texttt{B\_checks.py}. The one-block quadratic calculation uses \texttt{jets.py}, and \texttt{root48.py} computes the two Newton windows. The script \texttt{weights.py} constructs both weight sequences through $k=15$ and tests 6120 nonconstant coefficients of \eqref{binomialcontrol}, including nonaffine prescriptions at 7, 11 and 31. All these checks use CPU integer, rational or symbolic arithmetic. The table is reproducible without a GPU. They are independent of any larger prime survey. No formal proof assistant or numerical trace recognition is used.

The additional verifier \texttt{dual\_center.py} compares 1344 dual pairings at ranks one through seven. It tests both branch rows on 178 parameter--prime pairs with 90 odd and 88 even digits. For each pair, one of the ratios in Section~\ref{branch} gives a certified precision after subtracting the denominator valuation. All 3960 individual row comparisons use the lesser of this propagated precision and the full endpoint bound. The 1980 product congruences and 212 exact valuation pairs use only direct rational moments. These finite checks test consequences of Theorems~\ref{branchmain} and~\ref{dualmain}. They are independent of the arguments by continuation and duality. The half-cut scripts and their exact outputs are under \texttt{support/half}. The supplementary real checks are under \texttt{support/real}.
The independent computations in \texttt{gap\_checks.py} test
the polynomial criterion in 41188 cases and the multiplicity
argument on 8400 labels. The individual GPU half-cut tests used a GeForce RTX
3050 with 6 GB of memory. The archive includes selected GPU logs and checksums,
but omits the CUDA kernels. The largest range in Proposition~\ref{windowrange}
uses CPU integer products. The supplied higher-digit example uses
the reference implementation of Theorem~\ref{simjets}.
The computations in \texttt{support/golden} use CPU integer arithmetic
and the prime list through one million. A separate CUDA computation
on the same model of GPU checks all five moment columns. The
two methods use different inverse algorithms. The logarithmic
column is also checked with Fibonacci doubling. In fact
$F_{p-\eta}/p\equiv\eta L_1\bmod p$ for the Fibonacci numbers
$F_0=0,F_1=1,F_{n+2}=F_{n+1}+F_n$. To see the sign, put
$m=p-\eta$. Then $m$ is even and $\varphi^m\equiv\eta\bmod p$
by Frobenius. Thus
$rF_m=\varphi^m-\varphi^{-m}\equiv
2\eta m\log_p\varphi\bmod p^2$.
The midpoint
specializations are tested by \texttt{support/half/reciprocal.py}.
The independent script \texttt{midpoint.py} compares the
rational extraction with the measures at residue level two
in 34 tests across odd weights three through nine.
\subsection*{Provenance}
The general moment method and filtration are prior joint work \cite{bounds}. Codex was used to reorganize and extend the proofs, examine their assumptions, consult sources, and prepare and run verification code. 
No formal proof verification is claimed.

\appendix
\section{Certificate for the endomorphism at \texorpdfstring{$1/243$}{1/243}}\label{app:cert}

Use the local notation of Section~\ref{geometry} on $C$, with $f(x)=4x^5-30x^3+45x-22$. For historical identification, let $\zeta=-i\sqrt{5+\sqrt5}$
be the root of $\zeta^4+10\zeta^2+20=0$ used in
\cite[\S11.3, p.~1672]{vwproof}. Thus $\nu=\zeta$,
$\mu=3\zeta+\zeta^3/2$ and $\zeta^2=-5-\sqrt5$.
The coefficient columns below are exactly $16d,16s_1,16s_2$
where $s_1/d,s_2/d$ are van Wamelen's root sum and root product
(the symbols $s_1,s_2,d$ refer to the displayed polynomial
numerators and denominator in his table).
The common factor 16 leaves the rational functions unchanged.
The script \texttt{priorwork.py} checks all $7+8+9=24$
coefficients after the substitution. Scaling the monic curve's
ordinate by 2 preserves the correspondence formula for $Y_i$
in the scaled model. The table is prior work. The certificate records the second-kind reduction used here.

Let $s=\sqrt5$ and $c=-(1+s)/2$. Put $S=N_S/D$ and $P=N_P/D$ with the following coefficients, listed in descending powers of $x$ (so $\deg D=6$, $\deg N_S=7$, $\deg N_P=8$).
\begin{center}
\begin{tabular}{rrr}
\toprule
$D$&$N_S$&$N_P$\\
\midrule
$16$&$-112-48s$&$56+24s$\\
$48-16s$&$-96-32s$&$48+16s$\\
$-36-60s$&$648+312s$&$-192-72s$\\
$-48+16s$&$-336-112s$&$144+176s$\\
$166+122s$&$-1208-496s$&$-104+36s$\\
$-160-104s$&$1792+752s$&$-500-468s$\\
$45+25s$&$-874-474s$&$1185+451s$\\
&$140+116s$&$-932-124s$\\
&&$264-8s$\\
\bottomrule
\end{tabular}
\end{center}
With $A_0=x^2+2x-\frac{5+s}4$ and $B_0=x^2-(1+s)x+\frac{1+3s}4$ one has $D=16A_0^2B_0$.

\begin{proposition}\label{prop:corr}
\begin{enumerate}
\item In $\Q(s)(x)[X]$,
\begin{equation}\label{eq:corrid}
f(x)\bigl(S'X-P'\bigr)^2\equiv\mu^2f(X)\bigl(cX+x-cS\bigr)^2\pmod{X^2-SX+P},\qquad \mu^2=s-5 .
\end{equation}
\item $S^2-4P\ne0$ and $c^2P+x(x-cS)\ne0$ in $\Q(s)(x)$.
\item At $x=0$, $X^2-S(0)X+P(0)$ and $f(X)$ have no common root.
\end{enumerate}
\end{proposition}
\begin{proof}
Reduce powers of $X$ by the recurrence $r_0=1$, $r_1=X$, $r_{j+2}=Sr_{j+1}-Pr_j$. On substitution of the three coefficient columns above, the two coefficients of the difference in \eqref{eq:corrid} vanish after clearing denominators. The two rational functions in item 2 have nonzero numerators, as checked by exact polynomial arithmetic. At $x=0$ the Euclidean algorithm gives a constant gcd with $f$. An exact implementation is supplied in \texttt{support}.
\end{proof}

Item 2 says that $X_1\ne X_2$ and that the denominator in \eqref{eq:Y} is not identically zero, because $(cX_1+x-cS)(cX_2+x-cS)=c^2P+cS(x-cS)+(x-cS)^2=c^2P+x(x-cS)$. Dividing \eqref{eq:corrid} by $\mu^2(cX_i+x-cS)^2$ and using $y^2=f(x)$ gives $Y_i^2=f(X_i)$. Item 3 shows that the image points are not generically Weierstrass points.

The reduction in the proof of Proposition~\ref{prop:dR} uses
\[
R_2=\frac{(-4s-4)x^2+8x-2+2s}{16A_0B_0},\qquad R_3=\frac{Q_3(x)}{1024A_0^3B_0^2},
\]
where the coefficients of $Q_3$, in descending powers of $x$, are
\begin{gather*}
1024s+\tfrac{7168}3,\quad -\tfrac{2048}3(s+1),\quad -\tfrac{23296s+44800}3,\quad \tfrac{36992s+88192}3,\quad 6528+\tfrac{12928}3s,\\
-82304-\tfrac{105472}3s,\quad 49664s+\tfrac{342400}3,\quad -\tfrac{103552s+226112}3,\quad \tfrac{74048+36736s}3,\quad -\tfrac{5360}3s-3120 .
\end{gather*}
The identities $h_j-q_j=fR_j'+\frac12f'R_j$ ($j=2,3$), $D=16A_0^2B_0$ and all items of Proposition~\ref{prop:corr} are identities between explicit elements of $\Q(\sqrt5)(x)[X]$. They were verified in exact arithmetic over $\Q(\sqrt5)$ by the script \texttt{cm\_correspondence\_certificate.py} (SymPy), which also checks the eigenvector computation of Corollary~\ref{cor:eigen}. The script uses no floating-point numbers.
\subsection{Independent real checks of the original period data}
The real period evaluation is separate from the signed argument. We give the normalization of the numerical comparison. For this paragraph let $F_a(t)=\gauss(a,1-a;1;(1-t)/2)$, $G_a(t)=F_a(-t)$, $v=\sin(\pi/5)$, $w=\sin(2\pi/5)$,
\[
 L=\sqrt{5-\sqrt5}\,F_-(T)/G_-(T),\qquad H=-\sqrt{5+\sqrt5}\,F_+(T)/G_+(T).
\]
For the orientations with $\int_{\alpha_i}\Omega_+>0$ and $\int_{\beta_i}\Omega_+\in i\mathbb R_{>0}$, the period expression for $N$ of Lemma~\ref{Nreal} in the normalization of \cite[Section 10]{periods} is
\[
 \frac{1}{w^2+v^2}
 \begin{pmatrix} w&v\\-v&w\end{pmatrix}
 \begin{pmatrix}Lv&-Lw\\Hw&Hv\end{pmatrix}.
\]
The script \texttt{period\_certificate.py} uses outward dyadic rounding with denominator $2^{100}$, summing 32 terms at the smaller argument and 16000 at the larger one. For argument $x$ the next term divided by $1-x$ bounds the remaining positive tail, because consecutive unscaled coefficient ratios are at most one. The four intervals lie within $1/100$ of $0,-1,-1,0$ in row order. This certifies the rounding of the displayed expression, with its identification as the cycle matrix relying on the cited complex period calculation.

For the positive real sums the same ratio argument gives the exact upper bound
\[
 t_a(M)\left(\frac{A_a+220M}{1-z_0}+\frac{220 z_0}{(1-z_0)^2}\right)
\]
for the discarded tail. At $M=100$ these bounds are below $3.37\cdot10^{-239}$ and $8.81\cdot10^{-239}$ respectively. Exact rational partial sums are supplied together with 280-digit comparisons against $9\sqrt{15(5\mp\sqrt5)/2}/\pi$, the ratios $G_a/F_a$, the derivative identities and the Ferrers evaluations of \cite{periods}. Those floating-point comparisons are illustrative only.

\section{The two-grid construction without primality tests}\label{oldweights}
This appendix gives an alternative simultaneous algorithm. Here the full-grid normalization differs from Theorem~\ref{deform}. We spell it out because this changes the slope in the deformation variable.
Let $p>7$ be prime, $b=\pi_p(a)$, $t_a(n)=c_a(n)z_0^n$, $n=m-1$,
$\ell=(p-1)/2$ and $m\ge1$. We use two lengths and their respective factors:
\[
\begin{array}{c|cc}
d&N_{d,m}(p)&h_{d,m}(p)\\ \hline
 F&pm&p^3m^3t_b(m)\\
 H&pn+\ell+1&p^2(n+1/2)(n+b)t_b(n).
\end{array}
\]
In particular $H$ has length $(p^r+1)/2$ when $m=(p^{r-1}+1)/2$.
Put $D_j(Y)=\prod_{i=1}^j(1-Y/i^3)$ with $D_0=1$, where $Y$ is an indeterminate.

For the half grid $F_H$ denotes $F_{(p+1)/2}$. On the full grid $h_{F,m}(p)=z_0 h_p(m-1)$ by the coefficient ratio, so the old quotient at zero is $F_F(X)=F_p(X)/z_0=f_a(X+1)$. Thus in Theorem~\ref{deform} the prescriptions corresponding to unit slopes in the old quotients are $\Lambda_H=1$ and $\Lambda_{L=p}=z_0\bmod p$. The separate construction below has the advantage that it needs no primality test.

For $p=11$ the two half-grid differences at $m=1$ divided by $11^2$
reduce to $5,1$ respectively. For $p=31$, $a=3/10$, direct rational
summation at lengths $16,47$ gives $F_H(0),F_H(1)\equiv930,279
\bmod 961$. Thus $F_H(n)\equiv31(30+10n)\bmod961$ and
$\xi\equiv28\bmod31$. For every $j\ge1$ the excess is at least
$j+1$ precisely on one class of $m$ modulo $31^j$, initially
$m\equiv29\bmod31$. More precisely, $F_H(28)\equiv8\cdot31^2\bmod31^3$ from the sum
of length $884$ with sign $\eps_a=-1$. Lipschitz continuity of the remainder $R$ of Section~\ref{jets}
gives $F_H(28+31t)/31^2\equiv8+10t\bmod31$. Hence $t\equiv24$,
so $\xi\equiv772\bmod961$ and $m\equiv773\bmod961$ for excess
at least three. The script \texttt{lift31.py} checks all 31 lifts
by modular summation with unit parts. The script \texttt{half8.py} checks the two inputs
and further lengths. The lifting assertion uses \eqref{rootvalue}.
\subsection{One sequence of weights for both grids}
\begin{theorem}\label{thm:cubic}
There is a single sequence of rational polynomial pairs
$\Omega_{a,k}(Y)$ independent of the prime of evaluation and the grid,
with $\deg\Omega_{a,k}\le k$, $\Omega_{a,k}(0)=A_a+220k$ and
$\Omega_{a,k}(k^3)>0$ for $k>0$. Put
\[
 T_{a,M}(Y)=\sum_{k<M}\frac{t_a(k)\Omega_{a,k}(Y)}{D_k(Y)} .
\]
For $d=F,H$ and every $p>7$ prime, $m\ge1$,
\[
 D_{m-1}(Y)\big(T_{a,N_{d,m}(p)}(p^3Y)-p\eps_a T_{b,m}(Y)\big)
 =h_{d,m}(p) Q_{d,a,p}(m,Y).
\]
Here $Q_{d,a,p}(z,Y)=F_d(z-1)+pY+p^2Y G_{d,a,p}(z,Y)$ with
$F_F(X)=f_a(X+1)$ and $G_{d,a,p}$ integral overconvergent in both
variables. The equality is an identity of Taylor series about $Y=0$ after
clearing the indicated denominator. The construction requires no
factorization of the length or primality tests.
\end{theorem}

\begin{proof}
We combine two-grid interpolation with a factorial average.
We use a cardinal polynomial on a larger integer
grid and an exponent determined by rational sizes. The signed
permutation and the half factor here are specific to Family 10.

\emph{Rational inputs.}
Construct $P_{a,M}$ of degree less than $M$ with positive coefficients
and constant $S_a(M)$, starting with $P_{a,1}=A_a$.
At stage $M\ge2$ run over every odd $11\le q\le 2M-1$.
Define the signed permutation by replacing $p$ by $q$ in $\rho$ and
using $\delta_q=1$ for $q\equiv1,4\bmod5$ and $-1$ otherwise.
This agrees at primes by quadratic reciprocity. At composite indices
it is just a convention. Write $b,\eps$ for the resulting row and
sign. Use the displayed formulas for $N_{d,i}(q),h_{d,i}(q)$ with
this $b$. Fix $d,q$ temporarily, suppress these indices and put
\[
 E_i(U)=\prod_{\substack{1\le j<N_i\\q\nmid j}}(1-U/j^3),
 \qquad D_{N_i-1}(q^3Y)=D_{i-1}(Y)E_i(q^3Y).
\]
Indeed each interval contains precisely $i-1$ positive multiples
of $q$. Equivalently form $E_i$ by exact polynomial division, or
enumerate blocks $qv+1,\ldots,qv+q-1$ and the final partial block.
No divisibility test on $M$ is needed.

For $1\le i<M$ define
\[
 g_i(Y)=
 \frac{P_{a,N_i}(q^3Y)/E_i(q^3Y)-S_a(N_i)
 -q\eps(P_{b,i}(Y)-S_b(i))}{h_i}-qY
\]
when $N_i<M$, and zero otherwise. For $1\le m<M$ put $Y=U/q^3$ and form
\[
\begin{aligned}
 X_{d,q,m}(U)=E_m(U)\bigg[&S_a(M)+q\eps(P_{b,m}(Y)-S_b(m))\\
 &+h_m\bigg(qY-\sum_{i=1}^{m-1}(-1)^{m-i}
 \binom{m-1}{i-1}g_i(Y)\bigg)\bigg].
\end{aligned}
\]
These are polynomials since $E_i\mid E_m$ for $i<m$. Only terms
below degree $M$ are needed at this stage.
Define
\[
 K_M(t)=\prod_{j=1}^{2M^2}(1-t^2/j^2),\qquad
 x_{q,l}=\sum_{d=F,H}\sum_{m=1}^{M-1}
 K_M(M-N_{d,m}(q))[U^l]X_{d,q,m}(U).
\]
All node differences have absolute value at most $2M^2$. The
kernel equals one at zero and vanishes at every other such integer.
The grids are disjoint for fixed $q$ since their offsets differ
by $(q-1)/2$. If $M=N_{d,m}(q)$, then $m<M$ and all earlier nodes
of that grid are strictly smaller than $M$, so no zero padding
enters the selected input. This interpolation retains the information
that a node occurs without first finding any prime divisors.

\emph{A uniform exponent.}
For each $1\le l<M$ put $L=1+\sum_q|x_{q,l}|$ in the ordinary
absolute value. Let $B$ be the maximum binary length of the positive
denominators of $L,x_{q,l}$ and the positive numerators of all
$h_{d,i}(q)$, $1\le i<M$, in reduced form. Put
\[
 R=2M+2B,\quad H_0=(2M)!,\quad w_q=(q-1)!/q,\qquad
 [U^l]P_{a,M}=
 \frac{H_0^R L+\sum_q w_q^R x_{q,l}}{H_0^R+\sum_q w_q^R}.
\]
Empty sums give coefficient one. Positivity follows from $H_0>w_q$.
Everything uses finite rational arithmetic with previously constructed
polynomials. Large intermediate integers are a cost of this rule.

Fix a prime $p>7$ and an actual node $M=N_{d,m}(p)$. Then $p$
occurs in the range and only $w_p$ has negative $p$-valuation, namely
$-1$. Indeed if $q\ne p$ and $v_p(q)=1$, then $q\ge2p$. For
$v_p(q)=e\ge2$, $\lfloor(q-1)/p\rfloor\ge p^{e-1}-1\ge e$.
Thus the denominator of the average has valuation $-R$. Subtraction
of $x_{p,l}$ cancels the sole exceptional numerator term. All other
terms have valuation at least $-B$, while $v_p(h_m)\le B$. Hence
\[
 v_p([U^l](P_{a,M}-X_{d,p,m}))\ge R-B\ge v_p(h_m)+2m.
\]

\emph{Degree and precision.}
Now $q=p$. We have $\deg E_i=N_i-i$ on either grid. The terms
$(E_m/E_i)P_{a,N_i}$ after scaling the argument have degree at most
$M-m+i-1$, and $E_m P_{b,i}$ at most $M-m+i-1$.
For $m>1$ the linear corrections cancel by the binomial theorem.
For $m=1$ the only possible degree $M$ term comes from
$h_1 E_1(U)U/p^2$ and has valuation $v_p(h_1)-2$.
There are no higher terms. The constant term is $S_a(M)$.

Define $Q_i(Y)$ by replacing the left side in the theorem with
$P_{a,N_i}(p^3Y)/E_i(p^3Y)-p\eps_a P_{b,i}(Y)$ and dividing by $h_i$.
Theorem~\ref{thm:factor} and Section~\ref{tree} give $Q_i(0)=F_d(i-1)$. Now take actual
$g_i=Q_i-Q_i(0)-pY$ for all lengths, with no padding. Forward differences give
\[
 \Delta^{m-1}g_1(Y)=
 \frac{P_{a,M}(p^3Y)-X_{d,p,m}(p^3Y)}{h_m E_m(p^3Y)} .
\]
Before inversion of $E_m$, the valuation in degree $l\ge1$ below
$M$ is at least $2m+3l$. At $m=1,l=M$ the bound is $3M-2\ge2M$.
The inverse has degree-$j$ coefficient of valuation at least $3j$,
so $v_p([Y^l]\Delta^{m-1}g_1)\ge2(m-1+l)$ for every $l\ge1$.
Consequently
\[
 Q_{d,a,p}(z,Y)=F_d(z-1)+pY+
 \sum_{r\ge0}\binom{z-1}{r}\Delta^r g_1(Y).
\]
Indeed the last sum at index $r$ in degree $l\ge1$ has coefficients
of valuation at least $2l+2r-v_p(r!)$ and degree in $z$ at most $r$.
This proves overconvergence even after division of the sum by $p^2Y$.
Binomial inversion gives the required values at positive integers.

Finally $\Omega_{a,0}=A_a$ and for $k>0$ define
\[
 \Omega_{a,k}(Y)=
 \frac{P_{a,k+1}(Y)-(1-Y/k^3)P_{a,k}(Y)}{t_a(k)} .
\]
Telescoping gives $T_{a,M}=P_{a,M}/D_{M-1}$. Positivity at $k^3$,
the degree bound and the constant term follow immediately.
\end{proof}

For instance $\Omega_{-,1}=233+75600Y$ and
$\Omega_{+,1}=241+356400Y/7$. These are constructed weights.
We make no claim of uniqueness or a fixed hypergeometric description.

\begin{corollary}\label{oldroot}
For every $Y\in\Z_p$ the sharpness criterion of Section~\ref{tree}
applies to the cleared half difference. For the second row at $31$
the excess is $1+v_{31}(m-1-\xi_Y)$ for a unique $\xi_Y\in\Z_{31}$
with $30+10\xi_Y+Y\equiv0\bmod31$.
\end{corollary}
\begin{proof}
The quotient modulo $p$ is unchanged. At $31$ divide the quotient by
$31$ and apply the same contraction argument, since the additional
terms are $Y+31Y G_{H,a,31}(m,Y)$. The evaluation concerns the
cleared expression even at a pole of an individual summand.
\end{proof}

\end{document}